\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Counting Integral Binary Forms by Invariants and by Discriminant}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathcal O}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\one}{\mathbf 1}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Gpm}{\SL_2^{\pm}(\R)}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\logd}{\dd\log}
\newcommand{\dgr}{\widehat{\deg}}
\newcommand{\Dset}{\mathcal D}
\newcommand{\Mset}{\mathcal M}
\newcommand{\irr}{\mathrm{irr}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\halfdom}{\mathfrak D}
\newcommand{\htJ}{\mathcal J}
\newcommand{\arch}{C_{H,s}}
\newcommand{\Dvol}{C_{n,s}}
\newcommand{\cusp}{\mathcal C}
\newcommand{\bulk}{\mathcal B}
\newcommand{\sg}{\mathrm{sgn}}
\newcommand{\gn}{\gamma_n}
\newcommand{\dn}{\delta_n}
\newcommand{\tn}{\tau_n}
\newcommand{\cyc}{\mathcal H}
\newcommand{\Eav}{\overline E}
\newcommand{\Nzero}{N_0}
\newcommand{\NT}{N^{(1)}}
\newcommand{\Dcyc}{\mathcal D_{\rm cyc}}
\newcommand{\sht}{h_{\rm cyc}}
\newcommand{\Uconf}{U_n}
\newcommand{\SU}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\cV}{\mathcal V}
\newcommand{\cI}{\mathcal I}
\newcommand{\cE}{\mathcal E}
\newcommand{\UF}{\mathcal U}
\newcommand{\KK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\umin}{\widehat\mu_{\min}}
\newcommand{\umax}{\widehat\mu_{\max}}
\newcommand{\limU}{\lim_{\UF}}
\allowdisplaybreaks[1]

\title{Counting Integral Binary Forms by Invariants and by Discriminant}
\author{Ashvin A. Swaminathan}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that, for every $n\ge4$, there are asymptotically $s/(n-2)$ times as many reducible as irreducible $\GL_2(\Z)$-orbits of integral binary $n$-ic forms with nonzero discriminant and $s$ real roots, whether ordered by a height built from their invariants or by absolute discriminant. The number of irreducible orbits is asymptotic to a constant times $T^{n+1}$ for invariant height at most $T$, and to a constant times $X^{1/2+1/(n-1)}$ for absolute discriminant at most $X$. Local conditions multiply the ratio by the product over primes $p$ of the conditional expected number of $p$-adic roots. We deduce counts of maximal orders, of number fields whose rings of integers are presented by binary forms, and of monic polynomials up to translation. As applications we count monogenic number fields and binary forms representing a fixed integer, and show that both have density zero, among the binary fields with no local obstruction to monogenicity and among the forms representing the integer everywhere locally, respectively. The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}



\section{Introduction}\label{sec:intro}

For a ring $A$, let $V_n(A)$ be the space of binary $n$-ic forms
\[
 F(x,y)=\sum_{i=0}^n a_i x^{n-i}y^i,\qquad a_i\in A,
\]
on which $\GL_2(A)$ acts by substitution, $F^g(z)=F(gz)$ for a column vector $z=(x,y)^{\mathsf T}$, and put $\Gamma=\GL_2(\Z)$. How many orbits of integral forms of nonzero discriminant have bounded invariants or bounded discriminant, and how many are irreducible over $\Q$? For $n\ge3$ each nonzero discriminant occurs for finitely many orbits by a theorem of Birch and Merriman \cite{BM}, and for $n=3$ the count of irreducible orbits by discriminant is classical \cite{BST}. In higher degree, Bhargava and Shankar counted irreducible quartic forms by their two invariants \cite[Theorem~1.6]{BS}, and Bhargava and Yang counted irreducible forms of every degree, up to $\SL_2(\Z)$, by the Julia invariant \cite{BY}. Reducible forms behave differently. A form with a rational linear factor is $\Gamma$-equivalent to one with $a_0=0$, and most such forms lie high in the cusp of a fundamental domain, a region of small volume but many integral points. Shankar, Siad, Swaminathan and Varma counted reducible quartic forms by their invariants \cite[Theorems~6 and~7]{SSSV} and discussed higher degrees. We count both kinds of orbits in every degree $n\ge4$, by an arbitrary invariant height and by absolute discriminant, under general local conditions.

\subsection{Ordering by invariants}\label{sec:intro-invariants}

Factor $F=\prod_{i=1}^n\ell_i$ over $\C$ into linear forms, absorbing the scalar into the rows $\ell_i$. The discriminant and the square root of the Julia invariant, in the normalization of Section~\ref{sec:real}, are
\[
 \Delta(F)=\prod_{i<j}\det(\ell_i,\ell_j)^2,\qquad
 \htJ(F)\coloneqq\inf_{g\in\SL_2(\R)}\prod_i\|\ell_i g\|_2 .
\]
Let $I_1,\ldots,I_k$ be homogeneous generators, with real coefficients and positive degrees $d_1,\ldots,d_k$, of the $\SL_2$-invariant ring in characteristic zero, or a homogeneous system of parameters. We work throughout on the locus $\Delta\ne0$, since on the singular locus the forms $mx^n$, $m\ge1$, have distinct contents and all positive-degree invariants zero. Fix weights $w_i>0$ and put
\begin{equation}\label{eq:height}
 H(F)\coloneqq\max_{1\le i\le k} w_i |I_i(F)|^{1/d_i},
\end{equation}
so that $H(F)\le T$ means $|I_i(F)|\le(T/w_i)^{d_i}$ for every $i$. Fix $s$ with $0\le s\le n$ and $s\equiv n\bmod 2$, and let $N_{\irr}(T)$ and $N_{\red}(T)$ count the orbits of forms of height at most $T$ with exactly $s$ real projective roots (forms of \emph{signature}~$s$) that are irreducible and reducible over $\Q$, respectively. Each orbit counts once, so in even degree $F$ and $-F$ are not identified, and orbits with the same invariants count separately.

\begin{theorem}\label{thm:main}
Let $n\ge4$ and $d=n+1$. For the height \eqref{eq:height} there are a positive real volume $\arch$, given in \eqref{eq:arch}, and $\delta>0$ such that
\begin{align*}
 N_{\irr}(T)&=\arch T^d+O_{n,H}(T^{d-\delta}),\\
 N_{\red}(T)&=\frac{s}{n-2}\arch T^d+O_{n,H}(T^{d-\delta}).
\end{align*}
The same estimates hold when $N_{\irr}(T)$ counts only forms with Galois group $S_n$ and $N_{\red}(T)$ only products of a linear factor and an $S_{n-1}$-form, the type $1\times S_{n-1}$. They also hold for $\htJ$ in place of $H$.
\end{theorem}

More generally, Theorem~\ref{thm:main} holds for every admissible height in the sense of Section~\ref{sec:admissible}. For binary quintics, for example, the invariant ring is generated by $i_4,i_8,i_{12},i_{18}$ of the indicated degrees, with $i_{18}^2$ a polynomial in the first three \cite[proof of Proposition~6.6]{BDP}. The three bounds
\[
 |i_4|\le T^4,\qquad |i_8|\le T^8,\qquad |i_{12}|\le T^{12}
\]
therefore define a height, and $d=6$. For $s=5$, $3$ and $1$ the limiting proportions $s/(n-2+s)$ of reducible orbits are $5/8$, $1/2$ and $1/4$. Adding the bound $|i_{18}|\le T^{18}$ may change $\arch$ but leaves these proportions unchanged.

\subsection{Local conditions}\label{sec:intro-local}

Give $V_n(\Z_p)$ its Haar probability measure $\dd F$. For nonsingular $F$ let
\[
 L_p(F)\coloneqq\#\{P\in\PP^1(\Q_p):F(P)=0\},
\]
and set $L_p=0$ on the null set of singular forms. For a measurable set $\Sigma_p\subseteq V_n(\Z_p)$ write
\[
 \rho_p(\Sigma_p)\coloneqq\int_{\Sigma_p}\dd F,\qquad
 \rho_p^*(\Sigma_p)\coloneqq\int_{\Sigma_p}L_p(F)\,\dd F .
\]
By Proposition~\ref{prop:local}, $\rho_p^*(V_n(\Z_p))=1$. A collection $\Sigma=(\Sigma_p)_p$ is \emph{acceptable} if each $\Sigma_p$ is a $\GL_2(\Z_p)$-invariant Borel set with boundary of measure zero and, outside a fixed finite set of primes, $\Sigma_p$ contains
\[
 \Dset_p\coloneqq\{F:p^2\nmid\Delta(F)\}.
\]
It has \emph{bounded level} if all the conditions are determined modulo $p^b$ for some fixed $b\ge2$. Write $\rho(\Sigma)=\prod_p\rho_p(\Sigma_p)$ and $\rho^*(\Sigma)=\prod_p\rho_p^*(\Sigma_p)$, and let $N_{\irr}(T;\Sigma)$ and $N_{\red}(T;\Sigma)$ count only orbits of forms lying in $\Sigma_p$ for every $p$.

\begin{theorem}\label{thm:local}
For $n\ge4$ and an acceptable collection $\Sigma$,
\begin{equation}\label{eq:main}
 \begin{aligned}
 N_{\irr}(T;\Sigma)&=\arch T^d\rho(\Sigma)+o(T^d),\\
 N_{\red}(T;\Sigma)&=\frac{s}{n-2}\arch T^d\rho^*(\Sigma)+o(T^d).
 \end{aligned}
\end{equation}
Both products converge, possibly to zero. For bounded level the errors are $O(T^{d-\delta})$ for some $\delta>0$. The Galois restrictions of Theorem~\ref{thm:main} may again be imposed.
\end{theorem}

When $\rho(\Sigma)>0$, the limiting ratio is therefore
\begin{equation}\label{eq:ratio}
 \lim_{T\to\infty}\frac{N_{\red}(T;\Sigma)}{N_{\irr}(T;\Sigma)}
 =\frac{s}{n-2}\prod_p\mathbb E\bigl(L_p(F)\mid F\in\Sigma_p\bigr).
\end{equation}
For instance, prescribing at one prime a squarefree reduction with $j$ linear factors multiplies the unrestricted ratio by $j$, and prescribing one with no linear factor eliminates the reducible main term.

\subsection{Ordering by discriminant}\label{sec:intro-disc}

The discriminant has degree $k_n\coloneqq2n-2$ in the coefficients and determinant weight $n(n-1)$. Put $D(F)\coloneqq|\Delta(F)|$ and
\[
 \alpha\coloneqq\frac{n+1}{k_n}=\frac12+\frac1{n-1}.
\]
With $e$ as in Section~\ref{sec:intro-notation}, let $\Dvol$ be $1/e$ times the Lebesgue volume of the forms of signature $s$ with $0<D(F)\le1$ whose Julia point $u+iv$ (Section~\ref{sec:real}) satisfies $0<u<1/2$ and $u^2+v^2>1$; this volume, normalized in \eqref{eq:fullvolume}, is finite and positive by Proposition~\ref{prop:real}. Let $N_{\irr}(X;\Sigma)$ and $N_{\red}(X;\Sigma)$ count the irreducible and reducible orbits, respectively, of signature $s$ with $0<D(F)\le X$ of forms lying in $\Sigma_p$ for every $p$. As before, every orbit counts once, with arbitrary content.

\begin{theorem}\label{thm:all}
For every fixed $n\ge4$, signature $s$ and acceptable $\Sigma$,
\begin{equation}\label{eq:disc}
\begin{aligned}
 N_{\irr}(X;\Sigma)&=\Dvol\rho(\Sigma)X^\alpha+o(X^\alpha),\\
 N_{\red}(X;\Sigma)&=\frac{s}{n-2}\Dvol\rho^*(\Sigma)X^\alpha+o(X^\alpha).
\end{aligned}
\end{equation}
For bounded level the errors are $O(X^{\alpha-\delta})$ for some $\delta>0$. The same estimates hold upon restricting to $S_n$ and to $1\times S_{n-1}$, respectively, in their natural actions on the roots, and the orbits outside these two types together number $O_n(X^{\alpha-\delta})$ for some $\delta>0$.
\end{theorem}

With no local conditions the limiting proportion of reducible orbits is again $s/(n-2+s)$, so for $s=0$ the reducible orbits contribute only to the error term. Whenever $\rho(\Sigma)>0$ the limiting ratio is the right side of \eqref{eq:ratio} in both orderings, which differ only in the real volume, $\arch$ or $\Dvol$. The discriminant problem starts with three points on the line, since binary quadratic forms have positive-dimensional projective stabilizers and lie outside this formulation.

\subsection{Maximal orders, number fields and monic polynomials}\label{sec:intro-fields}

For nonzero $F\in V_n(\Z)$ put
\[
 Z_F\coloneqq\Proj\bigl(\Z[x,y]/(F)\bigr),\qquad
 R_F\coloneqq H^0(Z_F,\OO_{Z_F}),
\]
and likewise for $F\in V_n(\Z_p)$. We call $R_F$ \emph{maximal} if it is the integral closure of $\Z$ in the generic \'etale algebra $R_F\otimes\Q$, possibly a product of fields. Let $\varrho_n$ be the product over all primes $p$ of the probability that a form in $V_n(\Z_p)$ has discriminant not divisible by $p^2$, and $\varpi_r$ the corresponding product for monic polynomials of degree $r$ over $\Z_p$; both are computed in Section~\ref{sec:mass}.

\begin{corollary}\label{cor:two}
Let $n\ge4$. For each condition below, the estimates \eqref{eq:main} and \eqref{eq:disc} hold with the factors shown and power-saving error terms.
\[
\begin{array}{c|cc}
 \text{Condition}&\rho(\Sigma)&\rho^*(\Sigma)\\ \hline
 \text{None}&1&1\\[2pt]
 R_F\ \text{maximal}&1/(\zeta(2)\zeta(3))&1/\zeta(2)^2\\[2pt]
 \Delta(F)\ \text{squarefree}&\varrho_n&\varpi_{n-1}/\zeta(2)
\end{array}
\]
In particular, among forms with $R_F$ maximal the limiting ratio of reducible to irreducible orbits in either ordering is $\frac{s}{n-2}\frac{\zeta(3)}{\zeta(2)}$.
\end{corollary}

\begin{proof}
Apply Theorems~\ref{thm:local} and~\ref{thm:all} with the level-two tests and the mass calculations of Section~\ref{sec:mass} (Propositions~\ref{prop:max}, \ref{prop:sf} and~\ref{prop:monic}).
\end{proof}

A \emph{presentation} of a degree-$n$ number field $K$ is an integral form $F$ with $R_F\simeq\OO_K$. Put $H_{\rm pres}(K)\coloneqq\min_F H(F)$ over all presentations, with $H_{\rm pres}(K)=+\infty$ if there are none; the minimum is attained because only finitely many orbits have bounded height (Section~\ref{sec:real}).

\begin{theorem}\label{thm:fields}
Let $n\ge4$. The number of isomorphism classes of degree-$n$ number fields $K$ with $s$ real embeddings and $H_{\rm pres}(K)\le T$ is
\[
 \frac{e\arch}{2\zeta(2)\zeta(3)}T^d+O_{n,H}(T^{d-\delta})
\]
for some $\delta>0$. For squarefree field discriminant the leading coefficient is $e\arch\varrho_n/2$. Both statements also hold for fields whose normal closure has Galois group $S_n$.
\end{theorem}

\begin{corollary}\label{cor:fullfields}
For $n\ge4$ the number of isomorphism classes of degree-$n$ number fields $K$ with $s$ real embeddings and $|\Disc K|\le X$ that admit a presentation is
\[
 \frac{e \Dvol}{2\zeta(2)\zeta(3)}X^\alpha+O(X^{\alpha-\delta}).
\]
For squarefree field discriminant the leading coefficient is $e\Dvol\varrho_n/2$. Both statements also hold for fields whose normal closure has Galois group $S_n$.
\end{corollary}

\begin{corollary}\label{cor:monic}
Let $r=n-1\ge3$ and $s\ge1$. The number of monic $g\in\Z[t]$ of degree $r$ with $s-1$ real roots and $0<|\Disc(g)|\le X$, counted up to integral translation $t\mapsto t+j$, is
\[
 \frac{e s \Dvol}{(n-2)\zeta(2)} X^{1/2+1/r}+O(X^{1/2+1/r-\delta}).
\]
Requiring $\Z[t]/(g)$ to be maximal multiplies the leading constant by $1/\zeta(2)$, and requiring $\Disc(g)$ to be squarefree multiplies it by $\varpi_r$. All three estimates also hold for polynomials with Galois group $S_r$.
\end{corollary}

\subsection{Power integral bases and Thue equations}\label{sec:intro-power}

Homogenizing a polynomial of degree $n$ and multiplying by $y$ gives a form of degree $n+1$ with a marked rational root. The counts in degree $n+1$ therefore count monogenic fields and soluble Thue equations, and comparison with the counts in degree $n$ shows that both are rare among the binary fields and the forms with no local obstruction.

Here and in Sections~\ref{sec:slice}--\ref{sec:further}, $n\ge3$, and $s$ counts the real embeddings of a field or the real projective roots of a form. Write $e_j$ for the number $e$ of Section~\ref{sec:intro-notation} in degree $j$, and $C_{j,t}$ for the constant \eqref{eq:fullvolume} in degree $j$ and signature $t$, so that $e_n=e$ and $C_{n,s}=\Dvol$. Put
\[
 \alpha'\coloneqq\frac12+\frac1n,\qquad
 \alpha-\alpha'=\frac1{n(n-1)},
\]
and
\[
 A_{n,s}\coloneqq\frac{e_{n+1}(s+1)C_{n+1,s+1}}{(n-1)\zeta(2)} .
\]
Unless otherwise indicated, counts have $0<|\Disc|\le X$, constants may depend on fixed parameters, and $\delta>0$ may decrease from one assertion to the next.

\begin{theorem}\label{thm:mono}
The number of isomorphism classes of degree-$n$ fields $K$ of signature $s$ with $\OO_K=\Z[\omega]$ for some $\omega$ is
\begin{equation}\label{eq:mono}
 \frac{A_{n,s}}{2\zeta(2)}X^{\alpha'}+O(X^{\alpha'-\delta}).
\end{equation}
Outside $O(X^{\alpha'-\delta})$ fields the normal closure group is $S_n$ and all generators of $\OO_K$ are of the form $\pm\omega+j$, $j\in\Z$. Requiring squarefree field discriminant replaces $1/\zeta(2)$ by the monic squarefree density $\varpi_n$.
\end{theorem}

Bhargava, Shankar and Wang proved a lower bound of order $X^{\alpha'}$ and conjectured that the exponent is optimal \cite[Corollary~1.3]{BSWI}. Theorem~\ref{thm:mono} removes the choice of generator from a count of monic polynomials, and the factor $1/2$ in \eqref{eq:mono} comes from changing the sign of a generator.

\begin{theorem}\label{thm:thue}
Fix $c\in\Z\setminus\{0\}$. The number of $\Gamma$-orbits of integral binary $n$-ic forms $G$ of signature $s$ such that $G(x,y)=c$ has an integral solution is
\begin{equation}\label{eq:thue}
 \frac{A_{n,s}}{2}\left(\sum_{\substack{k>0\\k^n\mid c}}
           |c/k^n|^{\,2/n-1}\right)X^{\alpha'}+O_c(X^{\alpha'-\delta}).
\end{equation}
The same formula holds with group $S_n$ imposed, and for primitive solutions one keeps only $k=1$. Among the everywhere locally soluble orbits, the proportion soluble over $\Z$ is bounded above and below by positive constant multiples of $X^{-1/(n(n-1))}$. The density of integral solubility among locally soluble forms is also zero, with a power saving, when one counts coefficient vectors in a box. These density conclusions hold also for squarefree discriminants or maximal orders.
\end{theorem}

Local solubility means solubility over $\R$ and every $\Z_p$, and \eqref{eq:thue} counts a soluble orbit once, whatever its number of solutions. Akhtari and Bhargava record the conjecture that, in either ordering, $100\%$ of the forms locally representing a fixed integer do not represent it globally \cite[p.~3]{AB}. For binary cubics the two orders of magnitude are $X$ locally and $X^{5/6}$ globally.

A number field $K$ is \emph{binary} if it has a presentation (Section~\ref{sec:intro-fields}), that is, if $\OO_K\simeq R_G$ for an integral binary form $G$. Put
\[
 i(K)\coloneqq\min_{\Q(\omega)=K,\ \omega\in\OO_K}[\OO_K:\Z[\omega]] .
\]
This minimum can be much larger than the gcd of the same indices.

\begin{theorem}\label{thm:index}
Let $n\ge4$. In the family of binary fields of signature $s$, the proportion that are monogenic is asymptotic to
\[
 \frac{A_{n,s}}{2\zeta(2)B_{n,s}}\,X^{-1/(n(n-1))},\qquad
 B_{n,s}\coloneqq\frac{e_n C_{n,s}}{2\zeta(2)\zeta(3)} .
\]
A positive proportion have index form representing a common sign $1$ or $-1$ over $\R$ and every $\Z_p$. In this locally soluble family, for each $\eps>0$, all but a power-saving proportion satisfy
\[
        i(K)>|\Disc K|^{\,1/((n-1)(n+2))-\eps}.
\]
The positive proportion and the lower bound on $i(K)$ hold also within the family of binary fields of squarefree discriminant.
\end{theorem}

Swaminathan \cite{S} gives a lower bound of order $X^\alpha$ for nonmonogenic fields with this local property; Section~\ref{sec:index} gives a density formula and a growing lower bound for the least global index in the discriminant ordering. Theorems~\ref{thm:mono} and~\ref{thm:thue} use our estimates in degree $n+1$, and the comparison families use them in degree $n$; in particular, the assertions on cubic generators use the quartic tail estimate.

\subsection{The tail and the growing region}\label{sec:intro-tail}

A bound on the discriminant does not bound the other invariants, because for $n\ge4$ there are real forms of fixed discriminant and arbitrarily large invariant height (Section~\ref{sec:real}). The count by invariants alone therefore does not give the count by discriminant. We split the orbits of discriminant at most $X$ according to the size of $\htJ$ into the \emph{growing region}, where \eqref{eq:grow} below holds, and the \emph{tail}, where it fails. Put
\[
 m\coloneqq\lfloor n/2\rfloor,\qquad
 \gn\coloneqq\frac1m-\frac1{n-1},\qquad
 \tn\coloneqq k_n\gn,\qquad \dn\coloneqq\frac1{n(n-1)};
\]
these are positive for $n\ge4$.

\begin{theorem}\label{thm:tail}
For $n\ge4$, $X\ge2$, $H_0\ge X^{1/k_n}$ and $\eps>0$,
\begin{equation}\label{eq:tail}
 \#\{[F]\in V_n(\Z)/\Gamma:0<D(F)\le X,\ \htJ(F)>H_0\}
 \ll_{n,\eps} X^{\alpha+\eps}
       \left(\left(\frac{X^{1/k_n}}{H_0}\right)^{\tn}
                   +X^{-\dn}\right).
\end{equation}
On any fixed proper closed subvariety $\cW$ of the space of unordered geometric configurations, the bound $O_{n,\eps,\cW}(X^{\alpha-\dn+\eps})$ holds even without the condition on $\htJ$.
\end{theorem}

For example $\tau_5=2$ and $\tau_6=4/3$. On fixed proper subvarieties the exponent is $\alpha-\dn=1/2+1/n$, and the argument treats them all without classifying them. The exponent $\tn$ is sharp, even for irreducible forms.

\begin{corollary}\label{cor:sharp}
For each signature $s$ and each acceptable $\Sigma$ of bounded level with $\rho(\Sigma)>0$, the number of orbits of type $S_n$ of forms lying in every $\Sigma_p$ with $0<D(F)\le X$ and $\htJ(F)>X^{1/k_n+\theta}$ is
\[
 X^{\alpha-\tn\theta+o(1)}
\]
for all sufficiently small fixed $\theta>0$. The same holds for type $1\times S_{n-1}$ when $s\rho^*(\Sigma)>0$.
\end{corollary}

The lower bound comes from forms with a cluster of $m$ close roots in odd degree and two such clusters in even degree (Section~\ref{sec:lower}).

\begin{theorem}\label{thm:grow}
For $n\ge4$ the assertions of Theorem~\ref{thm:all} hold upon imposing
\begin{equation}\label{eq:grow}
 \htJ(F)\le X^{1/k_n+\theta}
\end{equation}
for every sufficiently small fixed $\theta>0$. For bounded level the permissible range of $\theta$ depends only on $n$ and the level exponent outside finitely many fixed primes.
\end{theorem}

Theorems~\ref{thm:tail} and~\ref{thm:grow} imply Theorem~\ref{thm:all} (Section~\ref{sec:finish}).

\subsection{Further results}\label{sec:intro-further}

For $n=3$ no height cutoff is needed in the discriminant ordering, but when orbits are counted without stabilizer weights a reflection contributes an extra main term to the reducible count, and the unrestricted ratio becomes $s(1+\zeta(3)/\zeta(2))$ (Proposition~\ref{prop:cubic}). For $s>0$, squarefree discriminants leave the ratio \eqref{eq:ratio} unchanged in degree four and lower it in every degree $n\ge5$ (Corollary~\ref{cor:sfbias}). The fields of Theorem~\ref{thm:fields} have independent splitting types at finitely many primes (Corollary~\ref{cor:splitfields}), and Corollary~\ref{cor:fields} counts fields with a presentation in the growing region. Whenever both families have positive leading coefficient, the normalized invariants have the same limiting distribution on reducible and irreducible orbits (Corollary~\ref{cor:dist}), and Proposition~\ref{prop:res} gives the distribution of the resultant of the rational linear factor and its cofactor among reducible orbits with one rational root, ordered by discriminant. Theorem~\ref{thm:min} counts fields of any fixed minimum index, and Corollary~\ref{cor:minima} shows that almost all of them have successive minima of prescribed size. Binary fields of squarefree discriminant give an asymptotic count of towers formed by unramified $A_n$-extensions of quadratic fields (Corollary~\ref{cor:An}), and the orbits whose discriminant has no prime factor of exponent one number $O(X^{1/2+\eps})$ (Corollary~\ref{cor:powerful}).

\subsection{Relation to earlier work}\label{sec:intro-background}

Ho, Shankar and Varma counted odd-degree forms by the Julia invariant under acceptable local conditions \cite[Theorem~3.5]{HSV}. The quartic height $\max\{|I|^3,J^2/4\}$ of \cite{SSSV} corresponds to $T^6$ in our normalization, and the ratios of the constants of \cite{SSSV} to those of \cite{BS} are $2$ for $s=4$ and $1$ for $s=2$, as $s/(n-2)$ predicts. Arango-Pi\~neros et al.\ \cite[Theorem~7.1]{AG} count classes of forms up to rational change of variables and rescaling, bounding the largest coefficient of an integral representative, whereas we keep integral equivalence and bound the invariants.

\subsection{Method of proof}\label{sec:intro-method}

Every height \eqref{eq:height} is comparable to $\htJ$, and the substitution attached to the Julia point of a form, an equivariant point of the upper half-plane, bounds the resulting coefficients by the height (Section~\ref{sec:real}). Reducing the Julia point modulo $\Gamma$ turns the count by invariants into a lattice-point count in a region bounded except for a cusp. High in the cusp, integral forms with $a_0\ne0$ are rare, while those on the hyperplane $a_0=0$ give the reducible main term (Section~\ref{sec:count}). The factor $s/(n-2)$ comes from rotating a marked real root to infinity, which relates the volume of the fundamental region to that of the slice of forms with a root at infinity (Section~\ref{sec:root}). The same change of variables over $\Q_p$ shows that the local factor of the reducible count weights each form by its number of $p$-adic roots. In both orderings the squarefree sieves of Bhargava, Shankar and Wang for binary forms \cite{BSW} and for monic polynomials \cite{BSWI} give the large-prime estimates, and with them the local conditions (Section~\ref{sec:sieve}); the second applies because the forms in the cusp have a rational linear factor.

In the growing region, the count by invariants applies with the additional real condition $|\Delta(F)|\le X$, uniformly as the condition varies; the main term then needs the integrability of a negative power of the discriminant near collisions of roots, which we prove (Section~\ref{sec:volume}). The orbits of the tail escape every fixed region, and we bound them by Diophantine geometry on the space of configurations of roots itself, which requires no polynomiality of an invariant ring.

At each prime dividing the discriminant exactly once, inertia exchanges one pair of roots, and we estimate the vanishing forced by this exchange in a logarithmic volume form on a labeled cover of the configuration space. A proper subvariety $\cW$ of dimension $d_{\cW}$ admits a dominant projection onto the configurations of $d_{\cW}+3$ labels, and choosing the projection and the two labels sent to $0$ and $\infty$ bounds the contribution of such a prime by $(1/2+1/n)\log p$ in the counting exponent. On the full configuration space the same calculation gives $\alpha\log p$, together with a further saving of $\gn\log(\htJ(F)^{2n-2}/D(F))$, proved both by comparing two divisors and by estimating archimedean distances directly (Section~\ref{sec:full}). Primes dividing the discriminant to higher powers need a different estimate, because many integral forms can have the same configuration of roots; Section~\ref{sec:fibres} bounds this multiplicity. Two Diophantine inputs turn these height estimates into counts (Section~\ref{sec:inputs}): a counting version of the truncated height inequality of \cite{V}, deduced in Section~\ref{app:count} by adapting the differential method of Ma \cite{Ma}, and the bound of Alp\"oge, Anonymous and Claude for number fields unramified outside a given set of primes \cite{RF}.

The two inputs are used in the proof of Theorem~\ref{thm:tail}, where \eqref{eq:CV} counts the root configurations and Theorem~\ref{thm:R} bounds the integral orbits over each configuration, and otherwise only in Corollaries~\ref{cor:An} and~\ref{cor:powerful}, which apply them directly. Theorems~\ref{thm:main}, \ref{thm:local}, \ref{thm:fields} and~\ref{thm:grow} and the estimates \eqref{eq:main} of Corollary~\ref{cor:two} therefore use neither input, and neither do Proposition~\ref{prop:cubic} and Corollaries~\ref{cor:splitfields}, \ref{cor:fields} and~\ref{cor:dist}. Theorems~\ref{thm:all} and~\ref{thm:tail} use both. So do the results deduced from them, namely the estimates \eqref{eq:disc} of Corollary~\ref{cor:two}, Corollaries~\ref{cor:fullfields} and~\ref{cor:monic}, Proposition~\ref{prop:res} and the upper bound in Corollary~\ref{cor:sharp}. Theorems~\ref{thm:mono}, \ref{thm:thue}, \ref{thm:index} and~\ref{thm:min} use both through Theorem~\ref{thm:tail} in degree $n+1$, which bounds the forms with a marked rational root.

For the field counts, two forms of bounded height with isomorphic rings are almost always equivalent up to sign, because the multiplication law of $R_F$ is linear in $F$ and an integral linear automorphism of $V_n$ preserving the discriminant is, up to sign, a substitution by an element of $\Gamma$ (Section~\ref{sec:fields}).

Sections~\ref{sec:real}--\ref{sec:mass} treat reduction theory and admissible heights, the real and $p$-adic volumes of forms with a marked root, and the local densities, which both orderings use. Sections~\ref{sec:count}--\ref{sec:cubic} prove Theorems~\ref{thm:main} and~\ref{thm:local} and treat cubic forms. Sections~\ref{sec:volume}--\ref{app:count} prove Theorems~\ref{thm:grow}, \ref{thm:tail} and~\ref{thm:all} and Corollary~\ref{cor:sharp}. Sections~\ref{sec:fields} and~\ref{sec:apps} deduce the results on number fields, monic polynomials and distributions, and Sections~\ref{sec:slice}--\ref{sec:further} the results on power integral bases, Thue equations and index forms, from the counts by discriminant in degrees $n$ and $n+1$.

The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.

\subsection{Notation and conventions}\label{sec:intro-notation}

From Section~\ref{sec:real} on, $n\ge3$ unless otherwise specified, and
\[
 d=n+1,\qquad r=n-1,\qquad h=\frac{n-2}{2},\qquad
 e=\begin{cases}1&n\ \text{even},\\2&n\ \text{odd},\end{cases}
\]
so that $e$ is the number of distinct images of a nonzero form under $\{\pm I_2\}$. Subscripts on $O$, $\ll$ and $\asymp$ indicate what the implied constants depend on. For a prime $p$, $v_p$ is the $p$-adic valuation and $|\cdot|_p$ the absolute value with $|p|_p=1/p$. All heights on varieties are absolute and logarithmic. In the tail argument we write $H=\htJ$.

\section{Invariant heights and reduction}\label{sec:real}

This section gives the reduction theory behind both counts: the Julia point, admissible heights and a fundamental region. The count by invariant height (Sections~\ref{sec:count}--\ref{sec:cubic}) and the growing region (Section~\ref{sec:volume}) use it throughout, and Section~\ref{sec:configuration} uses Lemma~\ref{lem:center}.

\subsection{The Julia point}\label{sec:julia}

Factor a nonzero form over $\C$ as $F=\prod_{i=1}^n \ell_i$, with row vectors $\ell_i$ of length two. For real $F$ put
\[
 P(F)=\prod_i\|\ell_i\|_2,\qquad
 \htJ(F)=\inf_{g\in\SL_2(\R)}P(F^g).
\]
The product absorbs the scalar and does not depend on the factorization, and $P$ is continuous away from zero because the unordered projective roots vary continuously and unit linear factors can be chosen locally. Alternatively, products of $n$ unit vectors form a compact set of nonzero forms, and rescaling and passing to subsequences give continuity and $P(F)\asymp_n\|F\|_\infty$.

For $z=u+iv\in\HH$ put
\[
 g_z=\begin{pmatrix}\sqrt v&u/\sqrt v\\0&1/\sqrt v\end{pmatrix}.
\]
Since $P$ is orthogonally invariant, the infimum may be taken over the $g_z$. If $F=a_0\prod_i(x-z_i y)$ with $a_0\ne0$, then
\[
 P(F^{g_z})^2=|a_0|^2v^{-n}\prod_i(v^2+|u-z_i|^2).
\]
Hence $\htJ$ is the square root of the Julia invariant normalized as in \cite[(8)]{BY}, following \cite{SC}; the product definition also covers a root at infinity. The group $\Gpm=\{g\in\GL_2(\R):|\det g|=1\}$ acts on $\HH$ by fractional linear transformations, with complex conjugation of the argument for negative determinant.

\begin{lemma}\label{lem:center}
For $\Delta(F)\ne0$ the function $z\mapsto P(F^{g_z})$ has a unique minimizer $z(F)=u(F)+iv(F)\in\HH$, the \emph{Julia point} of $F$. Both $\htJ$ and $z$ are continuous and semialgebraic on this locus, and for $g\in\Gpm$
\[
 \htJ(F^g)=\htJ(F),\qquad z(F^g)=g^{-1}z(F).
\]
Scaling $F$ leaves $z(F)$ unchanged.
\end{lemma}

\begin{proof}
We prove properness and strict convexity along geodesics. By singular value decomposition and right orthogonal invariance, a point tending to infinity in the symmetric space is represented by $k\diag(t,t^{-1})$ with $k\in\mathrm{SO}_2(\R)$ and $t\to\infty$, where we may assume that $k$ converges. At most one limiting linear factor has zero first coordinate, so after the substitution at least $n-1$ factors have norm $\gg_F t$ and the last $\gg_F t^{-1}$. This proves properness, also along convergent sequences of forms with nonsingular limit (take convergent factorizations), so a minimum exists.

Any two points lie on one translate of the diagonal geodesic, by singular value decomposition of the matrix relating them. Along it $\log P$ is a sum of terms $\frac12\log(Ae^{2w}+Be^{-2w})$ with $A,B\ge0$ and $A+B>0$, each convex, and strictly so if $AB>0$. At most two distinct factors are coordinate axes, so the minimum is unique, and compactness then gives continuity. A factorization over $\C$ is encoded by polynomial equations in real and imaginary parts, and the minimum condition by quantifiers over $u\in\R$ and $v>0$, so real quantifier elimination gives semialgebraicity. Finally, $gg_z$ and $g_{gz}$ differ on the right by an orthogonal matrix, proving the transformation laws.
\end{proof}

\subsection{Admissible heights}\label{sec:admissible}

Call a function $H$ on the nonsingular locus an \emph{admissible} height if it is positive, continuous, semialgebraic and $\Gpm$-invariant, and satisfies $H(tF)=|t|H(F)$ and $H(F)\gg_H\htJ(F)$. The results of the count by invariant height hold for all such heights, since no choice of independent coordinates on an invariant quotient enters the lattice count. In Section~\ref{sec:extra}, Proposition~\ref{prop:H} and the count by discriminant, $H$ can be any fixed admissible height with $H\asymp_H\htJ$, and the tail and sharpness statements use $\htJ$ itself.

The height $\htJ$ is admissible, and by the following lemma so is the height \eqref{eq:height}.

\begin{lemma}\label{lem:compare}
For \eqref{eq:height}, including the choice of a homogeneous system of parameters, one has $H\asymp_H\htJ$ on nonsingular forms.
\end{lemma}

\begin{proof}
We prove the upper bound, then minimize $H$ on a compact set. For a homogeneous $\SL_2$-invariant $I$ of degree $a$, factoring out the scalar matrix $(\det g)^{1/2}I_2$ over $\C$ gives $I(F^g)=(\det g)^{na/2}I(F)$. The exponent is integral for a nonzero invariant, by the action of $-I_2$, so the absolute values are $\Gpm$-invariant. Evaluating on $F^{g_{z(F)}}$ proves $H\ll_H\htJ$.

The set
\[
 \{f\in V_n(\R):P(f)=1,\ P(f^g)\ge1\ \text{for all }g\in\SL_2(\R)\}
\]
is compact, by the unit-factor description. No such $f$ has a root of multiplicity greater than $n/2$, since such a root would be real, and after rotating it to infinity, the substitution $\diag(t,t^{-1})$ would make $P$ tend to zero as $t\to\infty$.

Some positive-degree invariant is nonzero at every form with all multiplicities at most $n/2$. To see this, write two copies of each of the $n$ labeled factors, grouping proportional factors consecutively, and pair position $j$ with position $j+n$ for $1\le j\le n$. Each block has length at most $n$, so the pairs are nonproportional and the product $M$ of the $n$ determinants is nonzero, of degree two in each labeled factor. By Newton's identities, one of the power sums of degrees $1,\ldots,n!$ of the values of $M$ under all permutations of the labels is nonzero. This gives a symmetric invariant, multihomogeneous of the same positive degree $a$ in each factor.

Such polynomials descend to polynomials of degree $a$ in the coefficients. Pullback by multiplication of the factors is injective, by factorization over $\C$, and its target, the symmetric tensors in $n$ copies of the space of binary forms of degree $a$, has the dimension $\binom{n+a}{n}$ of the source. As the descent respects invariance, the generators have no common zero on our compact set. The same holds for parameters, since the invariant ring is a finite graded module over their polynomial algebra: modulo the positive-degree parameters the quotient is finite dimensional, and each positive-degree homogeneous element is nilpotent. Applying the positive minimum of $H$ on this set to $F^{g_{z(F)}}/\htJ(F)$ proves the result.
\end{proof}

The discriminant does not control the invariant height. For small $\eps>0$ the forms $(x^2-\eps y^2)\prod_{j=1}^{n-2}(x-jy)$ have discriminant tending to zero. When $n\ge4$ their limit has no root of multiplicity greater than $n/2$, so some invariant stays bounded away from zero, and homogeneity gives unbounded invariant height at fixed absolute discriminant over $\R$.

Even a positive lower bound on $H$ need not restore finiteness on the singular locus. For $n=2l\ge4$ the forms $y^l(x^l+a y^l)$, $a=1,2,\ldots$, all have the invariants of $x^l y^l$, by a diagonal limit, and some invariant is nonzero by the pairing argument of Lemma~\ref{lem:compare}. They are pairwise inequivalent, because an equivalence must fix the unique multiple root at infinity, and the coefficient of $x^{l-1}y^{l+1}$ then forces its translation part to vanish, preserving $a$.

For quartics $F=a_0x^4+a_1x^3y+a_2x^2y^2+a_3xy^3+a_4y^4$ one can use
\[
 I=12a_0a_4-3a_1a_3+a_2^2,\qquad
 J=72a_0a_2a_4+9a_1a_2a_3-27a_0a_3^2-27a_1^2a_4-2a_2^3 .
\]
Their transformation laws, with determinant exponents four and six, follow by substitution for diagonal matrices, the interchange of variables and $x\mapsto x+ty$; expanding the discriminant gives $27\Delta=4I^3-J^2$. The height $H_4=\max(|I|^{1/2},|J|^{1/3})$ is admissible, as also follows directly from the compactness argument. If $I=J=0$, then $\Delta=0$, and moving a repeated root to infinity over $\C$ gives $a_0=a_1=0$, whence $I=a_2^2=0$ and the root is at least triple. Thus $I$ and $J$ have no common zero on the compact normalized set. For cubics we may take $H=|\Delta|^{1/4}$, since a multiple root already has multiplicity greater than $3/2$.

\subsection{A fundamental region in coefficient space}\label{sec:fundamental}

We choose orbit representatives by their Julia points and bound their coefficients in the cusp. Let $V_{n,s}$ be the real nonsingular locus with $s$ real roots. The interior of the modular region folded by reflection is
\[
 \halfdom=\{u+iv\in\HH:0<u<1/2,\ u^2+v^2>1\}.
\]
To move a point into its closure, maximize the imaginary part by minimizing $|cz+d|$ over primitive integral pairs, then translate and reflect into $0\le u\le1/2$; inversion gives $|z|\ge1$. Conversely, for an interior point, $|cz+d|>1$ when $c\ne0$ and $(c,d)$ is primitive, by $v>\sqrt3/2$ and the defining inequalities. Applied to a matrix and its inverse, this shows that two interior points in one orbit coincide and the matrix is $\pm I_2$. By the non-strict version, no interior point is equivalent to a boundary point. Define
\begin{equation}\label{eq:arch}
 V=\vol\{F\in V_{n,s}:H(F)\le1,\ z(F)\in\halfdom\},\qquad
 \arch=V/e,
\end{equation}
with Lebesgue measure on the $d$ coefficients. The volume is positive by continuity, since the Julia point of any form with $s$ real roots can be moved into $\halfdom$ and its height scaled below one.

Call $\widehat F\coloneqq F^{g_{z(F)}}=\sum \widehat a_i x^{n-i}y^i$ the \emph{reduced form} of $F$. For $H(F)\le T$, admissibility gives $|\widehat a_i|\ll_H T$, and inverting the substitution yields, with $z(F)=u+iv$,
\begin{equation}\label{eq:box}
 F=\sum_{i=0}^n \widehat a_i v^{i-n/2}(x-u y)^{n-i}y^i,\qquad
 |a_i|\ll_{H,C} T U^{i-n/2}\quad
 (U\le v\le 2U,\ |u|\le C U).
\end{equation}
Evaluating the discriminant on $\widehat F$ gives $|\Delta(F)|\ll_H T^{2n-2}$.

\begin{lemma}\label{lem:tails}
For $U\ge1$ consider forms with $H(F)\le T$, $U\le v(F)<2U$ and $|u(F)|\le1$. Their volume is $O_H(T^d/U)$. Among integral ones, the number with $a_0\ne0$ is $O_H(T^d/U)$, and the number with $a_0=0$ is
\[
 O_H(T^d/T_U),\qquad T_U\coloneqq T U^{-h}.
\]
The latter count vanishes if $T_U$ is sufficiently small.
\end{lemma}

\begin{proof}
Translations of $x$ by $3jy$ for $0\le j\le\lfloor U\rfloor$ preserve volume and the integral lattice, and the images, disjoint by their $u$-coordinates, satisfy \eqref{eq:box} with a fixed $C$. The product of the $d$ box scales is $T^d$. If $a_0\ne0$ is integral, the shortest scale $TU^{-n/2}$ is bounded below, giving the same bound for the integral points of the enlarged box. Dividing by the number of translates proves the first two bounds.

When $a_0=0$, nonsingularity gives $a_1\ne0$. The remaining scales are $T_U U^j$ for $0\le j\le r$, so $T_U\gg_H1$ is necessary. Dividing the product of these scales by $U$ gives $T_U^n U^{r(r+1)/2-1}=T^d/T_U$.
\end{proof}

Summing the volume bound dyadically proves $V<\infty$, and the integral bounds give finiteness at every fixed height, since either $TU^{-n/2}\gg_H1$ or $TU^{-h}\gg_H1$ is necessary.

\begin{remark}
For algebraic coefficients of the $I_i$ and algebraic weights in \eqref{eq:height}, the volume in \eqref{eq:arch} is computable to any prescribed accuracy. An integer upper bound $A$ for $|\widehat a_i|$ at $H\le1$ exists by Lemma~\ref{lem:compare} and is found by testing successive integers via real quantifier elimination. For $U\ge1$ the translates in the proof of Lemma~\ref{lem:tails} have $|u|\le4U$, so \eqref{eq:box} bounds their $i$th coefficient by $K U^{i-n/2}$ with $K=(n+1)16^n A$. The volume for $v\ge M\ge1$ is at most $2(2K)^d/M$. Truncating at a sufficiently large integer $M$, we bound the remaining volume from inside and outside by rational cubes, testing inclusion and intersection by quantifier elimination; the bounds converge because the truncated region is bounded with boundary of measure zero.
\end{remark}

The lattice counts below use one estimate. For a fixed semialgebraic family of subsets $E\subset[-K,K]^a$ with $K\ge1$, a translated grid of spacings $0<q_i\le1$ satisfies
\begin{equation}\label{eq:grid}
 \left|\left(\prod_i q_i\right)\#(E\cap\mathrm{grid})-\vol(E)\right|
 \ll K^{a-1}\sum_i q_i .
\end{equation}
After quantifier elimination, each coordinate line cuts out a bounded number of intervals and points, uniformly in the other coordinates and parameters, so on each line the weighted sum differs from the integral by $O(q_i)$. Replacing integrals by sums one coordinate at a time, and bounding either measure of every remaining interval $[-K,K]$ by $O(K)$, gives \eqref{eq:grid}, also for lower dimensional sets. All regions used below belong to fixed semialgebraic families, the real-root conditions included, by factorization over $\C$.

\section{Marking a root over the real and local fields}\label{sec:root}

Marking a root relates all forms to the hyperplane $a_0=0$.
The real identity
\eqref{eq:polar} gives the factor $s/(n-2)$ in the reducible counts by
invariant height (Sections~\ref{sec:count} and~\ref{sec:sieve}) and,
through the growing region, by discriminant (Section~\ref{sec:volume},
Proposition~\ref{prop:res}). The local identity \eqref{eq:rootmass}
computes the root-weighted measure $\rho_p^*$ of both counts.

On $a_0=0$ write
\[
 F_{m,b}=yG_{m,b},\qquad
 G_{m,b}=m x^r+\sum_{j=1}^r b_j x^{r-j}y^j .
\]
Nonsingular forms have $m\ne0$. Put
\[
 f_c=y\left(x^r+\sum_{j=2}^r c_j x^{r-j}y^j\right),\qquad
 W=\int_{\R^{r-1}}\one_{\{f_c\in V_{n,s},\, H(f_c)\le1\}}\,\dd c ,
\]
and let $W_\eps$ be the same volume with $v(f_c)\ge\eps$. The
normalizations of $V$ and $W$ matter because the lattice counts have
different dimensions. The hyperplane count of
Section~\ref{sec:count-cusp} uses the following bounds.

\begin{lemma}\label{lem:slice}
We have $W<\infty$ and, for $0<\eps\le1$, $W-W_\eps\ll_H\eps^{r-1}$
and $|c_j|\ll_H\eps^{-h(j+1)}$ on the region defining $W_\eps$.
\end{lemma}

\begin{proof}
In \eqref{eq:box}, the coefficient of $x^ry$ gives
$1=\widehat a_1v^{-h}$, so $v\ll_H1$, and the vanishing coefficient of
$x^{r-1}y^2$ gives $ru=\widehat a_2v^{1-h}$. The remaining coefficients then give $|c_j|\ll_H v^{j-h}(1+|u|/v)^j\ll_H\eps^{-h(j+1)}$ for
$v\ge\eps$.

On the band $U\le v(f_c)<2U$, the substitution $x\mapsto x+ty$ with
$t\in[u(f_c),u(f_c)+U]$ moves the Julia point to $|u|\le U$. At $m=1$ the
map $(t,c)\mapsto b$ is injective and triangular with absolute Jacobian
$r$, since $b_1=rt$, and $|b_j|\ll_HU^{j-h}$ for all $j$,
so the band has $c$-volume
\[
 \ll_H U^{-1}\prod_{j=1}^r U^{j-h}=U^{r-1}.
\]
Dyadic summation down to zero proves the other two bounds.
\end{proof}

\begin{proposition}\label{prop:arch}
We have
\begin{equation}\label{eq:polar}
 sV=(n-2)r\,\zeta(2) W .
\end{equation}
\end{proposition}

\begin{proof}
Both sides vanish when $s=0$. Otherwise we mark a real root,
rotate it to infinity, rescale onto the slice and integrate.

Write $F=F_{m,b}^{k_\phi^{-1}}$, where $k_\phi$, $\phi\in[0,\pi)$, is the rotation
carrying $[1:0]$ to the marked root. The map
$(\phi,m,b)\mapsto F$ is $s$-to-one on $V_{n,s}$ and has absolute
Jacobian $|m|$: at $\phi=0$ the $\phi$-derivative has
$x^n$-coefficient $\pm m$ and the $(m,b)$-derivatives are the coordinate
vectors of $a_0=0$, while rotation has determinant one on coefficient
space.

Put $\Lambda=|m|^{-1/h}$ and replace $b$ by $(t,c)$ through
\begin{equation}\label{eq:center}
 F_{m,b}=m y\left((x+t y)^r+
           \sum_{j=2}^r \Lambda^j c_j(x+t y)^{r-j}y^j\right).
\end{equation}
This is $\sg(m)$ times $f_c$ transformed by
$\diag(\Lambda^{-1/2},\Lambda^{1/2})$, then by $x\mapsto x+ty$, so
$H(F_{m,b})=H(f_c)$ and $z(F_{m,b})=\Lambda z(f_c)-t$. At fixed $m$ the
triangular Jacobian of $(t,c)\mapsto b$ is $r|m|^r\Lambda^{dh}$; multiplied
by $|m|$ it gives $r/|m|$, as $\Lambda^{dh}=|m|^{-d}$. The two signs of
$m$ give a factor $2$, and $|\dd m|/|m|=h\,\dd\Lambda/\Lambda$ with the limits in increasing order.

For fixed $c$ the remaining integral is
\begin{align*}
 &\int_0^\pi\int_0^\infty\int_\R
     \one_{\halfdom}\bigl(k_\phi(\Lambda z(f_c)-t)\bigr)
          \,\dd t\,\frac{\dd\Lambda}{\Lambda}\,\dd\phi\\
 &\qquad=\int_{\halfdom}\left(\int_0^\pi
      \im(k_\phi^{-1}z)\,\dd\phi\right)\frac{\dd u\,\dd v}{v^2},
\end{align*}
because $w=\Lambda z(f_c)-t$ gives
$\dd t\,\dd\Lambda/\Lambda=\dd\re(w)\,\dd\im(w)/\im(w)$ and hyperbolic
area is rotation invariant. Since $\im(k_\phi^{-1}z)=v/|\cos\phi-z\sin\phi|^2$, the
substitution $a=\cot\phi$ turns the inner integral into
$\int_\R v\,\dd a/((a-u)^2+v^2)=\pi$. The region $\halfdom$ has hyperbolic area
$\int_0^{1/2}(1-u^2)^{-1/2}\dd u=\pi/6$, so the full integral is
$2rhW\pi^2/6$, as claimed.
\end{proof}

\subsection{The local identity}\label{sec:root-local}

Marking a root in $\PP^1(\Q_p)$ gives the local analogue of
\eqref{eq:polar}. All local sets are $\GL_2(\Z_p)$-invariant. For
$k\ge0$ put
\[
 \nu_p(k;\Sigma_p)=\int_{\Z_p^r}\one_{\Sigma_p}(F_{p^k,b})\,\dd b.
\]
Scaling $y$ by a unit multiplies $m$ and each $b_j$ by units, so every
$m$ with $v_p(m)=k$ gives the same value in place of $p^k$.

\begin{proposition}\label{prop:local}
For every prime $p$ and invariant Borel set $\Sigma_p$,
\begin{equation}\label{eq:rootmass}
 \rho_p^*(\Sigma_p)
  =(1+p^{-1})\int_{\Z_p^{1+r}}|m|_p\one_{\Sigma_p}(F_{m,b})\,\dd m\,\dd b
  =(1-p^{-2})\sum_{k\ge0}p^{-2k}\nu_p(k;\Sigma_p).
\end{equation}
In particular $\rho_p^*(V_n(\Z_p))=1$.
\end{proposition}

\begin{proof}
We partition $\PP^1(\Q_p)$ into $[1:t]$ for $t\in\Z_p$ and $[t:1]$ for
$t\in p\Z_p$, parametrize forms with a marked root in each chart, and
integrate. In the first chart the map
\[
 (t,m,b)\longmapsto F_{m,b}(x,y-tx)
\]
is such a parametrization; its inverse is an integral
substitution followed by division by $y$. Its Jacobian has absolute
value $|m|_p$ (differentiate the $x^n$-coefficient at $t=0$ and
translate), and swapping $x$ and $y$ treats the second chart. Off the
discriminant locus the number of preimages is the number of roots in
the chart, and this locus and its preimage are null, like every zero
set of a nonzero polynomial (by induction and Fubini).

The change-of-variables formula with multiplicity follows by refining a
countable cover by small balls of injectivity into disjoint pieces.
Around a point with invertible derivative $A$, move the point and its
image to zero and apply $A^{-1}$. On a small enough ball the result is
the identity plus a strict contraction vanishing at zero, which by the
contraction principle maps that ball and each subball bijectively onto
balls of equal radius. Undoing $A^{-1}$ multiplies measure by
$|\det A|_p$.

Invariance removes $t$ from the integrand, and the two chart measures
sum to $1+p^{-1}$, proving the first formula. Decomposing $m$ by
valuation proves the second.
\end{proof}

For the cusp count (Section~\ref{sec:count-cusp}) with conditions at a
finite set $S$ of primes, unique factorization and absolute convergence give
\begin{equation}\label{eq:series}
 \sum_{m\ge1}\frac{1}{m^2}\prod_{p\in S}
       \nu_p(v_p(m);\Sigma_p)
   =\zeta(2)\prod_{p\in S}\rho_p^*(\Sigma_p),
\end{equation}
even if some terms of valuation zero vanish.

\section{The order and its local densities}\label{sec:mass}

This section computes, by counting divisors on $\PP^1_{\F_p}$, the
local densities of both counts: those of the families in
Corollary~\ref{cor:two}, the measures $\rho_p^*$ on the hyperplane
used in the cusp, and the large-prime bounds of the sieve in
Section~\ref{sec:sieve}.

\subsection{The ring of global functions}\label{sec:ring}

We record the construction of Birch and Merriman \cite{BM} and
Nakagawa \cite{Nak} in Wood's geometric form
\cite[Equation~(2.2) and Theorem~2.4]{Wood}.

\begin{lemma}\label{lem:ring}
Let $A$ be $\Z$, $\Z_p$, or a field, and let $0\ne F\in V_n(A)$.
The ring $R_F$ of global functions on $Z_F\subset\PP^1_A$ is free
over $A$ with basis $1,\xi_1,\ldots,\xi_{n-1}$. On the chart $y\ne0$,
with $t=x/y$, one has
\begin{equation}\label{eq:basis}
 \xi_i=a_0t^i+a_1t^{i-1}+\cdots+a_{i-1}t.
\end{equation}
With $\xi_n=-a_n$ and $a_j=0$ for $j>n$, the products for
$1\le i\le j\le n-1$ are
\begin{equation}\label{eq:laws}
 \xi_i\xi_j=-\sum_{k=1}^{i}a_{i+j-k}\xi_k+
       \sum_{k=j+1}^{\min(i+j,n)}a_{i+j-k}\xi_k .
\end{equation}
The discriminant in this basis is $\Delta(F)$. In particular,
formation of $R_F$ commutes with base change from $\Z$ to $\Z_p$ or
$\Q$.
\end{lemma}

\begin{proof}
We compute $R_F$ by cohomology and check the identities generically.
Since $A$ is a domain and $F\ne0$, the sequence
\[
 0\longrightarrow\OO(-n)\xrightarrow{\ F\ }\OO
   \longrightarrow\OO_{Z_F}\longrightarrow0
\]
on $\PP^1_A$ is exact, and the two standard charts give
$H^0(\OO)=A$, $H^0(\OO(-n))=H^1(\OO)=0$ and
\[
 H^1(\OO(-n))=
 A[t,t^{-1}]/\bigl(A[t]+t^{-n}A[t^{-1}]\bigr).
\]
On $x\ne0$ the expression $-\sum_{\mu=i}^n a_\mu t^{i-\mu}$ for
$\xi_i$ differs from \eqref{eq:basis} by $t^{i-n}F(t,1)$, so the two
glue on $Z_F$. Up to a common sign, the connecting homomorphism maps
$\xi_i$ ($1\le i<n$) to the class of $t^{i-n}$. These classes form a basis of
$H^1(\OO(-n))$, and the cohomology sequence gives the basis assertion.

The basis argument applies over the polynomial ring in the $a_i$, so
by freeness we may check the identities over its fraction field. There
$a_0\ne0$, so $Z_F$ lies in $y\ne0$ and $R_F$ is the quotient by
$F(t,1)$. Extending \eqref{eq:basis} to
$k\ge n$ gives $\xi_n=-a_n$ and $\xi_k=0$ for $k>n$, and expansion gives
\begin{align*}
 \sum_{\mu=0}^{i-1} a_\mu\xi_{i+j-\mu}-\xi_i\xi_j
 &=\sum_{\mu=0}^{i-1}\sum_{\ell=j}^{i+j-\mu-1}
     a_\mu a_\ell t^{i+j-\mu-\ell}
 =\sum_{k=1}^{i}a_{i+j-k}\xi_k,
\end{align*}
which is \eqref{eq:laws}. Evaluated at the $n$ distinct generic roots,
the basis has determinant $a_0^{n-1}$ times a Vandermonde determinant,
whose square, the trace discriminant, is $\Delta(F)$. Both identities
specialize to every nonzero form, because the sections specialize to
the basis on both charts.
\end{proof}

For $F$ over $\Z$ write $K_F=R_F\otimes\Q$; the two charts also
control the size of its embeddings in Section~\ref{sec:fields}.

\subsection{Maximality as a condition modulo
\texorpdfstring{$p^2$}{p\textasciicircum 2}}\label{sec:maxmod}

Maximality at $p$ depends only on $F$ modulo $p^2$.
Let $\Mset_p$ be the set of
$p$-adic forms with nonzero discriminant whose ring is the maximal
$\Z_p$-order in its generic algebra. Substitution and negation
preserve $Z_F$ up to isomorphism. For an order $R$ with maximal
order $\widetilde R$ in an \'etale algebra, a change of basis in the
trace pairing gives
\begin{equation}\label{eq:index}
 \Disc(R)=[\widetilde R:R]^2\Disc(\widetilde R),
\end{equation}
as ideals over $\Z_p$. Hence $\Dset_p\subseteq\Mset_p$. An index is
one exactly when all its local valuations vanish, so the family
$(\Mset_p)_p$ characterizes maximality of $R_F$.

\begin{lemma}\label{lem:reg}
If $\bar F=F\bmod p$ is zero, then $F\notin\Mset_p$. Otherwise let
$\divi(\bar F)=\sum_P m_PP$, of degree $n$ on $\PP^1_{\F_p}$, with $P$
running over closed points and $f_P=[\kappa(P):\F_p]$. Then $\Mset_p$ is determined modulo $p^2$ and
\begin{equation}\label{eq:reg}
 \Pr(F\in\Mset_p\mid\bar F)
       =\prod_{m_P\ge2}(1-p^{-f_P}).
\end{equation}
\end{lemma}

\begin{proof}
We reduce maximality to regularity of $Z_F$ at its closed points.
Forms of discriminant
zero are excluded from $\Mset_p$. For $F=pF_1$ of nonzero discriminant
the generic schemes agree, and \eqref{eq:basis} gives $R_F=\Z_p+pR_{F_1}$, of index
$p^{n-1}$ in $R_{F_1}$.

If $\bar F\ne0$, both fibers of the projective scheme $Z_F$ over
$\Z_p$ are finite, so the morphism is proper and quasi-finite, hence
finite, and $Z_F=\Spec R_F$ is finite flat by Lemma~\ref{lem:ring}.
We claim that $R_F$ is maximal with \'etale
generic fiber exactly when every local ring at a closed point is
regular. A maximal order is a product of discrete valuation rings.
Conversely, one-dimensional regular local rings are discrete valuation
rings, so $R_F$ is reduced and integrally closed in its total quotient
algebra. Its generic fiber is reduced, hence \'etale in
characteristic zero, and its elements integral over $\Z_p$ are integral
over $R_F$, hence in $R_F$.

At $P$ the ambient local ring of $\PP^1_{\Z_p}$ is regular of
dimension two, with maximal ideal $\mathfrak m_P$ generated by $p$ and
a lift of a uniformizer of the special fiber. In a trivialization of
$\OO(n)$ near $P$, comparing cotangent dimensions shows that the
quotient by $F$ is regular precisely when $F\notin\mathfrak m_P^2$,
which holds at every simple zero. At a multiple zero the class of $F$
in $\mathfrak m_P/\mathfrak m_P^2$ is a scalar multiple of $p$, and
replacing a fixed lift by $F+pG$ adds $\bar G(P)$ to that scalar in the chosen trivialization, so only
coefficients modulo $p^2$ matter.

Let $E=\sum_{m_P\ge2}P$. Evaluating $\bar G$ at these points is a
linear map to the sum of the residue fields, surjective because its
cokernel injects into $H^1(\PP^1_{\F_p},\OO(n)(-E))=0$ (by the
two-chart calculation, as $\deg E\le n/2$). The values are therefore
uniform and independent, and avoiding one value at each point
proves \eqref{eq:reg}.
\end{proof}

\begin{proposition}\label{prop:max}
For every prime $p$ and every $n\ge3$ one has
$\rho_p(\Mset_p)=(1-p^{-2})(1-p^{-3})$.
\end{proposition}

\begin{proof}
Each effective divisor of degree $n$ is the divisor of exactly $p-1$
nonzero forms in $V_n(\F_p)$, which differ by scalars. Since a divisor
is a multiplicity at infinity and a monic polynomial for its
affine part, effective divisors have generating function
\[
 Z(u)=\prod_P(1-u^{f_P})^{-1}=\frac{1}{(1-u)(1-pu)}.
\]
The probabilities in \eqref{eq:reg} replace each Euler factor by
\[
 1+u^{f_P}+(1-p^{-f_P})\sum_{j\ge2}u^{jf_P}
 =\frac{1-p^{-f_P}u^{2f_P}}{1-u^{f_P}},
\]
giving
\[
 \frac{Z(u)}{Z(u^2/p)}=\frac{(1+u)(1-u^2/p)}{1-pu}.
\]
For $n\ge3$ its coefficient of $u^n$ is $p^n(1+p^{-1})(1-p^{-3})$, and
multiplication by $(p-1)/p^{n+1}$ gives the assertion.
\end{proof}

Globally, for $F\in V_n(\Z)$ with $\Delta(F)\ne0$, $R_F$ is maximal if
and only if $Z_F$ is regular. For primitive $F$ this is the regularity test
above, because at a closed point the test uses only the equation modulo
the square of the maximal ideal, which base change to $\Z_p$ preserves,
and regularity at closed points implies it at their generizations. If
$F=p^aF_1$ with $a\ge1$ and $\bar F_1\ne0$, then $F$ lies in the square
of the ambient maximal ideal at any closed zero of $\bar F_1$, which
exists since the degree is positive. Counting maximal orders thus
counts regular divisors on $\PP^1_\Z$.

\subsection{Discriminant valuation zero or one}\label{sec:sfmod}

The same method gives the density of $\Dset_p$.

\begin{proposition}\label{prop:sf}
For $n\ge3$ and $w=1/p$ one has
\begin{equation}\label{eq:alpha}
 \rho_p(\Dset_p)=\varrho_n(p)=
 \begin{cases}
 3/8 & p=2,\\
 (1-w^2)^2 & p>2,\ n=3,\\
 (1-w)^2(1+w)(1+w-w^2)& p>2,\ n\ge4 .
 \end{cases}
\end{equation}
In particular $1-\rho_p(\Dset_p)\ll p^{-2}$ uniformly in $n$.
\end{proposition}

\begin{proof}
We find the reductions admitting lifts with $p^2\nmid\Delta(F)$ and
the proportion of such lifts, and count these reductions.
If $\bar F=0$, homogeneity gives $p^2\mid\Delta(F)$.
Otherwise $R_F$ is finite flat, as in the proof of
Lemma~\ref{lem:reg}, and over $\overline{\F}_p$ its reduction is a
product of factors $\overline{\F}_p[z]/(z^m)$, one for each geometric
root of multiplicity $m$. On such a factor the trace of multiplication
by $a$ is $m a(0)$, so the trace pairing has rank one if $p\nmid m$
and rank zero otherwise. If the total rank is at most $n-2$, at least
two elementary divisors of the integral trace matrix are divisible by
$p$, so $p^2\mid\Delta(F)$. Apart from reduced divisors, which give
unit discriminant, this leaves only odd $p$ and divisors with one
double geometric root, rational by Frobenius invariance, and all other
roots simple.

For this type, a proportion $1-p^{-1}$ of lifts have discriminant
valuation one. To see this, lift the idempotent of the double point to
the finite complete algebra $R_F$ by Hensel's lemma for $x^2-x$; it
splits off a factor of unit discriminant. In the rank-two factor a lift
$z$ of the nilpotent coordinate gives, by reduction modulo $p$, a basis
$1,z$ with equation $z^2+bz+c=0$, where $b,c\in p\Z_p$. Its
discriminant $b^2-4c$ has valuation one exactly when $c\notin p^2\Z_p$,
that is, when the equation has nonzero linear part at $(p,z)$. This is
regularity, and Lemma~\ref{lem:reg} gives the proportion.

Reduced divisors have generating function
\[
 \prod_P(1+u^{f_P})=\frac{Z(u)}{Z(u^2)}
             =\frac{(1+u)(1-pu^2)}{1-pu}.
\]
Its degree-$n$ coefficient is $p^n-p^{n-2}$ for $n\ge3$, so the density
of unit discriminants is
\begin{equation}\label{eq:unit}
 u_n(p)=(1-p^{-1})(1-p^{-2}).
\end{equation}
This gives $3/8$ at $p=2$, where no other type contributes. For odd
$p$ there are $p+1$ choices of double point, whose complement is an
affine line, so the rest of the divisor is a squarefree monic
polynomial of degree $n-2$. By unique factorization the number
$\sigma_j$ of these in degree $j$ is the coefficient of $u^j$ in
$(1-pu^2)/(1-pu)$. Thus $\sigma_1=p$ and
$\sigma_j=p^j-p^{j-1}$ for $j\ge2$. Altogether
\begin{equation}\label{eq:double}
 \varrho_n(p)=u_n(p)+
       (1-p^{-1})\,\frac{(p-1)(p+1)\sigma_{n-2}}{p^{n+1}}
       \qquad(p>2).
\end{equation}
Substitution gives the two formulas for odd $p$, whose deficits from
one are $O(p^{-2})$ by expansion.
\end{proof}

\begin{remark}\label{rem:quartic}
For $n=4$ the rest of the divisor has degree two, so
$\sigma_2=p^2-p$. With $w=1/p$, the factor printed in
\cite[Proposition~A.1]{BSW} exceeds \eqref{eq:double} by
\[
 (1-w)^2\bigl[(1+2w-2w^4+w^5)-(1+w)(1+w-w^2)\bigr]
 =w^3(1-w)^4.
\]
Of the $3^5$ quartics
modulo $3$, $144$ have
reduced divisor and $4\cdot2\cdot6=48$ have just one double point.
Hence $144\cdot3^5+48\cdot2\cdot3^4=42768$ of the $9^5$ quartics
modulo $9$ have discriminant nonzero modulo $9$, a proportion
$176/243$. Only the large-prime bound of \cite{BSW} is needed here.
\end{remark}

\subsection{The local factors on the hyperplane}\label{sec:hyperplane}

We compute $\rho_p^*$ by \eqref{eq:rootmass}, which integrates over
the forms $F_{m,b}=yG_{m,b}$. The identity
\begin{equation}\label{eq:discmark}
 \Delta(F_{m,b})=m^2\Delta(G_{m,b})
\end{equation}
follows from the product of the determinants with the factor $y$. If
$p\mid m$, squarefreeness fails at $p$, and so does maximality,
because $yG_{m,b}$ lies in the square of the maximal ideal at $[1:0]$
in the special fiber (by Lemma~\ref{lem:reg} if the reduction is
zero). For unit $m$ the point at infinity is disjoint from the other
component, which lies in $y\ne0$, so over $\Z_p$
\[
 R_{F_{m,b}}\simeq\Z_p\times\Z_p[t]/(m^{-1}G_{m,b}(t,1)).
\]
For uniform $b$ the non-leading coefficients of this monic polynomial
are independent and uniform.

\begin{proposition}\label{prop:monic}
For $r\ge2$ let
\[
 \sigma^\circ_j(p)=[u^j]\frac{1-pu^2}{(1-pu)(1+u)},\qquad
 \varpi_r(p)=1-p^{-1}+
   \one_{\{p>2\}}(1-p^{-1})\frac{p\,\sigma^\circ_{r-2}(p)}{p^r}.
\]
Then $\varpi_r(p)$ is the probability that the discriminant of a monic
polynomial of degree $r$ over $\Z_p$ has valuation at most one.
The local factors for
Corollary~\ref{cor:two} are
\[
 \rho_p^*(\Mset_p)=(1-p^{-2})^2,\qquad
 \rho_p^*(\Dset_p)=(1-p^{-2})\varpi_r(p).
\]
\end{proposition}

\begin{proof}
Reductions of monic polynomials are effective divisors on the affine
line, counted by $Z_a(u)=(1-pu)^{-1}$. Lifts add $p$
times an arbitrary polynomial of degree at most $r-1$,
so interpolation at the repeated points is surjective by the remainder
theorem. The probabilities of Lemma~\ref{lem:reg} therefore give
$Z_a(u)/Z_a(u^2/p)=(1-u^2)/(1-pu)$, and dividing the degree-$r$
coefficient by $p^r$ gives $1-p^{-2}$.

The reduction is squarefree with probability $1-p^{-1}$. For valuation
one, choose a double root in $p$ ways and a reduced divisor avoiding
it. Removing that point's factor $1+u$ from the series for reduced
divisors gives their number $\sigma^\circ_{r-2}(p)$, and the lift
calculation of Proposition~\ref{prop:sf} yields the stated
formula, including at $p=2$. Only $k=0$ survives in
\eqref{eq:rootmass}, which proves both formulas.
\end{proof}

Since $0\le L_p\le n$ almost everywhere, for any acceptable family
the deficits from one of both local densities are $O_n(p^{-2})$ outside
its finite exceptional set, so the products converge, to positive
limits when no individual factor vanishes. For $n=4$ the two
squarefree densities coincide at each prime: both are $3/8$ at $p=2$, and
at odd primes compare $\sigma^\circ_1(p)=p-1$ in
Proposition~\ref{prop:monic} with \eqref{eq:alpha}. These calculations,
with $\varrho_n=\prod_p\varrho_n(p)$ and $\varpi_r=\prod_p\varpi_r(p)$, give the table of Corollary~\ref{cor:two}, which therefore follows
from Theorems~\ref{thm:local} and~\ref{thm:all}.

\begin{corollary}\label{cor:sfbias}
Suppose $s>0$. Requiring squarefree discriminant leaves the limiting
ratio of reducible to irreducible orbits unchanged in degree four, and
strictly decreases it in every degree $n\ge5$.
\end{corollary}

\begin{proof}
At $p=2$ the local ratio equals one. For $p$ odd and $j\ge1$,
expanding the series in Proposition~\ref{prop:monic} gives
$\sigma^\circ_j(p)=(p-1)(p^j-(-1)^j)/(p+1)$. With $w=1/p$ and $n\ge4$,
\[
 \frac{\rho_p^*(\Dset_p)}{\rho_p(\Dset_p)}
  =\frac{1+w(1-w)\dfrac{1-(-w)^{n-3}}{1+w}}{1+w-w^2}.
\]
The numerator equals the denominator when $n=4$, and is strictly
smaller when $n\ge5$ since $1-(-w)^{n-3}<1+w$. Now apply
\eqref{eq:ratio}.
\end{proof}

\begin{remark}
For quintics at $p=3$ the density is $176/243$ and the
root-weighted density is $496/729$, a ratio of $31/33$. Of the $9^6$ quintics modulo $9$, $384912$ have
$\Delta\not\equiv0\bmod 9$, and the sum of their numbers of simple
roots in $\PP^1(\F_3)$ is $361584$. On these quintics a multiple root
cannot lift to a $\Q_3$-root, by the ramified quadratic
calculation in the proof of Proposition~\ref{prop:sf}.
\end{remark}

\section{Counting integral points}\label{sec:count}

We count orbits in the bulk and the cusp under congruence conditions
(Proposition~\ref{prop:finite}) and show that, outside a negligible
set, they are the forms with Galois group $S_n$ and those with a linear
factor (Lemma~\ref{lem:gal}), proving Theorem~\ref{thm:main}.
Sections~\ref{sec:sieve}--\ref{sec:volume} build on these counts.

In this section and the next, $T\ge2$ bounds the height $H$, implied
constants depending on $H$ may also depend on $n$, and cubic orbits are
weighted by the reciprocals of their stabilizer orders in $\Gamma$,
weights that Section~\ref{sec:cubic} removes; in larger degrees all
weights are one. Put
\[
 \gamma=\frac1{100n^4},\qquad Q=T^\gamma .
\]

Let $\cusp$ consist of the orbits of nonsingular integral forms having
a representative with $a_0=0$ and $v(F)>1$, and $\bulk$ of the other
nonsingular orbits. Two $\Gamma$-equivalent points of $\HH$ with
imaginary part greater than one differ by an upper triangular matrix,
since a bottom row $(c,d')$ with $c\ne0$ gives imaginary part
$v/|cz+d'|^2\le1/v$. Hence $\cusp$ may be counted on the hyperplane
$a_0=0$ modulo the stabilizer of $[1:0]$, once per orbit even for forms
with several rational roots.

Fix a modulus $q$ and an invariant congruence condition $\Sigma_p$ at
each prime $p\mid q$. Let $\rho_q$ and $\rho_q^*$ be the products of
their $\rho_p$- and $\rho_p^*$-masses (one for $q=1$), and let
$N_{\bulk}(T;q)$ and $N_{\cusp}(T;q)$ count the orbits in $\bulk$ and
$\cusp$ of signature $s$ and height at most $T$ satisfying them.

\begin{proposition}\label{prop:finite}
Uniformly for $q\le Q$ and all such conditions,
\begin{align}
 N_{\bulk}(T;q)&=\arch T^d\rho_q+O_{n,H}(T^{d-\gamma}),\label{eq:bulk}\\
 N_{\cusp}(T;q)&=\frac{rW}{e}\zeta(2)T^d\rho_q^*
                         +O_{n,H}(T^{d-\gamma}).\label{eq:cusp}
\end{align}
\end{proposition}

\begin{proof}[Proof of \eqref{eq:bulk}]
Restrict first to $z(F)\in\halfdom$ and $v(F)\le Q$. By \eqref{eq:box}
the coefficients lie in a box of radius $K\ll_H TQ^{n/2}$.
Rescaling to the unit box and applying \eqref{eq:grid} to each of the
at most $q^d$ residue classes gives $\rho_q$ times the volume, with
error $O_H(qK^{d-1})$. The same bound covers the points with $a_0=0$ or
with $z(F)$ on the boundary of $\halfdom$. The latter set is
semialgebraic with empty interior, because substitutions arbitrarily
near the identity move $z(F)$ off the boundary, so it lies in the
zero sets of the nonzero polynomials in a sign description and is
null.

Each remaining interior orbit has trivial effective stabilizer and
contributes exactly $e$ points. Orbits in $\bulk$ with $v(F)>Q$ have
$a_0\ne0$ in a reduced representative, so Lemma~\ref{lem:tails} and a
dyadic summation bound their number and the omitted volume by
$O_H(T^d/Q)$. As the full volume is $T^dV$ by scaling and
$qK^{d-1}\ll_HT^{d-\gamma}$, division by $e$ gives \eqref{eq:bulk}.
\end{proof}

\subsection{The count on the hyperplane}\label{sec:count-cusp}

To prove \eqref{eq:cusp} we normalize modulo the stabilizer of
$[1:0]$, truncate, count lattice points at fixed $m$ and $b_1$, and
average over $b_1$.

\begin{proof}[Proof of \eqref{eq:cusp}]
Here $F=F_{m,b}$ as in Section~\ref{sec:root}, with $m=a_1$. The
stabilizer of $[1:0]$ in $\Gamma$ is generated by the integral
translations and the two independent sign changes of $x$ and $y$.
Changing the sign of $y$ makes $m>0$. Since $x\mapsto x+jy$ adds $rmj$
to $b_1$, each translation class has a unique representative with
\begin{equation}\label{eq:trace}
 0\le b_1<rm .
\end{equation}
The residual sign group acts trivially in even degree, and in odd
degree is generated by $x\mapsto-x$ followed by translation back into
\eqref{eq:trace}, so it acts through a group of order $e$.

Put $\Lambda_m\coloneqq(T/m)^{1/h}$ and keep only the forms with
\begin{equation}\label{eq:keep}
 m\le Q,\qquad v(F)\ge \Lambda_m/Q^2 .
\end{equation}
For large $T$, $\Lambda_m/Q^2>1$ in this range. This truncation
changes the orbit count by $O_H(T^d/Q)$. To see this, translate to
$|u|\le1$, which preserves $m$ and $v$, rather than into
\eqref{eq:trace}, where $u$ can be large. On a band
$U\le v<2U$ we have $m\ll_HT_U=TU^{-h}$, so $m>Q$ forces
$T_U\gg_H Q$, and $v<\Lambda_m/Q^2$ forces
$T_U\ge Tv^{-h}>mQ^{2h}\ge Q$. Summing $O_H(T^d/T_U)$ over these
dyadic bands proves the claim.

Fix $m\le Q$ and $b_1$ satisfying \eqref{eq:trace}. Take
$\Lambda=\Lambda_m$ and $t=b_1/(rm)$ in \eqref{eq:center}. Then $F$ is
$T$ times the transform of $f_c$, and the conditions on height,
signature and $v$ say that $c$ lies in the region defining
$W_{Q^{-2}}$, whose volume in the coordinates $b_2,\ldots,b_r$ is
\begin{equation}\label{eq:jac}
 m^{r-1}\Lambda_m^{dh} W_{Q^{-2}}=\frac{T^d}{m^3}W_{Q^{-2}}.
\end{equation}
The coordinates $w_j=b_j/(m\Lambda_m^j)$, $2\le j\le r$, arise from
$c$ by a triangular affine map with unit diagonal and bounded entries,
as $0\le t<1$ and $\Lambda_m\ge1$, so by
Lemma~\ref{lem:slice} they lie in a box of radius $O_H(Q^{n^2})$.

Let $P_q(m,b_1)$ be the proportion of residue vectors
$(b_2,\ldots,b_r)$ modulo $q$ satisfying the conditions. In the
$w$-coordinates each residue class has spacings $q/(m\Lambda_m^j)$,
hence density $T^d/(m^3q^{r-1})$. By
\eqref{eq:grid} and the tail bound of Lemma~\ref{lem:slice}, the number
of points at fixed $m,b_1$ is
\begin{equation}\label{eq:one}
 \frac{T^d}{m^3}\left(W P_q(m,b_1)+O_H\left(
 Q^{-2(r-1)}+Q^{n^2(r-2)}\frac{q}{m \Lambda_m^2}\right)\right).
\end{equation}
The second error is $O(Q^{-1})$, because $q\le Q$,
$\Lambda_m\ge(T/Q)^{1/h}$ and $\gamma(n^2(r-2)+2)\le2(1-\gamma)/h$.

For odd $n\ge5$, a translation class fixed by the residual reflection
has $c_3=0$, because in centered coordinates the reflection multiplies
$c_j$ by $(-1)^j$ and translation does not change $c$. This hyperplane
is null, so \eqref{eq:grid} with $q=1$ bounds these points by the same
total error. For $n=3$ the stabilizer weights make division by $e$
exact even at fixed points, by the orbit--stabilizer formula.

Translation induces a bijection of the residue vectors
$(b_2,\ldots,b_r)$ preserving the conditions, so $P_q(m,b_1)$ has periods $rm$ and $q$ in
$b_1$, and averaging over a common multiple gives
\[
 \frac1{rm}\sum_{b_1=0}^{rm-1}P_q(m,b_1)
 =\frac1q\sum_{b_1\bmod q} P_q(m,b_1)
 =\prod_{p\mid q}\nu_p(v_p(m);\Sigma_p).
\]
As $\sum m^{-2}<\infty$, the errors in \eqref{eq:one} summed over $m$
and $b_1$ add $O_H(T^d/Q)$, as does extending the main sum to all $m$.
Division by $e$ and \eqref{eq:series} give \eqref{eq:cusp}.
\end{proof}

\subsection{Distinguishing the two Galois groups}\label{sec:count-gal}

We identify the two regions of Proposition~\ref{prop:finite} by
splitting types modulo many primes.

\begin{lemma}\label{lem:gal}
Outside $O_{n,H}(T^{d-\gamma/4})$ orbits, forms in $\bulk$ have Galois
group $S_n$ on their roots, and forms in $\cusp$ are a linear form times
an irreducible form with Galois group $S_r$.
\end{lemma}

\begin{proof}
A proper subgroup of a symmetric group misses a conjugacy class,
because by double counting the full group has on average one fixed
point on the cosets of the subgroup, while the identity fixes more than
one. It therefore suffices to detect, as cycle types, each partition of $n$
for $\bulk$ and each partition of $r$ with a part $1$ adjoined for
$\cusp$.

For a partition $\lambda=(1^{j_1}2^{j_2}\cdots)$ of $n$, let
$A_p(\lambda)$ consist of the forms whose zero divisor modulo $p$ is
reduced of type $\lambda$. Its mass is
\begin{equation}\label{eq:spl}
 B_p(\lambda)=\frac{p-1}{p^{n+1}}\prod_i\binom{M_i(p)}{j_i}
 =\prod_i\frac1{i^{j_i}j_i!}+O_n(p^{-1}),
\end{equation}
where $M_1(p)=p+1$ and $M_i(p)=i^{-1}\sum_{k\mid i}\mu(k)p^{i/k}$ for
$i>1$, because $p^a+1=\sum_{i\mid a}iM_i(p)$ counts the points of
$\PP^1(\F_{p^a})$ and each reduced divisor has $p-1$ defining forms.
By Hensel's lemma in a projective chart, each simple root lifts
uniquely over the corresponding unramified extension, so
$A_p(\lambda)$ has root mass $j_1B_p(\lambda)$ and the global Galois
group of each of its forms contains an element of cycle type $\lambda$.
Where the zero divisor is reduced, the distinguished rational root of a
form in $\cusp$ reduces to a simple rational root, and removing it
leaves the cycle type of the other $r$ roots.

The set $\cusp$ is empty for $s=0$. Normalize to a probability measure
each count whose main term has positive leading coefficient. For a
fixed cycle type, the sum of its indicators over the $J$ primes in
$[Y/2,Y]$, $Y=T^{\gamma/3}$, has mean $\gg_nJ$ by \eqref{eq:spl}
and Proposition~\ref{prop:finite}. The same proposition with modulus a
product of two distinct primes bounds each covariance by
$O_H(T^{-\gamma})$, so the variance is $O_H(J+J^2T^{-\gamma})$.
Chebyshev's inequality and the prime number theorem bound the
probability of missing it by
$O_H(J^{-1}+T^{-\gamma})=O_H(T^{-\gamma/4})$. Summing over the finitely
many cycle types gives the weighted bound. It holds without weights too, as
cubic stabilizers have order at most six: a projective map
fixing three roots is the identity, and $-I_2$ negates a cubic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Every orbit in $\cusp$ is reducible, so by Lemma~\ref{lem:gal} the
counts of Proposition~\ref{prop:finite} agree with the irreducible and
reducible counts up to $O_H(T^{d-\gamma/4})$. With \eqref{eq:polar}
this proves Theorem~\ref{thm:main}, its analogue under finitely many
congruence conditions with the same error, and the assertion on
splitting types following \eqref{eq:ratio}.
\end{proof}

\subsection{A uniform extra real condition}\label{sec:extra}

Section~\ref{sec:volume} restricts $F/T$ to a member $\Omega$ of a fixed
semialgebraic family of $\Gpm$-invariant, sign-invariant sets. The
error terms in Proposition~\ref{prop:finite} are uniform in $\Omega$,
and in the main terms $V$ becomes
\[
 V(\Omega)=\vol\{F\in V_{n,s}\cap\Omega:H(F)\le1,\ z(F)\in\halfdom\}
\]
and $W$ the corresponding slice integral over $f_c\in\Omega$.
This holds because \eqref{eq:grid} is uniform in such families, and in \eqref{eq:center}
with $\Lambda=\Lambda_m$ the form $F/T$ is obtained from $f_c$ by a
substitution of determinant one, so the condition cuts out precisely
the corresponding slice. The discarded sets only shrink, including the
exceptional set of Lemma~\ref{lem:gal}, for which we use the
unrestricted bound. The proof of \eqref{eq:polar} carries over with
the extra condition in both integrals. The bulk count in even degree
requires no negation, so there sign-invariance may be dropped and
either definiteness sign treated separately.

\section{Sieving the two regions}\label{sec:sieve}

We sieve from the finitely many congruence conditions of
Proposition~\ref{prop:finite} to acceptable collections, proving
Theorem~\ref{thm:local} and Proposition~\ref{prop:H}, which adds a
uniform real condition, assumes $H\asymp_H\htJ$ and is used in
Section~\ref{sec:volume}.
Lemma~\ref{lem:big} bounds the tail of the sieve, the orbits with
$p^2\mid\Delta(F)$ for a large prime $p$, separately in $\bulk$ and
$\cusp$, because a small-volume part of the unbounded region in
\eqref{eq:arch}, on the hyperplane $a_0=0$, can contain a positive
proportion of the orbits.

\begin{lemma}\label{lem:big}
For fixed $a>0$ there is $\tau=\tau(n,a)>0$ such that the
number of nonsingular orbits with $H\le T$ and
$p^2\mid\Delta(F)$ for some prime $p>T^a$ is $O_{n,H,a}(T^{d-\tau})$.
\end{lemma}

\begin{proof}
We apply two square-divisibility estimates, the first in $\bulk$ and
the second in $\cusp$.

Put $\eta=1/(200n^6)$. For $K\ge2$ and $P\ge1$, the number of integral
forms of box height (largest absolute coefficient) at most $K$ with
$p^2\mid\Delta$ for some prime $p>P$ is
\begin{equation}\label{eq:bswb}
 \ll_nK^d/P+K^{d-\eta}.
\end{equation}
For $P<p\le2\sqrt{K}$, Proposition~\ref{prop:sf} gives $O_n(p^{2d-2})$
classes modulo $p^2$ with $p^2\mid\Delta$, each containing
$O_n((K/p^2)^d)$ forms. For $p>2\sqrt{K}$, \cite[Theorem~5]{BSW} at
box height $2K$ and threshold $2\sqrt{K}$ gives the strong estimate
$O_\eps(K^{d-1/2+\eps}+K^{d-1})$ and the weak estimate
$O_\eps(K^{d-1/2+\eps}+K^{d-1/(2n)+\eps})$ for odd $n$ and
$O(K^{d-1/4+1/(88n^5)}+K^{d-1/(88n^6)})$ for even $n$. These bounds
imply \eqref{eq:bswb}.

For monic integral polynomials of degree $r$ whose $j$th coefficient
after the leading one is bounded by $Y^j$, the number with
$p^2\mid\Disc$ for some prime $p>P$ is
\begin{equation}\label{eq:bswm}
 \ll_{r,\eps}Y^{dh+1+\eps}(P^{-1}+Y^{-1/5}),\qquad Y\ge2,
\end{equation}
by \cite[Theorem~1.5]{BSWI} at height $2Y$, as $dh+1=r(r+1)/2$. Both
cited theorems bound unions over squarefree moduli, hence over primes.

Set $\chi=\min(a,\eta)$, $\tau=\chi/(100n^4)$ and $Q_0=T^\tau$. In
$\bulk$, the orbits whose reduced representative has $v>Q_0$ number
$O_H(T^d/Q_0)$ by Lemma~\ref{lem:tails}. The others have box height
at most $K=C_HTQ_0^{n/2}$ for a fixed $C_H\ge2$, and \eqref{eq:bswb}
with $P=T^a$ bounds them by $O_H(T^{d-\chi}Q_0^{nd/2})=O_H(T^{d-\tau})$.

In $\cusp$, \eqref{eq:keep} with $Q_0$ in place of $Q$ discards
$O_H(T^d/Q_0)$ orbits. For each pair $(m,b_1)$ with $m\le Q_0$ and
$0\le b_1<rm$, form the monic polynomial
\[
 g(t)=m^{r-1}G_{m,b}(t/m,1)
     =t^r+\sum_{j=1}^rm^{j-1}b_jt^{r-j}.
\]
Scaling the roots gives $\Disc(g)=m^{(r-1)(r-2)}\Delta(G_{m,b})$. Thus
every prime $p>T^a$ with $p^2\mid\Delta(F)$, being larger than $m$, also
has $p^2\mid\Disc(g)$ by \eqref{eq:discmark}. By the coefficient bounds in the proof
of \eqref{eq:one}, the $j$th coefficient is
$O_H((m\Lambda_m)^jQ_0^{n^2})$, so \eqref{eq:bswm} applies with
$Y=C'_Hm\Lambda_mQ_0^{n^2}$ for a large $C'_H$.

Since the trace coefficient is fixed, \eqref{eq:bswm} alone would lose
a factor $Y$, so we count the translates $g(t+j)$ with integers
$0\le j\le Y$. They have the same discriminant and height $O_r(Y)$ in
\eqref{eq:bswm}, and are distinct as $(g,j)$ varies at fixed $m,b_1$,
since their first coefficients are $b_1+rj$ and translation is invertible. Dividing \eqref{eq:bswm} by
their number bounds the count for the pair $(m,b_1)$ by
\[
 \ll_{H,\eps}Y^{dh+\eps}(T^{-a}+Y^{-1/5}).
\]
Here $\Lambda_m^{dh}=(T/m)^d$ and $Y\gg_HT^{(1-\tau)/h}$, so
$Y^{-1/5}\ll_HT^{-\chi}$; moreover $Y\ll_HT^4$. With $\eps=\chi/16$,
summing over the $O_n(Q_0^2)$ pairs gives
\[
 \ll_HT^{d-3\chi/4}Q_0^{2+(n^2+1)dh}\ll_HT^{d-\tau},
\]
as $2+(n^2+1)dh\le2n^4$.
\end{proof}

\begin{proposition}\label{prop:H}
Let $H$ be an admissible height with $H\asymp_H\htJ$, let $n\ge3$ and
let $\Sigma$ be acceptable. For $\Omega$ as in Section~\ref{sec:extra},
let $M_{\irr}(T;\Sigma,\Omega)$ and $M_{\red}(T;\Sigma,\Omega)$ count
the orbits of $N_{\irr}(T;\Sigma)$ and $N_{\red}(T;\Sigma)$ with
$F/T\in\Omega$, weighted as in Section~\ref{sec:count} for $n=3$. Then
\begin{equation}\label{eq:mainH}
 \begin{aligned}
 M_{\irr}(T;\Sigma,\Omega)&=e^{-1}V(\Omega)T^d\rho(\Sigma)+o(T^d),\\
 M_{\red}(T;\Sigma,\Omega)&=\frac{s}{n-2}e^{-1}V(\Omega)
                                 T^d\rho^*(\Sigma)+o(T^d).
 \end{aligned}
\end{equation}
The errors are uniform in $\Omega$. For bounded level they are
$O(T^{d-\delta_0})$, where $\delta_0>0$ depends only on $n$ and on the
level exponent outside finitely many fixed primes. The Galois
restrictions of Theorem~\ref{thm:main} change the counts by
$O_H(T^{d-\gamma/4})$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:H} and Theorem~\ref{thm:local}]
The argument with no real condition proves Theorem~\ref{thm:local}
for every admissible height; there $e^{-1}V=\arch$ by
\eqref{eq:arch}. We treat finitely many conditions, then all primes,
then the power saving, and finally conditions invariant only under
$\Gamma$ and local weights.

For finitely many Borel conditions, approximate each set from inside
and outside by the unions of residue classes modulo $p^j$ contained in
it and meeting it, respectively. These unions are invariant, and as $j$
grows their difference decreases to the boundary, a null set for both
measures, so Proposition~\ref{prop:finite} and
Lemma~\ref{lem:gal}, followed by refinement, prove this case.

For all primes, fix $P_0$ above every exceptional prime and set
$a=\gamma/8$. By Proposition~\ref{prop:finite} with modulus $p^2$ and
the two mass bounds for $p^2\mid\Delta$, the orbits excluded at some
prime $P_0<p\le T^a$ number
\[
 \ll_HT^d\sum_{p>P_0}p^{-2}+T^{a+d-\gamma}
 \ll_HT^d/P_0+T^{a+d-\gamma}.
\]
Lemma~\ref{lem:big} treats larger primes. Divide by $T^d$ and let
$T\to\infty$, then $P_0\to\infty$.

For the power saving, fix a modulus $q\le T^{\gamma/4}$ and $b\ge2$.
At each prime dividing $q$, let the condition be any invariant
congruence condition modulo the $p$-part of $q$; at every other prime,
let it contain $\Dset_p$ and be determined modulo $p^b$.
This includes collections of bounded level, with their finitely many
exceptional conditions in a fixed $q$. Let $\omega_p$ be $\rho_p$ in
$\bulk$ and $\rho_p^*$ in $\cusp$. For squarefree $k$ prime to $q$ put
\[
 w(k)=\prod_{p\mid k}\omega_p(\Sigma_p^c)\ll_{n,\eps}k^{-2+\eps}
\]
by the local estimates and the inequality
$C^{\#\{p:p\mid k\}}\ll_{C,\eps}k^\eps$, as only finitely many
primes satisfy $p^\eps<C$.

Set $a=\gamma/(4b)$ and $Y=T^a$. For nonsingular $F$, let
$\mathfrak b(F)$ be the product of the primes $p\nmid q$ with
$F\notin\Sigma_p$ (the bad primes); it divides
$|\Delta(F)|\ll_HT^{2n-2}$. Truncating the M\"obius sum
$\sum_{k\mid \mathfrak b(F)}\mu(k)$, the indicator of
$\mathfrak b(F)=1$, at $k\le Y$ changes it only if
$\mathfrak b(F)>Y$, and then by $O_{H,\eps}(T^\eps)$ (the inequality
above with $C=2$). Lemma~\ref{lem:big} bounds the orbits with a bad
prime exceeding $Y$. For the remaining orbits, multiplying bad primes until the
product $k$ first exceeds $Y$ gives $Y<k\le Y^2$, and
Proposition~\ref{prop:finite} for those bad conditions modulo
$k^b\le T^{\gamma/2}$ bounds their union by
\[
 \ll_{H,\eps}T^dY^{-1+\eps}+Y^2T^{d-\gamma}.
\]
For $k\le Y$ the same proposition at modulus $qk^b\le T^{\gamma/2}$
gives total lattice error $O_H(YT^{d-\gamma})$, and extending the main
sum $\sum_{k\le Y}\mu(k)w(k)$ to its Euler product changes it by
$O_{H,\eps}(T^dY^{-1+\eps})$. Taking $\eps$ small in terms
of $a$ and $\tau(n,a)$ gives a power saving in every term, uniformly in
the conditions. Finally, Lemma~\ref{lem:gal} passes from the two
regions to the two factorization types, and \eqref{eq:polar} gives the
real constant.

The irreducible assertion also allows finite congruence conditions
invariant only under $\Gamma$, which is all the argument in $\bulk$
requires. More generally, let $0\le\varphi_p\le1$ be $\Gamma$-invariant local
functions, continuous off null sets and equal to one on $\Dset_p$ for
all sufficiently large $p$; then the irreducible main term for their
product uses $\prod_p\int \varphi_p\,\dd F$. To see this, use upper and lower
step functions on residue balls at finitely many primes. The integral
of their difference tends to zero by bounded convergence, the finite
sums follow by linearity, and omitted primes change the count by at
most the number of forms with $p^2\mid\Delta$ at some omitted prime.
\end{proof}

\section{Ordinary cubic orbits}\label{sec:cubic}

For $n=3$ and every admissible height, the proofs of Sections~\ref{sec:count}
and~\ref{sec:sieve} give the formulas \eqref{eq:main} with reciprocal
stabilizer weights. In the \emph{ordinary} count, which
counts each orbit once, the translation classes fixed by the residual
reflection add a reducible term, computed in
Proposition~\ref{prop:cubic}. For $k\ge0$ define
\[
 \nu_p^\dagger(k)=
 \int_{\Z_p^2}\one_{\Sigma_p}
   \bigl(y(p^kx^2+p^kaxy+by^2)\bigr)\,\dd a\,\dd b,\qquad
 \rho_p^\dagger=(1-p^{-3})\sum_{k\ge0}p^{-3k}\nu_p^\dagger(k).
\]

\begin{proposition}\label{prop:cubic}
For ordinary cubic orbits and acceptable collections, the
irreducible formula in \eqref{eq:main} is unchanged and
\[
 N_{\red}(T;\Sigma)=s\arch T^4
 \left(\rho^*(\Sigma)+\frac{\zeta(3)}{\zeta(2)}
                    \prod_p\rho_p^\dagger\right)+o(T^4).
\]
In particular, the unrestricted ratio tends to $s(1+\zeta(3)/\zeta(2))$.
For bounded level the error has a power saving. For squarefree
discriminants and for maximal orders, the ordinary reducible main term
is twice the weighted one.
\end{proposition}

\begin{proof}
We find the fixed classes, compute their contribution, then pass to
all primes.

No form in the interior of $\bulk$ has a nontrivial stabilizer, so the
boundary error in the proof of \eqref{eq:bulk} absorbs the difference
there, and Lemma~\ref{lem:gal} bounds the remaining reducible orbits in
$\bulk$. In $\cusp$ the reflection on translation classes sends $b_1$
to $-b_1\bmod2m$, so a fixed class has $b_1=0$ or $b_1=m$ in
\eqref{eq:trace}. Conversely, both classes are fixed, because the
centered quadratic is even and the required translation is integral;
each adds $1/2$ to the ordinary count.

For fixed $m$, averaging over these two trace choices is averaging
over $b_1=ma$ with $a\bmod2$. After summation over $b_2$ the density
has period $q$ in $a$ and, by translation, period $2$. The
common-period argument following \eqref{eq:one} therefore gives the
product of the $\nu_p^\dagger(v_p(m))$ over $p\mid q$; here $m$ may be
replaced by $p^{v_p(m)}$, because scaling $y$ by a unit preserves the
measure on $a,b$. For finitely many conditions the additional term is
\[
 WT^4\sum_{m\ge1}\frac1{m^3}
     \prod_{p\mid q}\nu_p^\dagger(v_p(m))
 =WT^4\zeta(3)\prod_{p\mid q}\rho_p^\dagger,
\]
up to the same power-saving error, and $W\zeta(2)=s\arch$ by
\eqref{eq:polar}.

For all primes, at each $k$ the probability in the restricted slice is
at most $p^k$ times that in the full slice, since $p^k\mid b_1$ has
probability $p^{-k}$. Hence on invariant sets
$\rho_p^\dagger\le(1-p^{-3})\rho_p^*/(1-p^{-2})$, so the boundary
approximation and the small-prime estimates of Section~\ref{sec:sieve}
apply to this extra measure, as does Lemma~\ref{lem:big}, which already
counts ordinary orbits. This proves the assertions on errors and
convergence.

In either arithmetic family only $m=1$ contributes, by
\eqref{eq:discmark} and the regularity test, and both traces are then
fixed, giving the factor two.
\end{proof}

With $H=|\Delta|^{1/4}$, $T=X^{1/4}$ and no extra real condition,
Proposition~\ref{prop:cubic} counts ordinary cubic orbits by
discriminant, the reducible count being $N_{\red}(X;\Sigma)$. The slice
is $y(x^2+c_2y^2)$, of discriminant $-4c_2$, and $W=1/4$ for both
signatures, giving the irreducible constants $\pi^2/72$ for $s=3$ and
$\pi^2/24$ for $s=1$, as in \cite{BST}.

\section{The growing region}\label{sec:volume}

This section begins the count by discriminant, showing that the volume
$\Dvol$ below is finite with a power-saving tail, and deduces
Theorem~\ref{thm:grow}. The proof applies verbatim to any admissible
height $H$ with $H\asymp_H\htJ$ in place of $\htJ$.

For $n\ge4$ define
\begin{equation}\label{eq:fullvolume}
 \Dvol\coloneqq\frac1e\vol\{F\in V_{n,s}:0<|\Delta(F)|\le1,\
                                    z(F)\in\halfdom\}.
\end{equation}
By homogeneity the analogous volume at $X$ is $\Dvol X^\alpha$. Because
$\alpha>1/2$, integrability of $|\Delta|^{-1/2}$ would not suffice for
finiteness, which rests instead on a bound near collisions of roots.

\begin{lemma}\label{lem:collide}
Let $\mathcal K$ be a compact set of nonzero real binary forms such
that every projective root has multiplicity at most $m$. If $m\ge2$
and $1/2<\beta<1/2+1/m$, then
$\int_{\mathcal K}|\Delta(F)|^{-\beta}\,\dd F<\infty$.
\end{lemma}

\begin{proof}
We pass to root coordinates and induct on the size of root clusters.

Cover $\mathcal K$ by finitely many neighborhoods on each of which a
fixed real substitution keeps the leading coefficient $a$ bounded away
from zero and all affine roots bounded. At the base point of each,
place disjoint small disks around the distinct roots, conjugate disks
for nonreal roots, and shrink the neighborhood so
that each disk contains the prescribed number of roots, at most $m$.
The singular set is null. On a stratum of simple roots $z_i$ with $b$
complex conjugate pairs, the Jacobian from the leading coefficient,
real roots, and real and imaginary parts of the roots in the upper
half-plane is
\[
 2^b|a|^n\prod_{i<j}|z_i-z_j|.
\]
With $a$ fixed, evaluating variations at the roots gives a Vandermonde
matrix in the coefficients and a diagonal matrix with entries
$-a\prod_{j\ne i}(z_i-z_j)$ in root coordinates, and a conjugate pair
has change-of-variables determinant of modulus two. Ordering the roots
incurs at most a finite multiplicity.

Put $\lambda=2\beta-1<2/m$. Differences between roots in distinct disks
are bounded away from zero. In a real disk containing $l$ roots, the
remaining integrand is the product of all pairwise distances to the
power $-\lambda$, in the $l$ real coordinates of real roots and
conjugate pairs. In a pair of nonreal disks with $l$ roots each, it is
the corresponding product with exponent $-2\lambda$ in $l$ independent
complex variables in one disk.

For independent complex variables, induct on $l$ from $l=1$. Off the
total diagonal the variables separate into strictly smaller clusters,
so the induction hypothesis applies locally. At the diagonal, after
subtracting the mean, the integrand is homogeneous of degree
$-\lambda l(l-1)$ in the remaining real dimension $2(l-1)$. With the
mean integrated over a bounded disk, the integral over a compact
annulus is finite by the smaller-cluster case and translation
invariance, and the sum over shrinking dyadic annuli converges because
$\lambda l<2$. The same induction with real mean treats a
conjugation-stable list in a real disk. Away from total collision,
smaller real clusters follow from the real induction and nonreal ones
from the complex result. The centered dimension is then $l-1$ and the
degree $-\lambda l(l-1)/2$, so the same inequality gives convergence.
Since the imaginary coordinates are integrated down to zero, the
argument also covers a pair approaching the real axis.
\end{proof}

\begin{proposition}\label{prop:real}
The constant in \eqref{eq:fullvolume} is positive and finite. For some
$\sigma>0$ and every $T\ge1$, the part of this volume with $H(F)>T$
is $O_{n,H}(T^{-\sigma})$.
\end{proposition}

\begin{proof}
We treat the band $1\le H\le2$, first for $z(F)$ in a compact set and
then in the cusp, and then scale. Choose
\[
 \alpha=\frac12+\frac1{n-1}<\beta<\frac12+\frac1{\lfloor n/2\rfloor}.
\]
On $1\le H(F)\le2$ with $z(F)$ in a fixed compact subset of $\HH$, the
closure of the coefficient region is compact by \eqref{eq:box}. Because
$\htJ\gg_H1$ there, the inequality $P(F^g)\gg_H1$ for every
$g\in\SL_2(\R)$ persists in the limit, so the closure avoids zero and,
by the diagonal contraction in Lemma~\ref{lem:compare}, the forms with
a root of multiplicity greater than $n/2$. By Lemma~\ref{lem:collide}, the part of this region where
$|\Delta|\le t$ has volume $O_H(t^\beta)$.

For $z(F)\in\halfdom$ with $U\le v(F)<2U$ and $U\ge1$, take the
disjoint translates of Lemma~\ref{lem:tails}. Their centers satisfy
$|u|\le4U$. A single real diagonal substitution of determinant one
divides all centers by $U$, placing them in a fixed compact set, and
preserves Lebesgue measure, $H$ and $\Delta$. Dividing by the number of
translates gives $O_H(t^\beta/U)$ for the band. Summing over dyadic $U$
and adding the compact part gives $O_H(t^\beta)$ for
$z(F)\in\halfdom$ and $1\le H\le2$.

On $L\le H(F)\le2L$, scaling $F$ by $1/L$ and taking $t=L^{-k_n}$
bound the volume in \eqref{eq:fullvolume} by $O_H(L^{d-k_n\beta})$.
The exponent is negative, so summation gives the assertion with
$\sigma=k_n\beta-d$. The part with $H\le1$ has finite volume by
Lemma~\ref{lem:tails}. A sufficiently small scaling of an open set of
the prescribed signature with $z(F)\in\halfdom$ gives positivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grow}]
For bounded level, apply Proposition~\ref{prop:H} at
$T=X^{1/k_n+\theta}$ with
$\Omega=\{f:0<|\Delta(f)|\le X/T^{k_n}\}$, a member of a single
semialgebraic family. By scaling by $X^{-1/k_n}$ and
Proposition~\ref{prop:real}, its real main term satisfies
\[
 e^{-1}T^d V(\Omega)
 =X^\alpha\bigl(\Dvol+O_H(X^{-\theta\sigma})\bigr).
\]
After decreasing $\delta_0$ if needed to include the Galois error, the
lattice and sieve error $O(T^{d-\delta_0})$ saves a power of $X$ as
soon as $\theta<\delta_0/(2k_nd)$, which proves the power-saving
assertion.

For arbitrary acceptable collections, use the exponent $\delta_0$ for
level exponent two outside finitely many primes. Fix $P$ beyond the exceptional primes,
and at $p\le P$ approximate the conditions from above and below by
congruence sets as in the proof of Proposition~\ref{prop:H}. At the
other primes, take no conditions for the upper bound and $\Dset_p$ for
the lower bound. Both are bounded-level problems with the same
permissible $\theta$, since the primes up to $P$ are fixed in each
limit. First let $X\to\infty$, then refine at the finite primes, and
finally let $P\to\infty$. The two products converge to the desired
masses by the $O_n(p^{-2})$ deficits. This order of limits avoids
applying an unquantified $o(T^d)$ at a scale larger than $X^\alpha$.
\end{proof}

\section{Two Diophantine inputs}\label{sec:inputs}

This section states the two inputs of Theorem~\ref{thm:tail}, which
bounds the orbits with $\htJ(F)>H_0$ for any $H_0\ge X^{1/k_n}$.
Sections~\ref{sec:configuration}--\ref{sec:finish} deduce it from them,
and the growing region uses neither.

For a smooth projective geometrically integral variety $Y/\Q$ of
positive dimension, a reduced simple normal crossings divisor $B$, an
ample divisor $A$ and a fixed good model away from finitely many
primes, put
\[
 \Psi_{Y,B}(y)\coloneqq\NT_B(y)-h_{K_Y+B}(y),\qquad
 \NT_B(y)\coloneqq\sum_{p:\,\bar y\in\bar B}\log p .
\]
All heights are absolute and logarithmic, and a prime meeting several
components is counted once. The first input, the counting inequality,
asserts that for every $\eta>0$ there is a fixed proper closed set
$\cE\supset B$ such that
\begin{equation}\label{eq:CV}
 \#\{y\in (Y\setminus \cE)(\Q):h_A(y)\le R,\ \Psi_{Y,B}(y)\le u\}
 \ll_\eta \exp(u+\eta R)\qquad (R\ge1,\ u\in\R).
\end{equation}
The implied constant may depend on the fixed data, and the uniformity
in negative $u$ is important. Proposition~\ref{prop:C} in
Section~\ref{app:count} deduces \eqref{eq:CV} from the rational case of
the truncated height inequality of \cite{V} in arbitrary dimensions,
adapting the differential method of Ma \cite{Ma} with a single family of
points throughout the congruence refinements. That section includes the
details of the tensor and selection arguments.

\begin{theorem}[Alp\"oge--Anonymous--Claude {\cite{RF}}]\label{thm:R}
For each fixed $b$, each $\eta>0$ and each positive integer $D$, there
are $O_{b,\eta}(D^\eta)$ number fields of degree at most $b$ unramified
outside the primes dividing $D$.
\end{theorem}

\begin{proof}
The restricted-ramification theorem of \cite{RF} states that for each
$g$ there is a constant $C(g)$ such that, for every positive integer
$D$ and every $j\le g$, the number of degree-$j$ subfields of a fixed
algebraic closure of $\Q$ whose field discriminant has all its prime
divisors among those of $D$ is at most $C(g)D^{1/(g+1)}$. By the
discriminant criterion for ramification, this is exactly the required
support condition. Choosing $g\ge b$ with $1/(g+1)<\eta$ and
summing over $1\le j\le b$ gives at most $bC(g)D^{1/(g+1)}$ fields,
even before passing to isomorphism classes.
\end{proof}
\section{Configurations and their heights}\label{sec:configuration}

We begin the proof of Theorem~\ref{thm:tail} by comparing a height of the root configuration of a form with
$H(F)$, and then set up the geometry over a subvariety of configurations.

Throughout the tail argument $n\ge4$. Let $M^o$ be the variety of $n$ distinct labeled points on $\PP^1$ up to
projective change of coordinates. Placing three chosen labels at $0,\infty,1$ identifies $M^o$ with the open subset
of $(\PP^1)^{n-3}$ on which the remaining coordinates are distinct and avoid $0,1,\infty$. Put
$\Uconf\coloneqq M^o/S_n$. A rational form $F$ of nonzero discriminant gives a point $P(F)\in\Uconf(\Q)$.

Represent the labeled points by rows $\ell_i$. For a label set $\cI$ and distinct $u,v,w\in\cI$, place
$u,v,w$ at $0,\infty,1$ and put
\[
 [ij]=\det(\ell_i,\ell_j),\qquad
 x_i=\frac{[iu][wv]}{[iv][wu]}\quad (i\ne u,v).
\]
In particular $x_w=1$. We also use coordinates indexed by the set $\cyc$ of unoriented Hamiltonian cycles on
the $n$ labels:
\[
 \pi_c=\prod_{ij\in c}[ij]\quad(c\in\cyc),\qquad
 \sht(P)=h\big((\pi_c)_{c\in\cyc}\big),
\]
with each determinant oriented once and for all. Each label occurs twice in every $\pi_c$, so changes of
coordinates or of representatives multiply all $\pi_c$ by a common scalar. Relabeling acts by signed permutations
of the coordinates, so the absolute projective height $\sht$ is well defined on $\Uconf$.

Let $M$ be the closure of the joint graph of all ordered cross ratios and the projective cycle tuple in a product
of projective spaces. It is a projective compactification of $M^o$, since the cross ratios include the normalized
coordinates. Put $Z\coloneqq M/S_n$; the quotient map is finite, and its geometric fibers are the $S_n$-orbits. One
can use, for example, the invariant homogeneous ring of an equivariant Segre embedding: integrality follows from the
orbit polynomial, and invariant sections separate two disjoint finite orbits, by taking a product of translates of a
section vanishing on one and nonzero on the other. We work on the open subset $\Uconf\subset Z$ and need no
smoothness of $M$.

\begin{lemma}\label{lem:cycleht}
For an integral form $F$ with $D=D(F)>0$ and $e_p=v_p(D)$, there are numbers $l_p$ such that
\begin{equation}\label{eq:hcycle}
 \sht(P(F))=2\log H(F)-\sum_p l_p\log p+O_n(1),\qquad
 0\le l_p\le\frac{e_p}{n-1},\qquad l_p=0\quad(e_p=0,1).
\end{equation}
If $e_p=0$, all roots specialize distinctly over an unramified extension. If $p>n$ and $e_p=1$, exactly one pair
collides; its determinant for primitive rows has valuation $1/2$ in the normalization $v(p)=1$, and the local
splitting field has ramification index two, with inertia interchanging this pair.
\end{lemma}

\begin{proof}
Take rows in a splitting field of $F$ over $\Q_p$, and write $F=a\prod_i\ell_i$ with each row primitive integral.
Then $v(a)$ is the minimum valuation of the coefficients of $F$, because the product of the primitive rows has
nonzero reduction. In particular $v(a)\ge0$ is an integer, and it is zero if $e_p\le1$. With $c_{ij}=v([ij])$ one has
\[
 e_p=k_n v(a)+2\sum_{i<j}c_{ij},\qquad
 l_p=2v(a)+\min_{c\in\cyc}\sum_{ij\in c}c_{ij},
\]
where $l_p$ is the minimum valuation of the cycle coordinates with the scalar $a^2$ included. Averaging over
cycles gives the upper bound, because a given edge occurs with probability $2/(n-1)$.

If $e_p=0$, use Hensel's lemma. If $e_p=1$, after an unramified extension move $\infty$ away from the
reductions and pass to a monic polynomial, the leading coefficient being a unit. Its integral trace
pairing has determinant of valuation one, so its reduction has corank one. In the local algebra
$\overline{\F}_p[t]/(t^a)$ the trace of multiplication by an element is $a$ times its constant term, so there is a
unique double root and all other roots are simple. In characteristic two even a double root gives corank two, so $p\ne2$. As $n\ge4$, a cycle avoids the double pair, proving $l_p=0$. After an unramified extension splitting
the simple points and the residual double point, Hensel factorization isolates a quadratic factor of discriminant
valuation one, and all cross-resultants are units. Since $p\ne2$, the quadratic splits on adjoining a square root of
an element of valuation one. The splitting field therefore has ramification index two, inertia exchanges exactly
the two roots, and their difference has valuation $1/2$. Primitive rows and integral changes of projective chart
preserve the orders of the pair determinants.

At infinity, center the form by the minimizing matrix of Lemma~\ref{lem:center} and divide by $H(F)$. The closure
of the resulting unit rows is compact. No limiting projective root has multiplicity greater than $n/2$: such a root
would be real by conjugation, and a fixed rotation and a sufficiently strong diagonal contraction of that row would
give a product of norms less than one, contradicting the minimum by continuity. In any limiting configuration the
graph on the labels joining pairs with distinct limits therefore has minimum degree at least $n/2$, and it contains
a Hamiltonian cycle. Take a longest path $v_1,\ldots,v_j$. All neighbors of $v_1$ and $v_j$ lie on it,
and by the pigeonhole principle the sets of indices $i<j$ with $v_1$ adjacent to $v_{i+1}$ and with $v_i$ adjacent to $v_j$
intersect, which closes a cycle on the path. The degree bound makes the graph connected, so a remaining vertex would
permit a longer path. Consequently $\max_c |\pi_c|\asymp_n 1$ on the centered normalized set, and undoing the
scaling gives a maximum comparable to $H(F)^2$. All conjugate factorizations give the same local maxima, since their
product is $F$ and relabeling has no effect. Summing over places yields \eqref{eq:hcycle}.
\end{proof}

\subsection{Working over one subvariety}\label{sec:model}

We describe the data attached to a dense open subset of a geometrically integral
closed subvariety $\cW\subset\Uconf$ over $\Q$ of dimension $d_{\cW}>0$, allowing $\cW=\Uconf$. All later
omissions of proper closed subsets are handled by the induction in Section~\ref{sec:finish}.

Choose a geometric component $\cV$ of the reduced labeled preimage dominating $\cW$, and work over a fixed finite
Galois extension $K_0$ defining it and its conjugates. Let $G_{\cV}\subset S_n$ be its
setwise stabilizer; it need not act faithfully on $\cV$. A kernel in the action of $G_{\cV}$ is harmless. After shrinking $\cW$, the dominating components are
disjoint, are permuted transitively and, after normalization, are finite \'etale over the open subset; we may also
take their normalizations to be isomorphisms there. Indeed, the quotient is finite with transitive geometric fibers
and the induced extensions of function fields are separable; remove the images of the intersections, nonnormal
loci, other components and branch loci.

By resolution of singularities for pairs in characteristic zero, take a smooth projective model $Y/\Q$ mapping
birationally to the closure of $\cW$ in $Z$, with reduced simple normal crossings boundary $B$ complementary to such
a smooth open subset. We use a common open subset over $\Q$ throughout, removing conjugate loci together. Writing line bundles additively, put
\[
 L=K_Y+B,\qquad q:C\longrightarrow Y_{K_0},
\]
where $C$ is the normalization of $Y_{K_0}$ in $K_0(\cV)$. The normal projective variety $C$ is finite over
$Y_{K_0}$ and maps to $M_{K_0}$: it is the normalization of the reduced closure of the chosen generic component of
$Y_{K_0}\times_{Z_{K_0}}M_{K_0}$, and this closure is finite over the base because $M\to Z$ is finite. On each affine
open subset of $Y_{K_0}$, taking the integral closure in $K_0(\cV)$ is unchanged by first adjoining its finite
algebra. All the cross ratios, as maps to $\PP^1$, and the projective cycle tuple therefore extend even above the
boundary, and $G_{\cV}$ acts on $C$ over $Y_{K_0}$.

For $P(F)$ in this open subset, let $y\in Y(\Q)$ be its lift, and order the roots so that their labeled point
belongs to $\cV$. The resulting $z\in C$ above $y$ is defined over the compositum $K$ of $K_0$ and the splitting
field of $F$, since the normalization is an isomorphism on this open subset.

Fix a finite set $S_0$ containing the primes $p\le n$, the
ramified primes of $K_0$ and the primes of bad models; it may be enlarged for any of the finitely
many fixed constructions on $\cW$. Primes outside $S_0$ are \emph{good}. Put
\[
 \SU(y)=S_0\cup\{p\notin S_0:\bar y\in\bar B\},\qquad
 \Nzero=\sum_{\substack{p\in\SU(y)\setminus S_0\\ e_p=0}}\log p .
\]
Shrinking the open subset to avoid the zeros of a section or an exceptional set never changes $B$, the bundle
$L$ or the cover. Constants depending on $\cW$ may also depend on its fixed model data.

All primes with $e_p=1$ belong to $\SU(y)$, because after a suitable ordering a cross ratio of the colliding pair
and any two other labels specializes to $0,1$ or $\infty$, whereas off $q^{-1}B$ all such values are avoided,
also on good models. At a good prime $p$ of exponent one, let $\sigma$ be the transposition of this pair. In $K$ the
inertia group at each place $w$ over $p$ has order two, since composing with a fixed unramified extension preserves
the ramification index. Its generator $\iota_w$ fixes $K_0$, so it preserves $\cV$ and sends the tuple of cross
ratios to the tuple with the two labels permuted. The labeled point and its translate by $\sigma$ thus both belong
to $\cV$, and the disjointness of the components on the characteristic-zero open subset gives $\sigma\in G_{\cV}$.
On the chosen open subset the tuple determines the lift, so $\iota_w z=\sigma z$. This equality holds in
characteristic zero, even when the configuration has nontrivial automorphisms.

\section{Logarithmic forms on the labeled cover}\label{sec:log}

The first lemma provides the sections of $q^*L$ used here and in Section~\ref{sec:proper}, allowing auxiliary
boundary components such as those from resolution; the second bounds the height of $y$ and the primes of
$\SU(y)$.

At a finite place the local order of a section $\psi$ of $q^*L$ at $z$ is the valuation of its coefficient
in an integral frame. Local orders are taken at all places of $K$ over the rational prime in question;
with $v(p)=1$, the absolute local weights above each prime sum to one.

\begin{lemma}\label{lem:log}
Let $f_1,\ldots,f_{d_{\cW}}$ be rational functions on $C$ invertible off $q^{-1}B$, with
$\omega=\bigwedge_i\dd\log f_i\ne0$. Then $\omega$ defines a regular section of $q^*L$ on $C$. Where all $f_i$ are
units $\omega$ vanishes on the reduced inverse image of $B$. In particular, outside fixed bad primes, if the reductions of
the $f_i$ are units in a neighborhood of $\bar z$ and $\bar y\in\bar B$, its coefficient has positive order, which is
at least one in the integer normalization of the local field.
\end{lemma}

\begin{proof}
Identify top forms generically through the separable map $q$. At a prime divisor of $C$ over $B$, a boundary
parameter pulls back to $a t^j$ for a unit $a$ and a uniformizer $t$, so its logarithmic differential is
$j\,\dd t/t+\dd\log a$; by separability in characteristic zero the remaining parameters can be chosen to give
independent residue differentials, and at most one $\dd t/t$ survives in any wedge. A local generator of $L$
therefore pulls back to a top form with a simple pole, and $\omega$ has at worst this pole, and none if all $f_i$
are units. Since $q$ is \'etale off the boundary, the resulting rational section of the invertible sheaf $q^*L$
has no divisorial poles, so it is regular by normality. Where all $f_i$ are units, its zero set contains every boundary component and
hence their union, because on a normal integral variety every point of the support of the effective Cartier divisor
$q^*B$ lies on a component of codimension one. No estimate here uses a local coordinate system at a singular
point of $C$.

Away from finitely many primes, all these inclusions on the indicated open subsets extend by spreading out. For
instance, on finitely many affine charts an inclusion of supports is the membership of a power in an ideal, and the identities witnessing membership have finitely many denominators. For cross ratios the open subsets
of invertibility are the inverse images of $\mathbb G_m$ under the maps to $\PP^1$. This proves the local assertion even at a singular point
of the cover.
\end{proof}

In fixed model metrics, a regular section on a projective variety has bounded norm at the archimedean and
finitely many bad places and norm at most one at good places, uniformly in the field of the point. At infinity this
follows from compactness over $\C$. At a bad finite place a single nonzero local scalar makes the section integral
on the chosen model: one clears denominators on a finite affine cover of a flat model, where the extensions agree by
flatness, and the same scalar works after every finite extension with $v(p)=1$. Away from the zeros of the section,
the line bundle height is the sum of its negative log norms, by the product formula.
Thus $h_L(y)$ is bounded below, up to $O(1)$, by the weighted sum of any chosen nonnegative local orders of the
section at $z$ at good places. By clearing denominators, this applies to rational linear
combinations of divisors whenever the combination is effective and rational Cartier. For two regular sections
$\psi_0,\psi_1$ nonzero at $z$ the same calculation gives
\begin{equation}\label{eq:pencil}
 h\big((\psi_0(z):\psi_1(z))\big)
 \le h_L(y)-\sum_{\text{good }w}
        \min\{v_w(\psi_0(z)),v_w(\psi_1(z))\}\,a_w\log p_w+O(1),
\end{equation}
where $a_w=[K_w:\Q_{p_w}]/[K:\Q]$ in a field $K$ of definition and $v_w(p_w)=1$. Here the difference of the two
heights is the sum of the negative logarithms of the larger of the two section norms in the same metric, and
pulling back the bundle changes its height by a bounded term.

\begin{lemma}\label{lem:apriori}
Fix an ample divisor $A$ on $Y$ and a height $h_A\ge1$ for it. On a fixed smaller dense open subset, any form with $0<D\le X$, $X\ge2$,
satisfies
\[
          h_A(y)\ll_{\cW}\log X,\qquad
          \sum_{p\in\SU(y)}\log p\ll_{\cW}\log X .
\]
\end{lemma}

\begin{proof}
Complete any nonconstant cross ratio $f$ to a transcendence basis
$f,f_2,\ldots,f_{d_{\cW}}$ drawn from the cross ratios; this is possible since they generate the labeled
function field over $K_0$. Use the two sections of Lemma~\ref{lem:log} with first entries $f$ and $1-f$ and the
same other entries. Both wedges are nonzero in characteristic zero, and their ratio, in one order, is
$-f/(1-f)$. Shrink the open subset to avoid their zeros, for all choices in use. At a good prime with $e_p=0$ the
labeled lift is unramified and all entries are units by distinct reduction, so both orders in \eqref{eq:pencil} are
at least one at every such prime with $\bar y\in\bar B$. Consequently
\[
 h(f(z))\le h_L(y)-\Nzero+O(1),
\]
and the same holds for the inverse order of the ratio, since a fixed fractional linear transformation changes height
by $O(1)$.

A multiple of $A$ embeds $Y$ in projective space, and on a dense open subset the coordinates of this embedding,
pulled back to $C$, are rational functions of the cross ratios. Bounding numerators and denominators by
elementary height inequalities gives $h_A(y)\le c\max_f h(f(z))+O(1)$ for a fixed $c>0$, constant ratios having
bounded height. On the other hand,
\[
 \NT_B(y)\le \Nzero+\log X,\qquad
 h_L(y)\le \NT_B(y)+\eta h_A(y)+O_\eta(1)
\]
off a further fixed closed set, by \eqref{eq:V}, or by \eqref{eq:CV} applied to the single point with
$u=\Psi_{Y,B}(y)$. Taking $c\eta<1/2$ and absorbing the last height gives the first estimate. Finally,
$\NT_B(y)\le h_B(y)+O(1)\ll h_A(y)+1$ by the effective boundary section and ampleness, and $\NT_B(y)$ is at least
the sum of $\log p$ over the primes of $\SU(y)$ outside $S_0$, which gives the second estimate.
\end{proof}

\section{Counting the integral forms over one point}\label{sec:fibres}

We bound the number of integral orbits of given discriminant over one point, first within one rational projective
class, then over the rational classes in a geometric one. For a positive integer $D$ put
\[
 b_n(D)\coloneqq\prod_p p^{\lfloor e_p/(n(n-1))\rfloor}
        =\max\{b\ge1:b^{n(n-1)}\mid D\},\qquad e_p=v_p(D).
\]
The factor $b_n$ is related to that of B\'erczes, Evertse and Gy\H{o}ry \cite[Proposition~4.7]{BEG}.
We keep $b_n$ throughout the summation.

\subsection{Integral representatives of one projective configuration}

Let $F_0$ be integral with $|\Delta(F_0)|=D$, and consider all integral $F=cF_0^g$, $c\in\Q^\times$,
$g\in\GL_2(\Q)$, with $|\Delta(F)|=D$. At each prime $p$ associate to $g$ the homothety class of the lattice
$g\Z_p^2$.

\begin{lemma}\label{lem:lattice}
At $p$ with $e_p=0$ the only possible class is that of $\Z_p^2$. If $e_p>0$, the number of possible classes is at
most
\[
       2n(e_p+1)p^{\lfloor e_p/(n(n-1))\rfloor}.
\]
\end{lemma}

\begin{proof}
We first bound the elementary divisor exponent of $g$. Normalize the valuation on a splitting extension by $v(p)=1$.
Write $F_0=\kappa\prod_i\ell_i$ with each row $\ell_i$ integral and primitive over the valuation ring, and put
$c_{ij}=v(\det(\ell_i,\ell_j))$. The product of the primitive factors is primitive by reduction, so $v(\kappa)\ge0$
and
\[
       c_{ij}\ge0,\qquad
       \sum_{i<j}c_{ij}\le e_p/2 .
\]
Identical bounds hold for the numbers $c'_{ij}$ after transformation and renormalization to primitive factors of
$F$.

By elementary divisors, write $g=U\diag(1,p^k)U'$ up to a scalar, with $U,U'\in\GL_2(\Z_p)$ and $k\ge0$. For
$\ell_i U=(a_i,b_i)$ set $\nu_i=\min(v(a_i),k)$, with $v(0)=+\infty$. Since $\ell_iU$ is primitive, $\nu_i$ is the
valuation removed from that row by the diagonal substitution. Thus
\[
 c'_{ij}=c_{ij}+k-\nu_i-\nu_j,\qquad
 c_{ij}\ge\min(\nu_i,\nu_j),\qquad
 c'_{ij}\ge k-\max(\nu_i,\nu_j).
\]
Order the $\nu_i$ increasingly. The two largest give $\nu_{n-1}\le e_p/2$, and the two smallest give $k-\nu_2\le e_p/2$;
as $n\ge3$, this implies $k\le e_p$, so $k=0$ when $e_p=0$. Summing the final inequality over all pairs gives
\begin{equation}\label{eq:depth}
            k-\nu_n\le \frac{e_p}{n(n-1)}.
\end{equation}

For fixed $k>0$, the lattice is determined by the projective direction modulo $p^k$ of the first column $u$ of $U$,
because its normalized representative is $\Z_p u+p^k\Z_p^2$. By \eqref{eq:depth}, some primitive row $\ell$ among
the $n$ satisfies $v(\ell u)\ge k-e_p/(n(n-1))$. For two possible columns $u,u'$ with this same row, complete $\ell$
to an invertible matrix over the valuation ring and apply it to both columns; the resulting determinant has
valuation at least $k-e_p/(n(n-1))$. As $\det(u,u')\in\Z_p$, their directions agree modulo $p^{k-a}$ if $k>a$, where
$a=\lfloor e_p/(n(n-1))\rfloor$. In a chart with a unit coordinate such a direction has $p^a$ lifts modulo $p^k$.
When $k\le a$, all $p^k+p^{k-1}$ directions together number at most $2p^a$. Summing over rows and $0\le k\le e_p$
proves the claimed bounds.
\end{proof}

If two rational matrices give the same local lattice class at every prime, their lattices differ locally by
scalars $p^{j_p}$ with $j_p=0$ for almost all $p$. Multiplication by the rational scalar $\prod p^{j_p}$ makes the lattices equal
everywhere, hence over $\Z$ by intersection in $\Q^2$, and the matrices then differ by that scalar and right
multiplication by $\Gamma$. For a given matrix, $|\Delta(F)|=D$ leaves at most two choices of $c$. Lemma~\ref{lem:lattice} and the elementary divisor bound thus bound the orbit count in this
configuration by
\begin{equation}\label{eq:proj}
 2 b_n(D)\prod_{p\mid D}2n(e_p+1)
       \ll_{n,\eps} D^\eps b_n(D).
\end{equation}

\subsection{Rational classes and summation}

We now sum over rational classes and discriminants.

\begin{lemma}\label{lem:fibre}
For any unordered geometric configuration $P$ the number of integral orbits over $P$ of absolute discriminant
$D$ is $O_{n,\eps}(D^\eps b_n(D))$, uniformly in $P$.
\end{lemma}

\begin{proof}
A splitting field has degree at most $n!$ and, by Lemma~\ref{lem:cycleht}, is unramified away from $D$. By
Theorem~\ref{thm:R} there are $O_{n,\eps}(D^\eps)$ such fields, also as subfields of a fixed algebraic closure,
since they are normal. For each, order the roots and fix their labeled geometric configuration and their Galois
permutation action, with at most $n!$ choices of the former and a bounded number of the latter. For two lists with
the same data, a unique geometric projectivity carries one into the other term by term; since the Galois actions
agree, so does every Galois conjugate of this projectivity. Hence the projectivity is rational, and on lifting it to a
rational matrix the two forms agree up to a rational scalar. Apply \eqref{eq:proj} with smaller
exponents in both bounds.
\end{proof}

\begin{lemma}\label{lem:sum}
Fix an unordered geometric configuration and a discriminant bound $X\ge2$. Let $\SU$ be a set of primes depending only on
the point, with $\sum_{p\in\SU}\log p\le C_0\log X$ for a fixed $C_0$. Write
$D=D_1D_2D_3$, where the primes in $\SU$ of exponent one give $D_1$, their powers of exponent at least two give
$D_2$, and all primes outside $\SU$ give $D_3$. Suppose that $D_3$ is powerful, each prime dividing it occurring at
least twice. Then, in dyadic intervals $D_j\asymp X_j$ and $b_n(D_2)\asymp W_2$, with $D\le X$, the number of orbits
over this point is
\[
                   \ll_{n,C_0,\eps} X^\eps W_2 X_3^{1/2}.
\]
\end{lemma}

\begin{proof}
For each fixed $\eta>0$, the number of integers up to $X$ supported on $\SU$ is at most
$X^\eta\prod_{p\in\SU}(1-p^{-\eta})^{-1}=X^{\eta+o(1)}$, because $\#\SU=O(\log X/\log\log X)$ by the factorial
bound and each Euler factor is at most $(1-2^{-\eta})^{-1}$. The single integer $D_1D_2$ determines both $D_1$ and
$D_2$ by their disjoint exponent ranges, and $b_n(D_1D_2)=b_n(D_2)\ll W_2$. For powerful $t$ put $a=b_n(t)$ and
write $t=a^{n(n-1)}\mu$. The residual factor can have exponent one at primes dividing $a$, so $\mu=b\mu'$ for some
$b\mid\rad(a)$ and powerful $\mu'$. There are $O(Q^{1/2})$ powerful integers up to $Q$, by writing each as $u^2v^3$
with $v$ squarefree. Consequently
\[
 \sum_{\substack{t\le Q\\t\ {\rm powerful}}} b_n(t)
 \ll Q^{1/2}\sum_{a\ge1}a^{1-n(n-1)/2}\sum_{b\mid\rad(a)}b^{-1/2}
 \ll Q^{1/2}.
\]
Combine these estimates with Lemma~\ref{lem:fibre}.
\end{proof}

The refinement by $W_2$ keeps the exponent $1/2$ on the part of the discriminant supported at repeated prime
factors. If $d_j=\log D_j$
and $w_2=\log b_n(D_2)$, then
\begin{equation}\label{eq:charge}
 \sum_{p\mid D_2}\log p\le \tfrac12d_2-w_2,\qquad
 1+\lfloor e_p/(n(n-1))\rfloor\le e_p/2\quad(e_p\ge2).
\end{equation}
The second inequality is immediate for $e_p=2$ and follows from $1+e_p/(n(n-1))\le e_p/2$ for $e_p\ge3$; multiplying it
by $\log p$ and summing over $p\mid D_2$ gives the first.

\section{Proper subvarieties and transpositions}\label{sec:proper}

We bound $\Psi_{Y,B}$ on a proper subvariety by averaging the heights of logarithmic forms in the cross ratios. The bound \eqref{eq:proper} gives the second
term of \eqref{eq:tail}.

Let $\cW$ be the subvariety of Section~\ref{sec:model}, with $d_{\cW}=\dim\cW$ and $r_{\cW}=d_{\cW}+3$. An
$r_{\cW}$-element label set $\cI$ is \emph{independent} if projection from $\cV$ to the configurations on $\cI$ is
dominant, that is, if the $d_{\cW}$ coordinates left after placing three labels of $\cI$ at $0,\infty,1$ are
algebraically independent. Such sets exist, and any four labels whose cross ratio is nonconstant extend to one:
place three of them at $0,\infty,1$, start with the coordinate of the fourth, and extend to a transcendence basis
among the remaining coordinates of the full list. This argument also shows that independence does not depend on the
normalizing triple.

For distinct $u,v\in\cI$ and a third label $w\in\cI$ let
\begin{equation}\label{eq:form}
 \omega_{\cI;uv}=\bigwedge_{i\in \cI\setminus\{u,v,w\}}\dd\log x_i,
 \qquad E_{\cI;uv}=E(\omega_{\cI;uv}),
\end{equation}
with $x_i$ formed from $u,v,w$ as in Section~\ref{sec:configuration} and $E(\psi)$ the divisor of a nonzero section
$\psi$ of $q^*L$. Only the sign of the wedge depends on these
choices: changing $w$ divides all coordinates by one of them, which changes the
logarithmic differentials by a unimodular basis change, and swapping $u,v$ inverts the ratios. By
independence and Lemma~\ref{lem:log}, the forms are nonzero regular sections of $q^*L$. We remove the images of the
zeros of these finitely many sections, with their conjugates, from the characteristic-zero open subset.

\subsection{The local estimate}

We bound the orders of the sections \eqref{eq:form} at good primes of exponent zero and one.

A pair $a=\{i,j\}$ is \emph{active} if the transposition $(ij)$ belongs to $G_{\cV}$ and the cross ratio of
$i,j,k,l$ is nonconstant on $\cV$ for all distinct $k,l$ outside the pair (in any order of the four entries). For
each cross ratio constant on $\cV$, we enlarge $S_0$ to contain the primes at which it specializes to $0,1,\infty$.
Then a good prime of exponent one has an active colliding pair at every place above it, by the inertia assertion in
Section~\ref{sec:model} and the distinct reductions of the two other roots. Our estimates are uniform in the pair,
which may depend on the place.

\begin{lemma}\label{lem:local}
At a good prime of exponent zero with $\bar y\in\bar B$, each section \eqref{eq:form} has order at least one in the
normalization $v(p)=1$. At a good prime of exponent one with colliding pair $a$, its order is at least
$g(a;\cI,u,v)/2$, where
\[
\begin{array}{l|c}
 \text{position of the pair}& g(a;\cI,u,v)\\ \hline
 a\cap \cI=\varnothing&2\\
 |a\cap \cI|=1&1\\
 a\subset \cI,\quad a\cap\{u,v\}=\varnothing&1\\
 a\subset \cI,\quad |a\cap\{u,v\}|=1&0\\
 a=\{u,v\}&r_{\cW}-3
\end{array}
\]
\end{lemma}

\begin{proof}
Distinct reduction on $\cI$ makes all $x_i$ units, so if $\bar y\in\bar B$, Lemma~\ref{lem:log} gives positive
order in the integer normalization. This proves the assertion at exponent zero, and the cases
$a\cap\cI=\varnothing$ and $|a\cap\cI|=1$ with the weaker bound $1/2$.

When $a\cap\cI=\varnothing$, the transposition $\sigma$ of $a$ fixes every label of $\cI$, acts on $C$ over the
base, and fixes the section without a sign, since it fixes each ordered function in the wedge. Take an integral local frame $\Theta$
of $L$ at $\bar y$, and write $\omega_{\cI;uv}=b\,q^*\Theta$. The generic identification with top forms
commutes with the group action over $Y_{K_0}$, and the frame is fixed, so at the chosen place $w$
\[
            \iota_w\big(b(z)\big)=b(\iota_w z)
                         =b(\sigma z)=b(z),
\]
where $\iota_w$ fixes the field of definition of $b$ and the first equality is evaluation in characteristic zero,
using a frame on the base. So $b(z)$ lies in the unramified subfield, and its positive valuation is an integer
although $z$ lies in a field of ramification index two.

When $a\subset\cI$ and $a\cap\{u,v\}=\varnothing$, take one label of $a$ as $w$ and call the
other $i$. Then $x_i$ is a unit, and $x_i-1$ has valuation $1/2$ by the determinant formula. When $a=\{u,v\}$, take any $w$ outside the pair. All $d_{\cW}$ entries are
then units with $v(x_i-1)=1/2$, since up to sign
\[
               1-x_i=\frac{[iw][vu]}{[iv][wu]}.
\]
For every such entry use $\dd\log x_i=((x_i-1)/x_i)\dd\log(x_i-1)$. By Lemma~\ref{lem:log} the modified wedge is a
section, since the new functions are still units off the boundary, and it is a nonzero rational function times the
original one. Once the resulting identities of sections are spread out on the open subsets where the scalar factors
are regular, the modified section has nonnegative order even at a singular reduction. This gives the case
$a=\{u,v\}$ and the case $a\subset\cI$ with $a\cap\{u,v\}=\varnothing$. Regularity suffices when $|a\cap\{u,v\}|=1$.
\end{proof}

\subsection{Choosing the projection}

We choose an independent set $\cI$ and a pair $\{u,v\}\subset\cI$ of \emph{anchors} at random, with a distribution
independent of the point and its primes, so that the expected order in Lemma~\ref{lem:local} is large for every
active pair.

The graph of active pairs is $G_{\cV}$-invariant, and its connected components, called \emph{blocks}, are cliques
(isolated vertices included): edge transpositions generate the full symmetric group on each component, and this
group preserves the graph.

\begin{lemma}\label{lem:blocks}
If $4\le r_{\cW}<n$, there is a probability distribution on pairs $(\cI,\{u,v\})$ with $\cI$ independent and
$\{u,v\}\subset \cI$ such that
\begin{equation}\label{eq:block}
           \mathbb E\big(1-g(a;\cI,u,v)/2\big)
                    \le \alpha-\dn
\end{equation}
for every active pair $a$. For $r_{\cW}=n$, the full label set and a uniform pair give equality with $\alpha$ in
place of $\alpha-\dn$ for every pair.
\end{lemma}

\begin{proof}
We average within the blocks, then place the anchors according to the shape of the graph.

Write $1-g/2$ as $1/2$ plus a correction, which is half the following number: $-1$ when both labels of the pair are
omitted from $\cI$, $1$ when both are retained and exactly one is an anchor, $4-r_{\cW}$ when the pair consists of
the two anchors, and $0$ otherwise.

Suppose that $\cI$ is independent and both anchors lie in a block of size $b$ having $a_0\ge2$ retained labels.
Average the whole choice, including $\cI$, over independent uniform permutations within each block; these come from
$G_{\cV}$ and so preserve independence. The inverse permutation takes a fixed pair in the chosen block uniformly to
any of its $\binom b2$ pairs. Of these, $2(a_0-2)$ have exactly one anchor and the other label retained, one
consists of the two anchors, and $\binom{b-a_0}2$ are omitted completely. The expected correction to $1/2$ is
therefore
\begin{equation}\label{eq:mean}
 \frac{2(a_0-2)+(4-r_{\cW})-\binom{b-a_0}{2}}{2\binom b2}
          =\frac{2a_0-r_{\cW}-\binom{b-a_0}{2}}{b(b-1)} .
\end{equation}
Pairs in other blocks have nonpositive correction. For the full label set, averaging over all anchor pairs gives
$n/(n(n-1))=1/(n-1)$.

Now let $r_{\cW}<n$. If there are at least two nonsingleton blocks, start with an edge in each. The four labels have
nonconstant cross ratio by activity, so they extend to an independent $\cI$. Place the anchors in the one of these
two blocks with fewer retained labels. Then $a_0\le r_{\cW}/2$, and \eqref{eq:mean} is nonpositive.

If there is one nonsingleton block and at least two isolated vertices, extend an edge and two isolated vertices, and
use the latter as anchors; then no active pair has positive correction. If there is just one isolated vertex, extend
an edge together with this vertex and a fourth label. Then $b=n-1$ and $a_0=r_{\cW}-1$ in \eqref{eq:mean}, and the
correction is at most
\[
 \frac{r_{\cW}-2}{(n-1)(n-2)}
 \le\frac1{n-1}-\frac1{(n-1)(n-2)} .
\]
For a single block of size $n$ use any independent $\cI$; the bound is then $r_{\cW}/(n(n-1))\le1/(n-1)-\dn$. With
no active edges the assertion is vacuous. These cases prove \eqref{eq:block}.
\end{proof}

\subsection{The bound on a proper subvariety}

We now bound $\Psi_{Y,B}(y)$ on a proper $\cW$. With $\SU=\SU(y)$, split $D=D_1D_2D_3$ as in Lemma~\ref{lem:sum}; the
third factor is powerful by Section~\ref{sec:model}. The total
possible loss at the bad primes of exponent one is $O_{\cW}(1)$, and \eqref{eq:charge} gives
\begin{equation}\label{eq:NB}
       \NT_B(y)\le\Nzero+d_1+\tfrac12d_2-w_2 .
\end{equation}

We average the section height inequalities of Lemma~\ref{lem:local}
with the distribution of Lemma~\ref{lem:blocks}. Fix $p\notin S_0$ of exponent one, and at each $w\mid p$ let
$a(w)$ be the colliding pair. With $v_w(p)=1$ and the local weights $a_w$ of \eqref{eq:pencil},
\[
 \sum_{w\mid p}a_w\,\mathbb E_{\cI,u,v}
              v_w(\omega_{\cI;uv}(z))
 \ge\sum_{w\mid p}a_w\,\mathbb E_{\cI,u,v}g(a(w);\cI,u,v)/2
 \ge 1-\alpha+\dn .
\]
The order is that of a coefficient in a model frame. One fixed distribution serves for all places and points.
The heights of all sections are $h_L(y)+O_{\cW}(1)$, uniformly because there are finitely many. Adding the contributions of exponent zero and using nonnegativity at other good primes gives
\[
 h_L(y)\ge\Nzero+(1-\alpha+\dn)d_1-O_{\cW}(1).
\]
Subtracting this from \eqref{eq:NB} gives
\begin{equation}\label{eq:proper}
 \Psi_{Y,B}(y)\le(\alpha-\dn)d_1+\tfrac12d_2-w_2+O_{\cW}(1).
\end{equation}
Only the implicit constant and the open subset depend on the subvariety. At full dimension the argument would give only
$\alpha d_1$ in the first term; the next section recovers the extra saving from the size of the archimedean configuration.
\section{The full configuration space}\label{sec:full}

This section proves Proposition~\ref{prop:full}, which gives the
first term of \eqref{eq:tail}: comparing the averaged divisor of the
forms \eqref{eq:form} with that of the cycle tuple saves a
multiple of $k_n\log H(F)-\log D$. Subsection~\ref{sec:direct} gives
a second proof, without the cycle tuple.

Here $\cW=\Uconf$, $r_{\cW}=n$, $d_{\cW}=n-3$, $\cI$ is the full
label set, and $E_{uv}=E_{\cI;uv}$. On
the normal cover $C$ form the effective rational Cartier divisors
\[
 \Eav=\binom n2^{-1}\sum_{u<v}E_{uv},\qquad
 \Dcyc=\frac{n-1}{\#\cyc}\sum_{c\in\cyc}(\pi_c=0),
\]
where $(\pi_c=0)$ is the pullback of the $c$th coordinate hyperplane
of the projective cycle tuple. Hence
\begin{equation}\label{eq:heightclasses}
 h_{\Eav}(z)=h_L(y)+O(1),\qquad
 h_{\Dcyc}(z)=(n-1)\sht(P(F))+O(1).
\end{equation}
At good finite primes the order of $\Dcyc$ in the normalization
$v(p)=1$ is
\begin{equation}\label{eq:ordcycle}
                 e_p-(n-1)l_p ,
\end{equation}
since the minimum valuation is subtracted from every projective
coordinate and, by the edge count in Lemma~\ref{lem:cycleht}, the
mean valuation before subtraction is $e_p/(n-1)$. In particular the
order is zero at exponent zero and one at exponent one.

\begin{proposition}\label{prop:trees}
On $C$ one has
\begin{equation}\label{eq:divcomp}
                        \Eav\ \ge\ \gn\Dcyc .
\end{equation}
\end{proposition}

\begin{proof}
At a prime divisor we bound $\ord E_{uv}$ below by a sum over the
nested coincidence classes, then average over the anchors.

Fix a prime divisor of $C$, with valuation $\nu$ and residue field
of characteristic zero, and represent the generic labeled points by
primitive rows over the valuation ring. For $c_{ij}=\nu([ij])$ the
order of $\Dcyc$ is
\begin{equation}\label{eq:ordD}
     2\sum_{i<j}c_{ij}-(n-1)\min_{c\in\cyc}\sum_{ij\in c}c_{ij}
                   \le 2\sum_{i<j}c_{ij},
\end{equation}
by the projective calculation of \eqref{eq:ordcycle}, now with
arbitrary representatives.

We may arrange that every residue class of points has at most
$m=\lfloor n/2\rfloor$ elements. If a class has size $k>n/2$, move
it to zero by an integral change of coordinates and divide the
affine coordinate by a uniformizer. In integral homogeneous
coordinates this diagonal substitution has determinant of valuation
one, and restoring primitivity divides exactly the rows in the chosen
class by the uniformizer. Orders inside this class thus drop by one,
those inside its complement increase by one, and those between the
two stay zero. The total $\sum c_{ij}$ decreases by
$\binom k2-\binom{n-k}2>0$, so the iteration terminates.

For each integer $t\ge1$ take the nonsingleton classes for
coincidence modulo the $t$th power of the uniformizer; in a common
unit chart, two rows coincide projectively to this precision
precisely when $c_{ij}\ge t$. With repetitions at successive
depths, these classes form a finite family $\mathcal S_\nu$ of
nested or disjoint subsets, each with $2\le |S|\le m$. Counting
pairs at each depth gives
\begin{equation}\label{eq:sumcuts}
             2\sum_{i<j}c_{ij}=\sum_{S\in\mathcal S_\nu}|S|(|S|-1).
\end{equation}

Fix anchors $u,v$ and let $\cI_{uv}\coloneqq\cI\setminus\{u,v\}$.
For distinct $i,j\in\cI_{uv}$,
\begin{equation}\label{eq:cutlength}
 \nu(1-x_i/x_j)= c_{ij}+c_{uv}-c_{iv}-c_{ju}.
\end{equation}
Each $S\in\mathcal S_\nu$ contributes
\[
   (\one_S(i)-\one_S(u))(\one_S(j)-\one_S(v))
\]
to the right side: one if the partition $S\mid S^c$ separates
$\{i,j\}$ from $\{u,v\}$, minus one if it separates $\{i,v\}$ from
$\{j,u\}$, and zero otherwise. No two sets give opposite signs for
the same four labels, since all four intersections of their parts
would be nonempty, contradicting nesting or disjointness.
The positive part of \eqref{eq:cutlength} thus counts, with
multiplicities, exactly the partitions separating $\{i,j\}$ from
$\{u,v\}$.

For every partition with $u,v$ on one side let $A_S\subset\cI_{uv}$
be the other side. These sides are again nested or disjoint, since
the sides containing $u,v$ meet and one of the four intersections of
the sides of any two partitions is empty. Choose a spanning tree
$\mathcal T$ on $\cI_{uv}$ in which every $A_S$ induces a connected
subtree; to obtain one, adjoin $\cI_{uv}$ and the singletons to the
family, ignoring repetitions, and, from the bottom up, join the
maximal proper children of each set by a tree. For any orientation
of the edges,
\[
 \omega_{\cI;uv}=\pm\bigwedge_{ij\in\mathcal T}\dd\log(x_i/x_j),
\]
because, as $x_w=1$, the differences along paths recover all
logarithmic differentials, giving an integral inverse to this square
change of basis. For each edge with $\nu(1-x_i/x_j)>0$, put
$f=x_i/x_j$ and replace $\dd\log f$ by $((f-1)/f)\dd\log(f-1)$. As
in Lemma~\ref{lem:log}, the resulting wedge has at worst a simple
logarithmic pole at the divisor, since $f$ and $1-f$ are units off
the boundary; the coefficient removed has order $\nu(1-f)$ because
$\nu(f)=0$. Thus
\begin{align}
 \ord E_{uv}
 &\ge \sum_{ij\in\mathcal T}\max\{0,\nu(1-x_i/x_j)\}\notag\\
 &=\sum_{\substack{S\in\mathcal S_\nu\\u,v\ \text{together}}}
                                (|A_S|-1),\label{eq:ordertree}
\end{align}
where the equality counts the edges of each induced subtree with
multiplicity.

Averaged over the anchors, a class of size $k$ contributes
\[
 \frac{\binom{n-k}2(k-1)+\binom k2(n-k-1)}{\binom n2}
   =\frac{(k-1)(n-k-1)}{n-1}
   =k(k-1)\left(\frac1k-\frac1{n-1}\right)
\]
to the right side of \eqref{eq:ordertree}, and this
is at least $\gn k(k-1)$ as $k\le m$. Summing over $\mathcal S_\nu$
and applying \eqref{eq:sumcuts} and \eqref{eq:ordD} proves
\eqref{eq:divcomp} at the chosen prime divisor; as $C$ is normal, the
rational Cartier difference is effective.
\end{proof}

\begin{remark}
For a single pair the coefficient per unit of discriminant order is
$1/2-1/(n-1)=1-\alpha$. In higher degree larger classes occur even in
a balanced configuration, and the smallest coefficient in the proof
is $\gn$, positive but smaller than $1-\alpha$ from $n=6$ on. At the
primes of exponent one we retain the larger coefficient.
\end{remark}

\begin{proposition}\label{prop:full}
On a fixed dense open subset of the full configuration space,
\begin{equation}\label{eq:full}
 \Psi_{Y,B}(y)\le \alpha d_1+\tfrac12 d_2-w_2
          -\gn\big(k_n\log H(F)-\log D\big)+O_n(1).
\end{equation}
\end{proposition}

\begin{proof}
Clearing the denominators of the effective difference in
\eqref{eq:divcomp} by a fixed integer $b>0$ makes
$b(\Eav-\gn\Dcyc)$ effective Cartier, and its canonical section is
regular by normality. Spread out the sections,
divisors and their identities away from a fixed finite set; the line
bundle identity and the equality of the tensor products of sections
then extend at all good primes, so the local order is $b$ times the
difference of the two displayed orders. At a good prime of exponent
zero meeting $B$, Lemma~\ref{lem:local} and \eqref{eq:ordcycle} give
order at least one for the difference, and at exponent one
Lemmas~\ref{lem:local} and~\ref{lem:blocks} give order at least
$1-\alpha-\gn$. Other good local contributions are nonnegative. At
the remaining places the local heights are bounded below, uniformly in the
exponent of each bad prime, by the uniform bound of
Section~\ref{sec:log} applied to this single section and divided
by $b$. From
\eqref{eq:heightclasses},
\[
 h_L(y)\ge\Nzero+(1-\alpha-\gn)d_1
                     +\gn(n-1)\sht(P(F))-O_n(1).
\]
By \eqref{eq:hcycle}, $(n-1)\sht(P(F))$ is at least
$k_n\log H(F)-d_2-d_3-O_n(1)$, since $l_p$ vanishes at exponent one.
Inserting this bound and subtracting from \eqref{eq:NB} yields
\eqref{eq:full}.
\end{proof}

\subsection{A direct proof at infinity}\label{sec:direct}

We give a second proof of Proposition~\ref{prop:full}, using only
the cross ratios and the real minimum defining $H$. The two proofs
isolate two different ways in which the height of the configuration
could be lost. The projective
cycle tuple can thus be omitted from the construction of $M$: keeping
the assertions on reduction and inertia in Lemma~\ref{lem:cycleht},
one passes directly from Section~\ref{sec:proper} to this proof.

\begin{proof}[Second proof of Proposition~\ref{prop:full}]
We repeat the tree argument with chordal distances in place of
orders. Equip $L$ with a fixed continuous metric
$\|\cdot\|_\infty$ at infinity, pulled back to $C$. At any complex
embedding of the field of the labeled lift put
\[
 d_{ij}=\frac{|\det(\ell_i g,\ell_j g)|}
                {\|\ell_i g\|_2\|\ell_j g\|_2},\qquad
 a_{ij}=-\log d_{ij},
\]
where $g$ attains the Julia minimum; these are chordal distances on
$\PP^1(\C)$ and their negative logarithms. The triangle inequality
follows by writing $d_{ij}$ as $1/\sqrt2$ times the Euclidean matrix
norm of the difference of the orthogonal projections onto the two
lines. Since $\det g=1$,
\begin{equation}\label{eq:archidentity}
       2\sum_{i<j}a_{ij}= k_n\log H(F)-\log D(F).
\end{equation}

Next we bound below the diameter of any $m+1$ of the lines
$\ell_i g$. Let $b_i=\ell_i g/\|\ell_i g\|_2$, and write $^*$ for the conjugate
transpose. We claim that
\[
                   \sum_i b_i^*b_i=\tfrac n2\,\mathrm{Id}.
\]
The sum is real symmetric by conjugation, with trace $n$. For each
real symmetric traceless $A$, differentiating the logarithm of
the product of row norms at $g\exp(\tau A)$ shows that the trace
pairing of the sum with $A$ vanishes. Pairing the identity with any
$b_j$ gives $\sum_i(1-d_{ij}^2)=n/2$, with $d_{jj}=0$. So no $m+1$
rows have diameter below $\eps_n=(1-n/(2(m+1)))^{1/2}>0$, since
their contribution alone would exceed $n/2$.

For $t\ge0$ join $i$ to $j$ when $d_{ij}\le e^{-t}$, and let
$t_{ij}$ be the last time at which $i,j$ lie in one connected
component. The direct edge and the triangle inequality along a path
of at most $n-1$ edges give
\[
              a_{ij}\le t_{ij}\le a_{ij}+\log(n-1).
\]
Fix $T_0>0$ with $(n-1)e^{-T_0}<\eps_n$ and put
$c_{ij}=\max(0,t_{ij}-T_0)$. For $t>T_0$ the components have size at
most $m$. As $t$ grows they shrink by inclusion, changing only at
finitely many edge lengths. Weight each nonsingleton component $S$
by the total time $\lambda_S$ after $T_0$ during which it occurs.
Then
\[
  c_{ij}=\sum_{S\supset\{i,j\}}\lambda_S,\qquad
  c_{ij}=a_{ij}+O_n(1),
\]
and these weighted sets form a nested or disjoint family; singletons
contribute nothing.

For fixed anchors $u,v$ take the tree $\mathcal T$ on the other
labels from the proof of Proposition~\ref{prop:trees}, in which each
side opposite the anchors is connected. Equivalently, since these
sides are nested or disjoint, join the maximal proper children of
each side by a tree, from the smallest sides up, and connect the
resulting trees. Put $f_{ij}=x_i/x_j$ on its oriented edges, and
$[a]_+=\max(a,0)$. The cross-ratio identity, in which the row norms
cancel, gives
\[
 -\log|1-f_{ij}|=a_{ij}+a_{uv}-a_{iv}-a_{ju}.
\]
Replacing each $a_{kl}$ by $c_{kl}$ changes each positive part by
$O_n(1)$.
In the resulting expression each set separating $\{i,j\}$ from
$\{u,v\}$ contributes $\lambda_S$; a set producing a negative term
would cross it, so cannot occur with it. Each opposite side $A_S$
contributes through its $|A_S|-1$ tree edges, which proves
\[
 \sum_{ij\in\mathcal T}[-\log|1-f_{ij}|]_+
    =\sum_{S:\ u,v\ \text{together}}\lambda_S(|A_S|-1)+O_n(1).
\]

For every edge with $|1-f_{ij}|<1/2$, replace $\dd\log f_{ij}$ by
$\dd\log(f_{ij}-1)$ in the tree wedge for $\omega_{\cI;uv}$, which by
Lemma~\ref{lem:log} gives a global regular section. As there are
finitely many trees and choices of replacements, one constant bounds
the norms of all new sections on the compact complex space. On each
changed edge the scalar recovering the old wedge has modulus
$|(f_{ij}-1)/f_{ij}|\le 2|1-f_{ij}|$, and each unchanged edge adds
at most $\log 2$ to the positive part. Hence
\[
 -\log\|\omega_{\cI;uv}(z)\|_\infty
     \ \ge\ \sum_{ij\in\mathcal T}[-\log|1-f_{ij}|]_+-O_n(1).
\]
The section $\omega_{\cI;uv}$ is fixed; only the comparison section
depends on the point.

Average over all anchors. Each component of size $k$ contributes, as
before, $\lambda_S(k-1)(n-k-1)/(n-1)\ge\gn\lambda_Sk(k-1)$. Since
$\sum_S\lambda_S|S|(|S|-1)=2\sum_{i<j}c_{ij}$, the identity
\eqref{eq:archidentity} gives
\[
 \mathbb E_{u,v}\big(-\log\|\omega_{\cI;uv}(z)\|_\infty\big)
          \ge\gn(k_n\log H(F)-\log D(F))-O_n(1).
\]
As the field embeddings only permute the roots, this holds with the
absolute archimedean weights. At finite places the same averaged
sections contribute at least $\Nzero+(1-\alpha)d_1-O_n(1)$,
by Lemmas~\ref{lem:local} and~\ref{lem:blocks}; at good primes of
higher exponent we use only regularity. Summing the heights of the
fixed sections with the averaging weights and applying \eqref{eq:NB}
gives \eqref{eq:full}.
\end{proof}

\section{Proof of the tail estimate}\label{sec:finish}

We prove Theorem~\ref{thm:tail}, counting moduli points by
\eqref{eq:CV} and the orbits over each point by Lemma~\ref{lem:sum},
and deduce Theorem~\ref{thm:all}.

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
We first prove the bound without height restriction on each fixed
proper closed subvariety, by induction on its dimension, and then
treat the full configuration space. Taking the Zariski closure of
the rational points considered, we may work over $\Q$. If an
irreducible component over $\Q$ splits geometrically, every rational
point lies in the intersection of its distinct conjugate components,
a closed set of smaller dimension, so we may assume geometric
integrality. Throughout we use dyadic bands $X_j\le D_j<2X_j$
($j=1,2,3$) and $W_2\le b_n(D_2)<2W_2$.

In dimension zero, use the finitely many cross ratios of one
labeled representative of the point. Outside a fixed finite set of
primes they avoid $0,1,\infty$ upon reduction, in every ordering, so
by Lemma~\ref{lem:cycleht} no other prime has exponent one.
Lemma~\ref{lem:sum} with this fixed set gives $O(X^{1/2+\eps})$
after summation, since $W_2\ll X_2^{1/(n(n-1))}$
and $X_2X_3\ll X$.

For positive-dimensional proper $\cW$, fix the model, boundary,
sections and bad primes, and work on the open subset of
\eqref{eq:proper} and Lemma~\ref{lem:apriori}. Let $c_{\cW}\log X$
bound both quantities of that lemma, with $c_{\cW}\log 2\ge1$. Choose $\eta>0$ with $c_{\cW}\eta\le\eps$
and exclude the exceptional set $\cE$ of \eqref{eq:CV} for this
$\eta$, before choosing any band. The number of rational moduli
points giving at least one form in a band is
\[
             \ll_{\cW,\eps} X^\eps X_1^{\alpha-\dn}X_2^{1/2}/W_2
\]
by \eqref{eq:CV} with $R=c_{\cW}\log X$ and
\[
 u=(\alpha-\dn)\log X_1+\tfrac12\log X_2-\log W_2+C_{\cW}
\]
for a large fixed $C_{\cW}$; by \eqref{eq:proper}, any one form in
the band puts the point below this threshold. The open subset maps
isomorphically to its image. For each such point $\SU(y)$ is now
fixed, though its forms may have different discriminants, and
Lemma~\ref{lem:sum} gives at most
$O_{\cW,\eps}(X^\eps W_2X_3^{1/2})$ orbits in this band. The term
$-\log W_2$ in the threshold comes exactly from \eqref{eq:charge}, so
$W_2$ cancels and the orbit count is
\[
        \ll_{\cW,\eps} X^{2\eps} X_1^{\alpha-\dn}(X_2X_3)^{1/2}
                  \le X^{2\eps+\alpha-\dn}
\]
up to a constant, since $\alpha-\dn>1/2$ and $X_1X_2X_3\le X$. There
are $O((1+\log X)^4)$ bands. The omitted sets are fixed independently
of $X$ and have closures of strictly smaller dimension in $\cW$, so
the induction hypothesis applies to each. Taking smaller initial
exponents absorbs the logarithms.

Finally apply the same argument on the full configuration space
with \eqref{eq:full}. For $\htJ(F)>H_0$ and $D\le X$ the threshold is now
$\alpha\log X_1+\tfrac12\log X_2-\log W_2
-\gn(k_n\log H_0-\log X)+C_1$, with $C_1$ independent of $H_0$; it
may be negative. The extra factor in the point count is then at most
\[
            \exp\big(-\gn(k_n\log H_0-\log X)\big)
               =\left(\frac{X^{1/k_n}}{H_0}\right)^{\tn}.
\]
The set excluded by \eqref{eq:CV} does not depend on this threshold,
and the exponent of $X_1$ is now $\alpha$. The proper subvarieties
already treated give the other term in \eqref{eq:tail}, which proves
the theorem uniformly in $H_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Fix $\theta$ as in Theorem~\ref{thm:grow}. With
$H_0=X^{1/k_n+\theta}$, Theorem~\ref{thm:tail} shows that the orbits
excluded by \eqref{eq:grow} number
$O(X^{\alpha-\min(\tn\theta,\dn)+\eps})$, and by inclusion this bound
applies to every subfamily. Take $\eps<\min(\tn\theta,\dn)/2$. For
the last assertion, subtract the counts with the two Galois
conditions from the unrestricted counts with no local conditions.
\end{proof}

\section{Sharpness of the tail exponent}\label{sec:lower}

We prove Corollary~\ref{cor:sharp}: the exponent of the height
ratio in Theorem~\ref{thm:tail} cannot be increased, even for
irreducible forms. In this section $H=\htJ$. Recall that
$m=\lfloor n/2\rfloor$, and put $\beta_*=1/2+1/m=\alpha+\gn$.

\begin{lemma}\label{lem:lowervol}
For every signature $s$ and all sufficiently small $t>0$ one has
\[
 \vol\{F\in V_{n,s}:z(F)\in\halfdom,\ 1/2<H(F)\le1,\
                      0<|\Delta(F)|\le t\}\gg_{n,s} t^{\beta_*}.
\]
\end{lemma}

\begin{proof}
We cluster the roots in bounded affine charts, check compactness of
the Julia points, and compute the volume.

If $n=2m+1$, take one cluster of $m$ roots near a real center and the
remaining $m+1$ roots well separated from it and one another. The
number of real roots in the cluster is congruent to $m$ modulo two and
lies between $\max(0,s-m-1)$ and $\min(s,m)$; such an integer exists
since $s$ is odd and at least one. Nonreal roots come with their
conjugates. If $n=2m$ and $s>0$, use two clusters of size $m$ at
separated real centers, splitting $s$ as a sum of two integers in
$[0,m]$ of the parity of $m$; this is possible since $s$ is even and
at least two. This also works for $s=0$ and $m$ even. In the
remaining case take a cluster of $m$ roots near a nonreal center in
the upper half-plane, and its conjugate cluster. Put
$h_0=1$ in odd degree and $h_0=2$ in even degree.

Each real center ranges over a fixed small interval, or the upper
nonreal center over a fixed small disc off the real axis. In a
cluster the roots are the center plus $\xi$ times a centered list of
pairwise separated offsets, with $\xi>0$ small. The offsets range
over a fixed relatively open bounded set in the mean-zero subspace,
with the prescribed reality conditions and pairwise distances
bounded above and below by positive constants; subtracting the mean
from any distinct list of the given type shows that such sets
exist. Unclustered roots range over fixed separated neighborhoods,
and distances between clusters are bounded below. By the linear change
to the mean and the centered coordinates, the volume in root
coordinates is $\asymp\xi^{h_0(m-1)}$; for a conjugate pair of
clusters the single complex mean leaves $2(m-1)$ real offset
coordinates.

The Julia heights of these monic forms are bounded above (take the
identity matrix) and below by positive constants. For the lower
bound, the graph argument of Lemma~\ref{lem:cycleht} gives a cycle
avoiding the edges inside any cluster; the absolute product of its
determinants is bounded below and at most the square of the product
of the row norms after any determinant-one substitution. For each
root list the positive leading coefficients making the height lie in
$(1/2,1]$ form an interval of length bounded below inside a fixed
compact subinterval of $(0,\infty)$.

The Julia points stay in a compact subset of $\HH$. Suppose instead
that the minimizing matrices $g$ have largest singular value $\lambda\to\infty$ along a sequence; pass to limiting
root lists and singular directions. Each row outside the limiting
contracting direction has transformed norm $\asymp\lambda$, and
every norm is $\gg\lambda^{-1}$. In odd degree the bounded product
rules this out. In even degree, since at most $m$ rows approach any
single direction, one whole cluster would have all norms
$\asymp\lambda$ and the other all norms $\asymp\lambda^{-1}$.

To exclude this, let $b_i=\ell_i g/\|\ell_i g\|_2$ and
$M_j=\sum_{i\text{ in cluster }j}b_i^*b_i$ for $j=1,2$. As in
Subsection~\ref{sec:direct}, the minimum gives
$M_1+M_2=m\,\mathrm{Id}$: the sum is real by conjugation, and differentiating the log product
along $\exp(\tau A)$ for real symmetric traceless $A$ makes its trace
pairing with $A$ vanish. Each $M_j$ has trace $m$, so
$\det M_1=\det M_2$. By the two-column determinant identity,
\[
  \det M_j=\sum_{i<k\text{ in cluster }j}
        \frac{|[ik]|^2}{\|\ell_i g\|_2^2\|\ell_k g\|_2^2}.
\]
With the original rows monic, these quantities are respectively
$\asymp \xi^2\lambda^{-4}$ and $\asymp \xi^2\lambda^4$ for the two
clusters, a contradiction.

Take $\xi=c\,t^{1/(h_0m(m-1))}$ with $c>0$ small and fixed. Then
$|\Delta|\asymp\xi^{h_0m(m-1)}\le t$, and by the Jacobian in
Lemma~\ref{lem:collide} the coefficient volume is at least a
constant times
\[
       \xi^{h_0(m-1)}\xi^{h_0m(m-1)/2}\asymp t^{\beta_*}.
\]
The root ordering has bounded multiplicity. By transitivity and an
open cover, finitely many fixed real determinant-one substitutions
move every point of the compact set of Julia points into
$\halfdom$, so one of them works on a fixed positive fraction of
this volume; it preserves coefficient volume, discriminant and
height.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
Set $T=2X^{1/k_n+\theta}$ and $t=X/T^{k_n}$, and impose in
Proposition~\ref{prop:H} the semialgebraic restriction
$1/2<H(F/T)\le1$, $0<|\Delta(F/T)|\le t$. By
Lemma~\ref{lem:lowervol} the main term for $S_n$ forms is
\[
      \gg T^{n+1}t^{\beta_*}\asymp X^{\alpha-\tn\theta}.
\]
The error is $O(T^{n+1-\delta_0})$ with $\delta_0>0$, decreased if
necessary for the Galois restriction; by strict inequality of the
exponents at $\theta=0$, it is of smaller order for all sufficiently
small fixed $\theta>0$. For the upper bound take $\tn\theta<\dn$ in
Theorem~\ref{thm:tail} and let $\eps$ tend to zero. The same proof
gives the lower bound on the reducible side when
$s\rho^*(\Sigma)>0$.
\end{proof}
\section{From the truncated height inequality to counting}\label{app:count}

This section deduces the counting inequality~\eqref{eq:CV}, used
in the proof of Theorem~\ref{thm:tail}, from the rational case of
the truncated height inequality of \cite{V}.

\begin{proposition}\label{prop:C}
Inequality \eqref{eq:CV} holds for every smooth projective
geometrically integral variety $Y$ over $\Q$ of positive
dimension, every reduced simple normal crossings divisor $B$ on
$Y$ and every ample divisor $A$ on $Y$. The exceptional set is
independent of both $u$ and $R$.
\end{proposition}

In outline, a failure of \eqref{eq:CV} would give sets containing
$\exp(\sigma R+o(R))$ points with $\Psi\le wR+o(R)$, for some
$\sigma>w$. To a generic point of these sets we attach a field
$\mathcal{F}_0$ and a degree $\beta(\mathcal{F}_0)$, and it
suffices to show
\[
             \underbrace{\sigma\le\beta(\mathcal{F}_0)}_{\text{counting}}
                       \qquad\text{and}\qquad
             \underbrace{\beta(\mathcal{F}_0)\le w}_{\text{heights}} .
\]
Lemma~\ref{lem:beta}, in the third subsection, proves the
heights inequality and nonnegativity of the degree over every
auxiliary field. Lemma~\ref{lem:slope} extends nonnegativity to
all tangent quotients, and Lemmas~\ref{lem:copies}--\ref{lem:step}
and Proposition~\ref{prop:exponent} prove the counting inequality. The
final subsection gives an independent argument for curves.

The argument draws on Ma's argument \cite[Sections~2--7]{Ma}. We use one
ultrafilter throughout the refinement by congruences of
Subsection~\ref{app:refine}. Each refinement enlarges a field of
parameters constant on the congruence classes, which controls
subspaces chosen after a refinement without interchanging a
pointwise limit and a supremum. For tensor products
we use Chen and Moriwaki \cite[Corollary~5.6.2]{CM} with no
archimedean places.

\subsection{The precise Diophantine input}\label{app:V}

We use the rational case of the truncated height inequality of
\cite{V}. For
the data of Proposition~\ref{prop:C}, in every dimension, it gives for each $\eta>0$ a proper closed subset
outside which
\begin{equation}\label{eq:V}
           h_{K_Y+B}(y)\le \NT_B(y)+\eta h_A(y)+O_\eta(1)
                         \qquad(y\in Y(\Q)).
\end{equation}
We check the specialization, since the truncation and
the height normalization both affect the exponent in
\eqref{eq:CV}.

In the statement of \cite{V}, $K$ is the number field over which
points are taken and $r$ bounds their degree. We take $K=\Q$ and
$r=1$, so the points are rational points. The smooth projective
variety $Y$ is proper and integral. At every point the ideal of $B$ is
generated by the product of a subset of a regular system of
parameters, possibly the empty product, so the normal crossings
condition of \cite{V} holds with the identity chart. For ample
Cartier $A$, the Hilbert polynomial of a very ample multiple gives
the lower bound on dimensions of sections, along a sequence of
multiples, by which \cite{V} defines bigness, and rational
multiples are absorbed into $\eta$. The universal properties
defining the log canonical bundle in \cite{V} give the
determinant of the differentials tensored with $\OO(B)$:
$\Omega^1_{Y/\Q}$ represents relative derivations and has rank
$\dim Y$, its top exterior power represents the alternating maps
in those definitions, and the canonical section cutting out $B$
exhibits its divisor line, while conversely any such section
identifies its line with $\OO(B)$. A bundle with these properties
exists, is unique up to isomorphism as a representing sheaf, and
satisfies the rank condition of \cite{V} by smoothness. Hence the
height of the bundle chosen in \cite{V} differs from the usual log
canonical height by a bounded function.

A rational point has minimal field $\Q$ inside $\overline\Q$, of
degree and absolute discriminant one. Take a proper model over
$\Z[1/M_0]$, with $M_0$ large enough that the boundary spreads out.
For $p\nmid M_0$ a rational point extends uniquely over
$\Z_{(p)}$ by properness, so the contact condition of \cite{V} at
$p$ holds exactly when its reduction lies in the closure of the
support of $B$. Hence a contact at a crossing, a reduction lying in the closure of
the support of $B$ where several components meet, counts once, not
once for each branch.
The counting function of \cite{V} is a sum, finite away from $B$,
of $\log p$ over the primes at which the condition holds. Two
proper models with the same generic pair agree away from finitely
many primes, after spreading out the generic isomorphism and its
inverse, and changing finitely many primes alters the counting
function by $O(1)$, uniformly even for points arbitrarily close to
$B$.

For either line bundle $L$ in \eqref{eq:V}, choose very ample $L_1,L_2$ with
$L\simeq L_1\otimes L_2^{-1}$. The closure of the joint embedding
in the product of projective spaces over $\Z$ is a proper model on
which $\OO(1,-1)$ extends $L$. Give it a continuous
conjugation-invariant metric at infinity; a choice of stalk bases
expresses this metric by a scale, as in the definition of heights
in \cite{V}. At a finite place the point extends over the completed
valuation ring by properness, uniquely by separatedness. A frame at the reduction generates the pulled-back
lattice, and the order of a chosen fiber vector is the order of its
coefficient in that frame; changes of frame are units. Such a frame
exists on some neighborhood of the reduction, so the condition
defining the order in \cite{V} is nonvacuous and specifies a
unique integer, namely this order. A stalk basis specifies a nonzero
fiber vector at the closed point, which explains the
coordinate $1$ in the Weil height of \cite{V}.
On $\Q$-points that height is
\[
  \sum_p\ord_p(x)\log p-\log\|x\|_\infty
       =-\sum_w\log\|x\|_w
            \qquad (0\ne x\in L_y),
\]
which is independent of $x$ by the product formula. On algebraic
points the same construction sums over the places of the minimal
field with local multiplicities and divides by its degree, giving
a height on all algebraic points as \cite{V} requires. By primitive
local coordinates and the equivalence of continuous metrics on a
compact complex space, it agrees up to $O(1)$ with the usual
difference of projective heights. This supplies the required heights and
proves \eqref{eq:V}.

\subsection{A field of rational tuples and its valuations}\label{app:field}

We view a family of rational points as one point over a large
field, and represent the normalized absolute values of its
elements by a measure on valuations (Lemma~\ref{lem:limit}).

Let $\UF$ be an ultrafilter on an index set $\mathcal{A}$, and call
a set of indices \emph{large} if it belongs to $\UF$. Let the
\emph{scales} $R_i\ge1$ tend to infinity along $\UF$, and write $\limU$ for the limit along
$\UF$ of a bounded real family. Write $h(a)=\log\max(|b|,|d|)$ for
$a=b/d$ in lowest terms, and put
\[
   \KK=\{(a_i)_{i\in \mathcal{A}}\in\Q^{\mathcal{A}}:\ h(a_i)=O(R_i)\}/\text{equality on a large set}.
\]
The elementary height bounds for sums, products and inverses show
that $\KK$ is a field; for inversion, replace any zero values off a
large set by one. For adelic calculations we use only finitely
generated subfields $\mathcal{F}/\Q$ of $\KK$, even when a larger
field is used to choose parameters.

If a tuple $x$ of fixed finite length generates $\mathcal{F}$, the
polynomial relations among its coordinates describe an integral
affine variety. By
finite generation of the ideal of relations, the representative
tuples $x_i$ lie on it on a large set. They also avoid each fixed
proper closed subset on a large set, a property we call
\emph{genericity along $\UF$}. Every element of $\KK$ algebraic over
$\Q$ is rational, since a fixed polynomial it satisfies has
finitely many rational roots and $\UF$ chooses one of them. Hence
$\mathcal{F}/\Q$ is regular, and smooth projective models of
$\mathcal{F}$ obtained by resolution are geometrically integral. On
a large set the points lift to the domain of each fixed birational
map, and there every fixed ample logarithmic height is $O(R_i)$,
since projective coordinates are fixed rational functions.
Conversely, by the same height estimates, a family of points with
ample height $O(R_i)$ in a fixed affine chart gives such tuples. A
point or numerical expression defined only on a large set is given
arbitrary bounded values elsewhere before a limit is taken. Each
fixed finite list of identities among representatives is needed
only on the intersection of its finitely many large sets, which is
again large.

For $f\in \mathcal{F}^\times$ choose everywhere nonzero
representatives $f_i$, and put
\[
 a_{iw}(f)=-\log|f_i|_w,\qquad c_p=\log p,\quad c_\infty=0
\]
for the usual places $w$ of $\Q$. In particular
$\sum_w|a_{iw}(f)|=2h(f_i)$.

\begin{lemma}\label{lem:limit}
There is a finite measure $\mu$ on pairs $(v,c)$, where $v$ is a
real additive valuation of $\mathcal{F}$ trivial on $\Q$,
$0\le c<\infty$, and $v(\mathcal{F}^\times)\subset c\Z$ if $c>0$.
For a fixed finite list of elements $f$, call a continuous
positively homogeneous function $G$ of $((a_f)_f,c)$ a \emph{test}
if it is bounded in absolute value by a constant times
$\sum_f |a_f|$ and extends continuously to $c=\infty$ for bounded
$a_f$. For every test
\begin{equation}\label{eq:test}
 \int G((v(f))_f,c)\,\dd\mu
    =\limU\frac1{R_i}\sum_w G((a_{iw}(f))_f,c_w).
\end{equation}
In particular $\int v(f)\,\dd\mu=0$. A chosen moving prime $p_i$
with $\log p_i=o(R_i)$ can be \emph{marked}, that is, represented
by a separate atom of mass one, with $c=0$ and
$v_*(f)=\limU a_{i,p_i}(f)/R_i$.
\end{lemma}

\begin{proof}
We set aside the term of a marked prime in each sum, construct
$\mu$ as a weak limit, and check its valuations. Divided by $R_i$,
the set-aside term is exactly
\[
 G\big((a_{i,p_i}(f)/R_i)_f,(\log p_i)/R_i\big)
       \ \longrightarrow_{\UF}\ G((v_*(f))_f,0),
\]
so by homogeneity the stated atom of mass one represents it.
Multiplicativity and the ultrametric inequality pass to its limit,
and constants have value zero; trivial valuations are allowed. If
the same pair occurs elsewhere, the marked atom stays a separate
point of the measure space.

Enumerate $\mathcal{F}^\times$ as $(f_j)_{j\ge1}$ and fix $B_j\ge1$
with $2h(f_{j,i})\le B_j R_i$ for all $i$. Set
\[
 L_{iw}=\sum_{j\ge1}2^{-j}|a_{iw}(f_j)|/B_j,
\]
whose sum over $w$ is at most $R_i$. For each remaining place with
$L_{iw}>0$ put mass $L_{iw}/R_i$ at
\[
 \left((a_{iw}(f_j)/L_{iw})_{j\ge1},\,c_w/L_{iw}\right)
       \in\prod_{j\ge1}[-2^jB_j,2^jB_j]\times[0,\infty],
\]
and take the weak limit along $\UF$ on this compact space, by the
Riesz representation theorem.
Places of zero weight contribute nothing, so homogeneity gives
\eqref{eq:test} for the unmarked terms.

On the support, the partial sums of $\sum_j2^{-j}|v(f_j)|/B_j$
are bounded by one, and the integral of one minus the first $J$
terms is at most $2^{-J}$ before and after passage to the
limit. The sum is therefore one almost everywhere. At a limit point
with $c=\infty$ every fixed coordinate would be zero, because
before passage to the limit every nonzero finite-place coordinate
has absolute value at least the last coordinate; this excludes
$c=\infty$ almost everywhere. On $0<c<\infty$ the condition that
values be integer multiples of $c$ is closed locally.

Each fixed multiplicative identity holds for the representatives on
a large set, so the absolute value of its additive valuation defect
has integral zero, and so does the absolute value of the valuation
of any constant. For two elements with nonzero sum, the ordinary
triangle inequality at infinity bounds the integral of the positive
part of the defect $\min(v(f),v(g))-v(f+g)$ by
$\limU(\log 2)/R_i=0$. By countability all these relations
hold at once. Restoring the marked atom gives the product formula. The
same computation applies if $p_i$ is chosen separately for each
point in a level (Subsection~\ref{app:partition}).
\end{proof}

The lemma applies to finitely many fields inside a common finitely
generated subfield of $\KK$, a \emph{joint field}. In a \emph{joint
realization} we use the measure of the joint field and restrict the
valuations, retaining $c$ even if the restricted value group becomes
smaller; formula \eqref{eq:test} for the restricted data depends
only on the original tuples. In particular, a map of index sets
pushing one ultrafilter to another and preserving the scales
preserves all these integrals for the pulled-back tuples.

\subsection{The determinant of the differential metric}\label{app:det}

We metrize the differentials of $\mathcal{F}$, bound the resulting
degree by heights (Lemma~\ref{lem:beta}), and show that degrees of
subspaces do not depend on the joint field (Lemma~\ref{lem:degree}).

Let $\Omega_{\mathcal{F}}=\Omega^1_{\mathcal{F}/\Q}$,
$T_{\mathcal{F}}=\Omega_{\mathcal{F}}^\vee$ and
$N=\trdeg_\Q\mathcal{F}$. At a place $(v,c)$ write
$|x|=\exp(-v(x))$ and work over the completion $\mathcal{F}_v$.
Give the differential space the largest ultrametric seminorm
satisfying
\begin{equation}\label{eq:dn}
     \|\logd f\|\le e^{\lambda(f)},\qquad
     \lambda(f)=\min(c,|v(f)|),\qquad \logd f=\dd f/f ,
\end{equation}
where $|v(f)|$ is the real absolute value.
Explicitly, the seminorm of a vector is the infimum of
$\max_f |b_f|e^{\lambda(f)}$ over its finite expressions
$\sum b_f\logd f$; for a finite
spanning list $J\subset \mathcal{F}^\times$, the seminorm
$\|\cdot\|_J$ is the same infimum over expressions supported on
$J$. We use determinant norms on top exterior powers, subspace
norms by restriction, and quotient norms by infima. Fix
$0\ne\omega\in\det\Omega_{\mathcal{F}}$ and write
$\bigwedge_{f\in I'}\logd f=m_{I'}\omega$ for $N$-element
sublists. The finite-list log determinant norm of $\omega$ is
\begin{equation}\label{eq:min}
      L_J(v,c)=\min_{I'\subset J,\ m_{I'}\ne0}
        \left(v(m_{I'})+\sum_{f\in I'}\lambda(f)\right).
\end{equation}
It is the logarithm of the quotient norm on generators because, in
the weighted sup norm on a basis attaining the minimum, every other
generator satisfies its assigned bound, by the one-column
replacement formula for determinants. The same calculation, with
projected generators, applies to any quotient space. These minima
are tests in Lemma~\ref{lem:limit}: they depend only on finitely
many elements $f$ and nonzero minors $m_{I'}$, they are positively
homogeneous in $(v,c)$, $\min(c,|v(f)|)$ extends continuously
across $c=\infty$ for bounded $v(f)$, and they are bounded in absolute
value by a constant times the sum of the absolute values of their
valuation coordinates. On the right side of
\eqref{eq:test} they are numerical expressions; no ultrametric
norm is imposed on the real fiber.

Over a complete
ultrametric field and for any $\delta>0$, a basis
respecting a given subspace can be chosen whose weighted sup norm
approximates the given norm within a factor $1+\delta$. We induct
on dimension along a flag through that subspace, lifting a basis
vector of each one-dimensional quotient within a factor $1+\delta'$
of its quotient norm, which is possible because finite-dimensional
subspaces are closed. Projecting a linear combination to the last
quotient controls its last term, and subtracting that term and
repeating bounds the others, with loss at most $(1+\delta')^N$, and
$\delta'$ is taken small enough.

For a weighted sup basis, determinants multiply in an adapted exact
sequence and dual determinant norms are reciprocal; letting
$\delta$ tend to zero gives the same statements in general. Give a
scalar extension the infimum, over decompositions into scalar
multiples of original vectors, of the maximum of their norms. The
same argument shows that this normed scalar extension respects
subspaces, quotients and duals, because an almost orthogonal
original basis retains its two comparison bounds after
extension, by the coordinate functionals. In these bases, tensor norms on finite-dimensional
spaces are given by the products of the weights in the limit, so
the ultrametric injective and projective tensor norms agree.

\begin{lemma}\label{lem:beta}
The norms \eqref{eq:dn} have zero kernel almost everywhere, including
after completion, and define Hermitian adelic vector bundles in the
sense of \cite{CM}. The number
\[
    \beta(\mathcal{F})=\int\log\|\omega\|\,\dd\mu
\]
is independent of the choice of $\omega$ and of the realization of
the limiting data in a joint field. If $Y$ is a smooth projective
model of $\mathcal{F}$, $B$ is as in Proposition~\ref{prop:C}, and
$y_i$ are the corresponding representatives, then
\begin{equation}\label{eq:beta}
  0\le\beta(\mathcal{F})\le \limU \Psi_{Y,B}(y_i)/R_i .
\end{equation}
Set $\beta(\Q)=0$.
\end{lemma}

\begin{proof}
We first show that $\int L_J\ge0$ for every finite spanning list,
then pass to the full norm and check the adelic hypotheses, and
finally prove the upper bound.
Resolve the zeros and poles of the functions of the list, together
with the divisor of $\omega$, to obtain a smooth projective model $Y'$ with reduced simple normal crossings
boundary $B'$, and apply \eqref{eq:test} to \eqref{eq:min}. On a
large set the rational functions involved are defined and nonzero
at the lifted point $y'_i$. Let $l_{iw}$ be the log norm of
$\omega(y'_i)$ in $K_{Y'}+B'$, with model metrics at good primes,
so that $\log\|m_{I'}\omega\|_w=-a_{iw}(m_{I'})+l_{iw}$. Each wedge
on the list is a regular logarithmic top form, so at every good
prime its order of integrality gives $a_{iw}(m_{I'})\ge l_{iw}$. At
the finitely many other places the same bound holds up to fixed
additive constants, by compactness.

If the reduction meets $B'$ at a good prime $p$, the lower bound
for the expression inside the minimum improves to $l_{ip}+\log p$.
If some selected $f$ has nonzero order, this follows from the
weight. Otherwise let $t_1,\ldots,t_r$ be parameters of the
boundary branches at the reduction; we may separate the branches
by an unramified extension. Locally $f=u_f\prod t_j^{e_{fj}}$ with
$u_f$ a unit. The exponent matrix annihilates the nonzero column
$(\ord_p t_j(y'_i))_j$ over the integers, so every maximal
$r$-column minor vanishes identically over $\Z$, even if the column
of orders reduces to zero modulo $p$. In the frame of logarithmic
differentials, the coefficients of $\dd u_f/u_f$ in those $r$
normal directions vanish at the reduction. Hence the first $r$
columns of the coefficient matrix of the wedge in a logarithmic
frame reduce to the exponent matrix, whose rank is strictly less
than $r$, so the determinant reduces to zero and the wedge is
divisible by $p$. The argument takes place in the log canonical
line, whose frame already includes the boundary poles. All the
model assertions used here hold after discarding finitely many
primes, since the list and the resolution are fixed.

The sum of the $l_{iw}$ is $-h_{K_{Y'}+B'}(y'_i)+O(1)$. Summing over
the places and dividing by $R_i$ gives
\[
     \int L_J\ge \limU\Psi_{Y',B'}(y'_i)/R_i\ge0 .
\]
The second inequality follows from \eqref{eq:V} for each fixed
$\eta>0$, letting $\eta$ decrease to zero, since the height on this
fixed model is $O_J(R_i)$ and its fixed exceptional loci are
avoided on large sets.

Take an increasing exhaustion
$J_l$ of $\mathcal{F}^\times$, starting with a basis. The nonnegative drops
$L_{J_1}-L_{J_l}$ increase and their integrals are bounded by
$\int L_{J_1}$, so their limit $D_v$ is integrable and finite
almost everywhere. For any nonzero vector $x$ in the completed
space we have
\[
    0\le \log\frac{\|x\|_{J_1}}{\|x\|_{J_l}}
      \le L_{J_1}-L_{J_l}\le D_v ,
\]
because the determinant drop splits into the drop on the line
through $x$ and the drop on its quotient, both nonnegative. The
same estimate from $J_l$ onward gives uniform multiplicative
convergence at each such place, also on any scalar extension.
Every finite expression in the definition of the full norm occurs
in some list, so the decreasing limit of the list norms is that
infimum. At each place with $D_v<\infty$ the full norm is therefore
bounded below by $e^{-D_v}\|\cdot\|_{J_1}$ on the whole completed
vector space, and the estimate proves nondegeneracy and identifies
the limiting determinant with that of the full norm. In
particular $\beta(\mathcal{F})=\lim_l\int L_{J_l}\ge0$.

Next we check the adelic hypotheses of \cite{CM}. In a fixed
basis, the first weighted norm and its dual are comparable to sup
norms with integrable logarithmic error, by the finitely many
change-of-basis entries, their inverses when nonzero, and the
weights; passing to the full norm adds an error bounded by $D_v$.
Measurability on vectors follows from the finite-list formulas and
passage to the limit, and on dual vectors also from a supremum over
the countable dense subspace of vectors defined over
$\mathcal{F}$.
This gives domination and measurability for both norms, which with
the product formula are the requisite adelic hypotheses. Changing
$\omega$ adds a valuation term of integral zero. Joint realizations
agree by \eqref{eq:test} at every finite stage, hence in the limit.

For the upper bound in \eqref{eq:beta}, choose a finite cover with
frames for $K_Y+B$ of the form
\[
       \Theta=\logd t_1\wedge\cdots\wedge\logd t_r
                \wedge\dd g_{r+1}\wedge\cdots\wedge\dd g_N,
\]
with regular functions, the $t_j$ cutting out the boundary
components in the chart. Such frames exist by the simple normal
crossings condition, after completing the conormal differentials at
each point and shrinking. Write $\omega=h\Theta$ locally. At good
primes use a chart containing the reduction, so that
$\log\|\omega(y_i)\|_{K_Y+B}=-a_{ip}(h)$. Using $\dd g$ instead of
$\logd g$ in a frame does not increase the bound, since
$\min(c_p,|a_{ip}(g)|)-a_{ip}(g)\le0$ for integral $g$.

For a fixed integer $M\ge1$, include in a finite list all chart
functions used in the frames and $t_j^{m'}/t_k^{m''}$ for distinct
$j,k$ and $1\le m',m''\le M$. For each fixed $M$, all choices below
belong to this list before the ultralimit is taken. At a good prime $p>M$
let $m_j=\ord_p t_j(y_i)$. If $0<\max m_j\le M$, retain one
positive-order column $k$ and replace each other positive-order
logarithmic column $j$ by
\[
       \logd(t_j^{m_k}/t_k^{m_j})
             =m_k\logd t_j-m_j\logd t_k .
\]
These replacements have zero weight and the determinant multiplier
is a power of $m_k$, a $p$-unit, so only the retained column
contributes $\log p$. If $b$ columns are replaced, the wedge of
the selected logarithmic columns, including $\logd g_l$ in the ordinary directions, is
\[
          \pm\frac{m_k^b}{h\prod_{l>r}g_l}\,\omega .
\]
At this prime the numerical expression of \eqref{eq:min} for that
wedge is consequently
\[
 -a_{ip}(h)+\log p+
 \sum_{l>r}\big(\min(c_p,|a_{ip}(g_l)|)-a_{ip}(g_l)\big)
                      \le -a_{ip}(h)+\log p .
\]
If there is no contact, all logarithmic columns contribute zero.
When $\max m_j>M$, the original columns suffice, with extra error
at most $(N/M)\sum_j m_j\log p$. The minimum in \eqref{eq:min} is
thus at most the log norm of $\omega$ in $K_Y+B$ plus the truncated
term and this error. At the remaining places the logarithmic
weights and the ordinary functions are bounded on compact subsets
of the original charts covering all local points, giving a total
error $O_M(1)$.

Over all the original good primes, the untruncated sum of the
contact orders weighted by $\log p$ is $O(R_i)$ independently of
$M$, because the ordinary height of the effective divisor $B$ is
$O(R_i)$ and its local functions are bounded below at the finitely
many other places. Summing and passing to the ultralimit gives
$\beta(\mathcal{F})\le\limU\Psi_{Y,B}(y_i)/R_i+O(1/M)$, and we let
$M$ tend to infinity.
\end{proof}

For an adelic vector bundle $E$ write $\dgr E=-\int\log\|x\|$ for
$0\ne x\in\det E$, with degree zero in rank zero. In particular
$\dgr T_{\mathcal{F}}=\beta(\mathcal{F})$. Degrees are additive in exact
sequences with induced norms. An isomorphism of vector spaces that
is contractive at almost every place gives
$\dgr(\mathrm{source})\le \dgr(\mathrm{target})$. More generally,
if the local bound on an injection of rank $r$ is $e^{b_v}$, the
source degree is at most the degree of the image plus $r\int b_v$.

\begin{lemma}\label{lem:degree}
For a finitely generated $\mathcal{F}\subset \mathcal{G}\subset\KK$,
in any joint realization a fixed $\mathcal{G}$-subspace
of $T_{\mathcal{F}}\otimes_{\mathcal{F}} \mathcal{G}$ keeps its
degree when the joint field is enlarged, and when the
representatives are pulled back along an index map preserving the
ultrafilter and the scales.
\end{lemma}

\begin{proof}
We compute the degree by projecting the generators $\logd f$ onto the
dual of the subspace, in the basis dual to a chosen
$\mathcal{G}$-basis $D_1,\ldots,D_b$, each
$D_i:\mathcal{F}\to \mathcal{G}$ a derivation. At finite stages
the projected minors in \eqref{eq:min} lie in $\mathcal{G}$: they
are $\det(D_i(f_j)/f_j)_{i,j=1}^b$ with $f_j$ in the list, with no
differentiation of the point representatives. Taking the two successive infima
together shows that the finite-list quotient norm is exactly the
norm with the projected generators and the original weights. Since
determinants multiply in exact sequences, the determinant drop on
this quotient between any two stages lies between zero and the
total drop on the original cotangent space, which gives an
integrable majorant for the error in passing to the full list. If
a valuation restricts to zero on $\mathcal{F}$, the projected minors
in $\mathcal{G}$ can still have nonzero valuations, so they must be
retained as arguments of the test in the joint field. All integrals
therefore agree, by Lemma~\ref{lem:limit} and passage to the limit.
The argument applies equally to a subspace of a subspace with its
induced metric.
\end{proof}
\subsection{Towers of fields and the local norms}\label{app:towers}

We compare the differential metrics of a field and a subfield, which gives the local basis \eqref{eq:local} and the relative degrees used in Sections~\ref{app:positive}--\ref{app:refine}.

\begin{lemma}\label{lem:iso}
For finitely generated fields $\Q\subset \mathcal{R}\subset \mathcal{F}\subset\KK$, the map $\Omega_{\mathcal{R}}\otimes_{\mathcal{R}}\mathcal{F}\to\Omega_{\mathcal{F}}$ is an isometry almost everywhere, and the dual restriction map $T_{\mathcal{F}}\to T_{\mathcal{R}}\otimes_{\mathcal{R}}\mathcal{F}$ is a metric quotient. In particular
\begin{equation}\label{eq:relative}
         \dgr\Der_{\mathcal{R}}(\mathcal{F},\mathcal{F})=\beta(\mathcal{F})-\beta(\mathcal{R}).
\end{equation}
\end{lemma}

\begin{proof}
Fix a joint realization. By Lemma~\ref{lem:beta} and the restricted tests of Lemma~\ref{lem:limit}, both metrics are nondegenerate on the completed spaces outside a null set, and the map is contractive by \eqref{eq:dn}. We prove the opposite inequality, first for $c=0$ and then for $c>0$.

If $c=0$, the bound is $\|\dd f\|\le |f|$, so the norm is the K\"ahler seminorm. For algebraic extensions we use Temkin's isometry theorem \cite[Theorems~5.5.15 and~5.6.4(i)]{Temkin} with absolute base $\Q$ carrying the trivial valuation. The base valued field is almost tame in the sense of that theorem, even when trivially valued: the extensions are separable in characteristic zero, and the residue field contains $\Q$ because every nonzero rational has absolute value one. The theorem applies to the K\"ahler seminorm before completion, defined by finite expressions $\sum b_i\dd f_i$ of cost $\max_i |b_i||f_i|$, and gives the same assertion with completed scalars. On vectors defined before completion the two norms agree, because for a fixed finite spanning list the minimizing basis of \eqref{eq:min} is defined over the uncompleted field and works over the completion; we take the infimum over the lists and use continuity. This also justifies passage to the completion in the transcendental case.

For a transcendental adjunction $\mathcal{R}(t)$, work before completion with an expression $\sum_i b_i\dd f_i$, with $f_i\in \mathcal{R}(t)^\times$, of a vector of the scalar-extended base. Choose a finite splitting extension $\mathcal{R}_1/\mathcal{R}$ for the numerators and denominators of the $f_i$, and extend the valuation from $\mathcal{R}(t)$ to $\mathcal{R}_1(t)$. By the algebraic case $\Omega_{\mathcal{R}_1}$ is isometric to $\Omega_{\mathcal{R}}\otimes_{\mathcal{R}} \mathcal{R}_1$, so $\|\dd b\|\le|b|$ in that space for every $b\in \mathcal{R}_1$. Extend the base derivation into the scalar-extended base differential space, using the algebraic case for the coefficients, by $D(t)=0$ if the $f_i$ have no finite roots or poles, and otherwise by $D(t)=\dd\gamma$, where $\gamma$ is the finite root or pole minimizing $|t-\gamma|$. For each finite root or pole $\xi$,
\[
  \|D(t-\xi)\|\le |\gamma-\xi|
         \le\max(|t-\gamma|,|t-\xi|)=|t-\xi|.
\]
By the product and quotient rules, $\|D f_i\|\le |f_i|$. The linear map on differentials induced by $D$ is the identity on the scalar-extended base, so the norm of our vector there is at most $\max_i|b_i||f_i|$. Although $D$ may depend on the expression, taking the infimum proves the reverse inequality. Coefficients in the completion are allowed by density. In general, adjoin a transcendence basis one element at a time and then use the algebraic case.

Let $c>0$. If the valuation is trivial, every nonzero vector has norm one. Otherwise write $v(\mathcal{F}^\times)=g\Z$ with $g=kc$ for an integer $k\ge1$. Choose $\pi$ of value $g$ and lifts $u_1,\ldots,u_l$ of a transcendence basis over $\Q$ of the residue field $\kappa$; the basis is finite, since lifts of algebraically independent elements are independent. The completion is $\kappa((\pi))$ with a coefficient field containing the chosen lifts, because the rational field in the lifts reduces isomorphically onto its image and Hensel's lemma, applied to a primitive element of each finite extension, lifts the separable algebraic residue extension. Uniqueness with prescribed residue makes the Hensel lifts compatible, and successive subtraction gives the Laurent series.

We claim that the completed cotangent space $\Omega_{\mathcal{F}}\otimes_{\mathcal{F}}\mathcal{F}_v$ has orthogonal basis
\begin{equation}\label{eq:local}
  \logd\pi,\ \dd u_1,\ldots,\dd u_l
               \qquad\text{with norms}\qquad e^c,1,\ldots,1 .
\end{equation}
The bound $\|\dd f\|\le e^c|f|$ extends the derivation on $\mathcal{F}$ uniquely by continuity to $\mathcal{F}_v$, with values in that space. For $f=\sum_{i\ge i_0} a_i\pi^i$ its value is
\[
 \dd f=\sum_{i\ge i_0}\pi^i
          \left(\sum_j(\partial_{u_j}a_i)\dd u_j+
                        i a_i\logd\pi\right).
\]
The coefficient formula uses only separability over the rational field in the $u_j$; the series converges because nonzero coefficients and nonzero integers have absolute value one. Since abstract derivations of the completed field need not be continuous, we work with continuous differentials in the finite-dimensional space $\Omega_{\mathcal{F}}\otimes_{\mathcal{F}}\mathcal{F}_v$. The span of the $\dd u_j$ and $\logd\pi$ is closed and contains every $\dd f$. Conversely, expansion shows that the coefficient derivations $\partial_{u_j}$ are bounded by one on all $\logd f$, and that $\pi\partial_\pi$ is bounded by one on $\logd f$ and by $e^{-g}$ when $v(f)=0$. Their operator norms are thus at most $1$ and $e^{-c}$ respectively, and they read off the coordinates in \eqref{eq:local}, which gives the lower bounds. Nondegeneracy in Lemma~\ref{lem:beta} ensures that no directions are lost upon completion.

If $v|_{\mathcal{R}}$ is nontrivial, include lifts of a transcendence basis of its residue field among those for $\mathcal{F}$. A uniformizer of $\mathcal{R}$ is $b\pi^q$ with $b$ a unit and $q>0$, with logarithmic differential $q\logd\pi+\logd b$. The ramification index $q$ is an integer, so $|q|=1$ and $q\logd\pi$ has norm $e^c$, while $\|\logd b\|\le1<e^c$. In any linear combination with a nonzero coefficient of $\logd\pi$, the perturbation by $\logd b$ is therefore strictly smaller than the old maximum, so replacing $\logd\pi$ by $q\logd\pi+\logd b$ preserves the weighted sup norm. If $v|_{\mathcal{R}}$ is trivial, include a transcendence basis of $\mathcal{R}$ among the residue lifts, since reduction is injective on $\mathcal{R}$. This proves the isometry. Duality, exactness of restriction of derivations in characteristic zero and Lemma~\ref{lem:degree} give the remaining statements.
\end{proof}

\subsection{Positivity for all tangent quotients}\label{app:positive}

We prove that every quotient of $T_{\mathcal{F}}$ has nonnegative degree, as needed in Lemma~\ref{lem:many} and Proposition~\ref{prop:exponent}, by bounding brackets and iterated derivatives.

For a nonzero space $E$, its slope is $\dgr E/\dim E$. Write $\umax(E)$ for the supremum of the slopes of nonzero subspaces and $\umin(E)$ for the infimum over nonzero quotients. We need only
\begin{equation}\label{eq:tensor}
       \umin(E^{\otimes j})\ge j\,\umin(E),\qquad
       \umax((E^\vee)^{\otimes j})\le -j\,\umin(E)
                          \qquad (j\ge1).
\end{equation}
The first inequality is immediate for $j=1$. For $j\ge2$ we apply \cite[Corollary~5.6.2, (5.21)]{CM} to the full tensor product as its own quotient, appending a trivial line of degree zero if necessary. Its hypotheses hold. The underlying field is countable, of characteristic zero and dense in each of its completions, and the measure satisfies the product formula. All norms and dual norms are measurable and dominated, as shown above, and these properties pass to fixed subspaces and quotients by adapted bases and the product formula. At an ultrametric place, almost orthogonal bases show that the norm on the tensor power agrees with the one above. The estimate gives the lower bound
\[
  j\,\umin(E)-\tfrac32 j\,\mu(\Omega_\infty)\log(\dim E),
\]
where $\mu(\Omega_\infty)$ is the measure of the archimedean places. This term vanishes, because every place is ultrametric, including any atom from a moving prime and any limit contribution from the ordinary absolute value, which is ultrametric by Lemma~\ref{lem:limit}. Duality, or formula (5.23) of the same reference, gives the second inequality. No tensor estimate at positive archimedean measure is required, and we use no assertion about slopes on a field of uncountable transcendence degree.

\begin{lemma}\label{lem:jet}
For any $\mathcal{F}$-subspace $P\subset T_{\mathcal{F}}$, the map $P\otimes P\to T_{\mathcal{F}}/P$ induced by the Lie bracket is contractive. Let $g_a$ be $\nu$ monomials of degree at most $m$ in elements $z_l$ of $\mathcal{F}$ and give $\mathcal{F}^\nu$ the sup norm. Let $\mathcal{N}_j$ be the space of vectors $b=(b_a)$ annihilating the rows $(D_1\cdots D_i g_a)_a$ for all $i<j$ and $D_1,\ldots,D_i\in P$, including the empty word. Then $\mathcal{N}_0=\mathcal{F}^\nu$ and the injection
\begin{equation}\label{eq:jet}
 \mathcal{N}_j/\mathcal{N}_{j+1}\longrightarrow (P^\vee)^{\otimes j},\qquad
 b\longmapsto\left((D_1,\ldots,D_j)\mapsto
                  \sum_a b_a D_1\cdots D_j g_a\right)
\end{equation}
has local operator norm at most $M_v^m$, where $M_v=\max(1,\max_l |z_l|)$; for $j=0$ the target is the scalars. If $P$ is closed under brackets, the image consists of symmetric tensors.
\end{lemma}

\begin{proof}
We check that the maps are well defined and then bound them, keeping the $b_a$ outside the derivatives throughout. The bracket is bilinear modulo $P$. In a word of length $j$, a derivative falling on a scalar multiplying one of the $D_i$ leaves a shorter word acting on the monomial, and all such terms vanish on $\mathcal{N}_j$; this proves multilinearity. The kernel on $\mathcal{N}_j$ is $\mathcal{N}_{j+1}$. If $P$ is closed under brackets, interchanging adjacent derivations introduces a bracket in a shorter word, which proves symmetry.

When $c=0$ or the valuation is trivial, \eqref{eq:dn} gives $|Df|\le\|D\||f|$. Applied twice, it gives $|[D,E]f|\le\|D\|\|E\||f|$ for all $f\in \mathcal{F}$, which bounds the bracket by the definition of the dual norm. Iterated, together with the ultrametric inequality, it bounds a jet contracted with $b\in \mathcal{N}_j$ by $M_v^m\max_a |b_a|\prod_{i=1}^j\|D_i\|$. Both maps are multilinear, so these bounds extend by density and then to the quotient by taking the infimum, and almost orthogonal bases identify them with the tensor bounds.

When $c>0$ and the valuation is nontrivial, we avoid a loss depending exponentially on $j$ by passing locally from $\kappa((\pi))$ to $\kappa((\varsigma))$ with $\varsigma^k=\pi$, so that $v(\varsigma)=c$. This finite valued extension at a single place is the scalar extension of \eqref{eq:local}, and the vectors $\dd\varsigma=(\varsigma/k)\logd\pi,\dd u_1,\ldots,\dd u_l$ are orthonormal. Every $\mathcal{F}$-derivation in question extends continuously to the completion by the bound $|Df|\le e^c\|D\||f|$, and thence to the finite separable field by the product rule and $D(\varsigma)=(\varsigma/k)D(\pi)/\pi$. Hence commutators of extended $\mathcal{F}$-derivations extend the original commutators, first by density and then by separability. The extended tangent space has the dual basis $\partial_\varsigma$ and the coefficient derivations. Its unit ball consists exactly of the derivations preserving $\kappa[[\varsigma]]$, by termwise differentiation in one direction and by testing on $\varsigma$ and the $u_j$ in the other, and commutators preserve the valuation ring. This proves the bracket bound on unit vectors over this extension, because the extra terms from scalar multiplication lie in the extended $P$: for scalars $\lambda,\lambda'$ in the extension,
\[
    [\lambda D,\lambda' E]=\lambda\lambda'[D,E]+\lambda D(\lambda')E-\lambda' E(\lambda)D,
\]
so modulo that subspace the bracket is the scalar extension of the original map.

For the jets choose $w$ among $1,z_l$ with $|w|=M_v$, so that all $w^{-m}g_a$ are integral. The equations for shorter words still hold for words in the extended $P$, by expanding the derivations in a fixed $\mathcal{F}$-basis of $P$ and using the product rule, and the same expansion shows that the words of length $j$ compute the scalar extension of \eqref{eq:jet}. Replacing $g_a$ by $w^{-m}g_a$ multiplies this map on $\mathcal{N}_j$ by $w^{-m}$, since all other terms involve shorter words. Iterated unit derivations preserve integrality, giving the bound $M_v^m\max_a |b_a|$, and the infimum over representatives gives the quotient bound. Over this discretely valued extension, subspaces of a space with the sup norm have orthonormal bases by pivot elimination. Testing such bases gives both tensor bounds, which descend by isometric scalar extension.
\end{proof}

\begin{lemma}\label{lem:slope}
Every quotient of $T_{\mathcal{F}}$ has nonnegative degree. The same holds after normed scalar extension from $\mathcal{F}$ to a finitely generated joint field $\mathcal{G}\subset\KK$.
\end{lemma}

\begin{proof}
Suppose that a quotient has negative degree. We construct a subspace of positive minimal slope with quotient of negative degree, show by counting jets that it consists of all derivations over its field of constants, and contradict Lemma~\ref{lem:iso}.

The degrees of subspaces of $T_{\mathcal{F}}$ are bounded above. In a fixed basis with the sup norm, a nonzero determinant coordinate and the product formula bound every such degree by zero, and the comparison with the actual norm loses at most the ambient dimension times an integrable logarithmic error. For any two subspaces $E,E'$,
\[
   \dgr(E\cap E')+\dgr(E+E')\ge \dgr E+\dgr E' ,
\]
because $E/(E\cap E')\to (E+E')/E'$ is a bijective contraction.

Let $b$ be the supremum of the degrees of subspaces, including zero, and let $p$ be the least dimension for which the degrees of $p$-dimensional subspaces have supremum $b$. The kernel of the quotient of negative degree has degree greater than $\beta(\mathcal{F})\ge0$, so $0<p<\dim T_{\mathcal{F}}$. All subspaces of smaller dimension have degree at most $b-\delta$ for some $\delta>0$. Two distinct $p$-dimensional subspaces of degree greater than $b-\delta/3$ would violate the preceding inequality, so the unique such subspace $P$ attains $b$. It has $\zeta=\umin(P)\ge\delta/p>0$. Taking preimages in $T_{\mathcal{F}}$ gives $\umax(T_{\mathcal{F}}/P)\le0$, and $\dgr(T_{\mathcal{F}}/P)=\beta(\mathcal{F})-b<0$.

The bracket of Lemma~\ref{lem:jet} vanishes: otherwise a quotient of $P^{\otimes2}$, of positive slope by \eqref{eq:tensor}, would map bijectively and contractively onto a subspace of $T_{\mathcal{F}}/P$ of nonpositive slope. Thus $P$ is closed under brackets. Let $\mathcal{R}$ be its field of common constants and $r=\trdeg_{\mathcal{R}}\mathcal{F}$; then $p\le r$, since $P\subset\Der_{\mathcal{R}}(\mathcal{F},\mathcal{F})$. For each degree $m$, take all $\nu=\binom{m+r}{r}$ monomials of degree at most $m$ in a transcendence basis of $\mathcal{F}/\mathcal{R}$.

We claim that the rows of words of all lengths in Lemma~\ref{lem:jet} span $\mathcal{F}^\nu$. Their span is stable under $P$, by differentiating linear combinations. The derivative of each row of the reduced echelon basis lies in the span and vanishes in all pivot positions, hence is zero, so this basis has entries in $\mathcal{R}$. A proper span would therefore have a nonzero null vector over $\mathcal{R}$, which, tested on the empty word, contradicts the independence of the monomials. In particular $\mathcal{N}_j=0$ eventually for each fixed $m$.

Set $r_j=\dim \mathcal{N}_j/\mathcal{N}_{j+1}$ and $M=\int\log M_v<\infty$. The determinant bound on \eqref{eq:jet} and the second half of \eqref{eq:tensor} give
\[
 \sum_j r_j=\nu,\qquad
 0=\sum_j\dgr(\mathcal{N}_j/\mathcal{N}_{j+1})
     \le mM\nu-\zeta\sum_j j r_j,
\]
since the first space of the filtration has the sup norm and degree zero. At least $\nu/2$ dimensions therefore occur at $j\le(1+2M/\zeta)m$. By symmetry $r_j\le\binom{p+j-1}{p-1}$, and summing over this range yields $\nu=O(m^p)$ with constants independent of $m$, so $r\le p$. Hence $P=\Der_{\mathcal{R}}(\mathcal{F},\mathcal{F})$.

Every intermediate field $\mathcal{R}$ of a finitely generated extension $\mathcal{F}/\Q$ is finitely generated. To see this, extend a transcendence basis $z$ of $\mathcal{R}/\Q$ by $y$ to one for $\mathcal{F}$. The elements of $y$ remain algebraically independent over $\mathcal{R}$, so $[\mathcal{R}:\Q(z)]=[\mathcal{R}(y):\Q(z,y)]$ is bounded by the finite degree of $\mathcal{F}/\Q(z,y)$. This also gives finiteness of the relative algebraic closure of any such base. Lemma~\ref{lem:iso}, applied to the field of constants, gives $\dgr(T_{\mathcal{F}}/P)=\beta(\mathcal{R})\ge0$, a contradiction. Finally $T_{\mathcal{G}}\to T_{\mathcal{F}}\otimes_{\mathcal{F}} \mathcal{G}$ is a metric quotient by the same lemma, so every quotient of the target is a metric quotient of $T_{\mathcal{G}}$, which proves the extended assertion.
\end{proof}

\subsection{Parameters constant on a partition}\label{app:partition}

We state Proposition~\ref{prop:exponent} and begin its proof, completed in Section~\ref{app:refine}, by partitioning the points into classes and bounding degrees uniformly over the field of parameters constant on the classes.

Let $X_i$ be finite nonempty sets of distinct rational tuples of fixed length with every coordinate of height at most $C R_i$, where $R_i\to\infty$, and suppose that
\begin{equation}\label{eq:size}
                \log\#X_i=(\sigma+o(1))R_i,\qquad \sigma>0.
\end{equation}
Take as index set $\mathcal{A}$ the disjoint union of the $X_i$, writing an index as $(i,x)$ with scale $R_i$. A subset $D$ is \emph{small} if
\[
       \limsup_{i\to\infty} \frac{\log\#(D\cap X_i)}{R_i}< \sigma
                       \qquad(\log0=-\infty).
\]
The exponent of a finite union is the maximum of the exponents, so the small sets form a proper ideal and their complements a proper filter. Extend this filter to an ultrafilter $\UF$ and keep it for every refinement below. In particular no large set is small. The tuple of coordinate functions in $\KK$ is again denoted $x$, and $\mathcal{F}_0=\Q(x)$.

\begin{proposition}\label{prop:exponent}
For the tuples and ultrafilter of \eqref{eq:size}, $\sigma\le\beta(\mathcal{F}_0)$.
\end{proposition}

Let $\cP$ partition each $X_i$ into at most $\exp((b+o(1))R_i)$ classes at level $i$, where $b<\sigma$. Write $L_{\cP}\subset\KK$ for the subfield of elements admitting representatives of height $O(R_i)$ constant on each class. It contains the constants and every parameter depending only on $i$ with height $O(R_i)$, and a refinement enlarges it. We record three facts.

First, $L_{\cP}$ is relatively algebraically closed in $\KK$. Given an element algebraic over $L_{\cP}$, fix an equation for it whose leading coefficient is nonzero on a large set, with representatives of the coefficients constant on each class and the finitely many required identities holding on a common large set. There, on each class, the representative of the element lies among a bounded number of rational roots. Order these roots. Since an ultrafilter selects one index in a finite list, the selected roots are class-constant. Setting the value to zero on classes where the selected root is missing or exceeds the original height bound gives a tuple that still represents the element.

Second, the integer $N=\trdeg_{L_{\cP}}L_{\cP}(x)$ is positive. Otherwise each coordinate would satisfy such an equation, and only boundedly many tuples per class could lie in the large set where all equations specialize correctly; by distinctness that set would be small.

Third, there is a finitely generated $\mathcal{R}\subset L_{\cP}$, containing any given finite list of parameters in $L_{\cP}$, such that, putting $\mathcal{F}=\mathcal{R}(x)$,
\[
         \trdeg_{\mathcal{R}}\mathcal{F}=N,\qquad \mathcal{F}/\mathcal{R}\ \text{is regular}.
\]
To see this, choose a basis of $N$ coordinates independent over $L_{\cP}$ and include the finitely many coefficients of algebraic relations of the remaining coordinates over that basis, after clearing denominators. Enlarge the resulting base by its relative algebraic closure in $\mathcal{F}$, which is finite over it as in the proof of Lemma~\ref{lem:slope}, lies in $L_{\cP}$ because $L_{\cP}$ is relatively algebraically closed in $\KK$, and leaves $\mathcal{F}$ unchanged. Characteristic zero gives regularity.

The field $L_{\cP}$ may be uncountable; we use it only for algebraic independence and for choosing finite tuples, and calculate all degrees below over finitely generated fields with the induced data. Choose a class-constant representative for every element of $\mathcal{R}$, one at a time. An algebraic identity among them need only hold on a large union of classes, since both sides are class-constant and agree in $\KK$. Fix $\mathcal{R},\mathcal{F}$ as above and put
\[
       U=\Der_{\mathcal{R}}(\mathcal{F},\mathcal{F}),\qquad u=\dgr U=\beta(\mathcal{F})-\beta(\mathcal{R}).
\]
The next two lemmas bound the degree of every subspace chosen from auxiliary data, including data from a later partition.

\begin{lemma}\label{lem:copies}
For every integer $m\ge1$ there is an ultrafilter on the tuples $(i,x_1,\ldots,x_m)$ with $x_1,\ldots,x_m$ in one class of $\cP$, pushing forward to $\UF$ under each coordinate projection. With scales $R_i$ on these indices, the $m$ copies of $\mathcal{F}$ agree on $\mathcal{R}$, and their composite $G=\mathcal{R}(x_1,\ldots,x_m)$ has transcendence degree $mN$ over $\mathcal{R}$.
\end{lemma}

\begin{proof}
We prove an injectivity, deduce a rank statement, and build the ultrafilter by a finite intersection property. First, the natural map
\[
              \mathcal{F}\otimes_{\mathcal{R}} L_{\cP}\longrightarrow L_{\cP}(x)
\]
is injective. By regularity $\mathcal{R}[x]$ is geometrically integral, so its scalar extension is a finitely generated domain of dimension $N$ over $L_{\cP}$, and a nonzero prime kernel would lower the dimension of its image, contradicting the definition of $N$. Localizing gives the assertion.

Choose from the monomials of any fixed bounded degree in $x$ an $\mathcal{R}$-basis $f_1,\ldots,f_\ell$ of their span in $\mathcal{F}$. For a large set $D\subset \mathcal{A}$ and a class $C'$ of the partition, form the matrix with rows
\[
            (f_1(y),\ldots,f_\ell(y)),\qquad (i,y)\in D,\quad y\in C'.
\]
We claim that the union of the classes where it has column rank $\ell$ is large. Otherwise the classes of smaller column rank form a large union, and on each of them we select a nonzero null vector: take a single nonzero minor of maximal rank and a free column, with that free coordinate equal to one and the other free coordinates zero, or a coordinate vector at rank zero. By determinant bounds on rational entries, the entries have height $O_\ell(R_i)$, with constants depending also on the fixed monomials, and we use zero off these classes. As there are finitely many positions for the coordinate one, the entries give a nonzero vector over $L_{\cP}$, which on intersecting with $D$ gives a relation among the $f_j$ in $\KK$, contradicting injectivity.

The tensor power $\mathcal{F}^{\otimes_{\mathcal{R}} m}$ is a domain, by geometric integrality and localization. Let $\mathcal{A}_m$ be the set of tuples $(i,x_1,\ldots,x_m)$ in one class and $\pi_j:\mathcal{A}_m\to \mathcal{A}$ the coordinate projections. The new ultrafilter on $\mathcal{A}_m$ is to contain the sets $\pi_j^{-1}(D)$ for $D\in\UF$ and $1\le j\le m$, and the nonvanishing set of each polynomial in the $m$ tuples with coefficients in $\mathcal{R}$ whose class in $\mathcal{R}[x]^{\otimes_{\mathcal{R}} m}$ is nonzero, its coefficients evaluated by the chosen class-constant representatives.

We show that finite intersections of these sets are nonempty. Intersect the finitely many large sets into one $D$, and multiply the finitely many nonzero polynomial restrictions; the product is nonzero in the domain. Expand it in the products $f_{j_1}\otimes\cdots\otimes f_{j_m}$, using a large enough degree in each tuple of variables, expressing in each factor every occurring monomial in the basis $(f_j)$ over $\mathcal{R}$. These are finitely many one-point identities, so they hold on a suitably smaller large set $D$. The equalities among coefficients used in multiplying these expansions hold on a large union of classes, on which one specified nonzero coefficient of the resulting tensor stays nonzero after a further restriction; intersect $D$ with these unions. On a class supplied by the rank assertion, the tensor products of the evaluation rows span the full tensor space over $\Q$, so some tuple detects this nonzero coefficient tensor.

Extend the resulting filter to an ultrafilter. Each coordinate pushforward contains $\UF$ and therefore equals it. The copies agree on $\mathcal{R}$ by class constancy, all one-factor identities persist under the pushforwards, and the nonvanishing conditions give injectivity on the product algebra, whose fraction field is $G$. Its transcendence degree is $mN$, by the product of the geometrically integral affine varieties.
\end{proof}

\begin{lemma}\label{lem:many}
For every finitely generated extension $\mathcal{F}\subset \mathcal{G}\subset\KK$ and every $\mathcal{G}$-subspace $S\subset U\otimes_{\mathcal{F}} \mathcal{G}$ with the induced metric,
\begin{equation}\label{eq:uniform}
                    \dgr S\le u .
\end{equation}
In particular $u\ge0$.
\end{lemma}

\begin{proof}
Make $m$ copies as in Lemma~\ref{lem:copies}, adjoin the copies of finitely many generators of $\mathcal{G}$ on their respective coordinates, and denote the resulting joint field by $J\supset G$. By Lemma~\ref{lem:degree} the copies $S_j$ and $U_j$ over $J$ have induced degrees $\dgr S$ and $u$. Over $J$ restriction gives a bijective contraction
\[
      \Der_{\mathcal{R}}(G,G)\otimes_G J \longrightarrow
                         \bigoplus_{j=1}^m U_j
\]
with the sup norm, since each component is contractive by Lemma~\ref{lem:iso}, the map is injective by generation, and the dimensions agree by Lemma~\ref{lem:copies}. Only this dimension count uses independence; the copies may have additional relations over $G$ in $J$. Compose with the quotient onto $\bigoplus_j U_j/S_j$ and let $\mathcal{N}$ be the kernel. By \eqref{eq:relative} the source has degree $\beta(G)-\beta(\mathcal{R})$, so its quotient by $\mathcal{N}$ has degree $\beta(G)-\beta(\mathcal{R})-\dgr \mathcal{N}$, which the induced bijective contraction to the direct sum of the quotients bounds by $m(u-\dgr S)$. As a subspace of $T_G\otimes_G J$, the kernel satisfies $\dgr \mathcal{N}\le\beta(G)$, since $(T_G\otimes_G J)/\mathcal{N}$ has nonnegative degree by Lemma~\ref{lem:slope}. Thus
\[
   m(u-\dgr S)\ge \beta(G)-\beta(\mathcal{R})-\dgr \mathcal{N}\ge -\beta(\mathcal{R}).
\]
For fixed $\mathcal{G}$ and $S$, the common degree of $S$ on each copy and the number $\beta(\mathcal{R})$ do not depend on $m$, by Lemma~\ref{lem:degree} and because each coordinate pushforward is $\UF$. Dividing by $m$ and letting $m\to\infty$ gives \eqref{eq:uniform}, and $S=0$ gives $u\ge0$.
\end{proof}

\subsection{Refining the partition by congruences}\label{app:refine}

Congruence refinements lower the relative degree at a controlled cost in classes (Lemma~\ref{lem:step}); iterating them proves Proposition~\ref{prop:exponent}, which with Lemma~\ref{lem:beta} proves Proposition~\ref{prop:C}.

\begin{lemma}\label{lem:step}
Let $t>0$ and suppose $b+Nt<\sigma$. There is a refinement with at most $\exp((b+Nt+o(1))R_i)$ classes at level $i$ and new data $\mathcal{R}'\supset \mathcal{R}$, $\mathcal{F}'=\mathcal{R}'(x)$, $N'$, $U'$, $u'$ as above satisfying
\begin{equation}\label{eq:step}
           1\le N'\le N,\qquad 0\le u'\le u-N't.
\end{equation}
\end{lemma}

\begin{proof}
The new classes record a prime and residues modulo a power of it, and at that prime the new relative differentials are small. Choose a transcendence basis $q_1,\ldots,q_N$ of $\mathcal{F}/\mathcal{R}$ among the coordinates of $x$. Enumerate $\mathcal{F}^\times$ starting with this basis, with everywhere nonzero representatives of heights at most $B_j R_i$ for entry $j$, used throughout this refinement.

For each index $(i,x)$ choose a prime $p=p(i,x)\le R_i^4$ at which the first $l_i$ entries are units, where $l_i$ tends slowly to infinity with $\sum_{j\le l_i} B_j\le R_i$. For all large $i$ this is possible for every point, because the numerator and denominator of the $j$th entry exclude at most $2B_j R_i/\log 2$ primes, while there are $\gg R_i^4/\log R_i$ primes up to $R_i^4$. The prime may vary with the point; it is part of the class label. At finitely many initial levels the partition is unchanged.

Put $k=\lfloor tR_i/\log p\rfloor$ and refine each old class by
\[
             \left(p,\ q_1\bmod p^k,\ldots,q_N\bmod p^k\right).
\]
There are at most $R_i^4\exp(NtR_i)$ labels per old class. The least nonnegative representatives $c_j$ of these residues are new class parameters of height at most $tR_i+O(1)$. Choose $\mathcal{R}'$ containing $\mathcal{R}$ and all $c_j$, using the third fact of Section~\ref{app:partition}. The first bound in \eqref{eq:step} follows from the class count and the enlargement of the base, and $u'\ge0$ from Lemma~\ref{lem:many} on the new partition.

The upper bound comes from the marked prime. Since $\mathcal{F}'=\mathcal{R}'\mathcal{F}$, restriction gives a contractive injection
\[
              U'\longrightarrow U\otimes_{\mathcal{F}} \mathcal{F}'.
\]
Let $S$ be its image with the metric induced from the target. As $\mathcal{F}'$ is a finitely generated subfield of the same $\KK$, \eqref{eq:uniform} for the old partition gives $\dgr S\le u$. Realize the joint data of $\mathcal{F}'$ with $p(i,x)$ as the marked prime of Lemma~\ref{lem:limit}, prescribing the previously used representatives on $\mathcal{F}^\times$ and extending them to the other elements of $(\mathcal{F}')^\times$. By Lemma~\ref{lem:degree}, separating this prime into an atom, with the residual measure formed after deleting its term, leaves $\dgr S$ and $u'$ unchanged. Its valuation $v_*$ is trivial on all of $\mathcal{F}$, because the list of units expands, and its truncation parameter is zero. Since $k\log p\ge tR_i-O(\log R_i)$,
\[
                  v_*(q_j-c_j)\ge t\qquad(q_j-c_j\ne0).
\]
Some difference is nonzero, as otherwise $\mathcal{F}'/\mathcal{R}'$ would be algebraic, and vanishing differences give zero differentials in the relative space as well.

As $v_*$ is trivial on $\mathcal{F}$, every nonzero vector of $\Omega_{\mathcal{F}}$ has norm one at this atom, its expression in a basis of logarithmic differentials having coefficients in a trivially valued field. The same holds in the quotient $\Omega_{\mathcal{F}/\mathcal{R}}=U^\vee$. Hence $\dd q_1,\ldots,\dd q_N$ form an orthonormal basis of $U^\vee$ and remain orthonormal after scalar extension. Write the images of the $\dd q_j$ in $S^\vee$ as columns in an arbitrary basis, and choose $N'$ columns with largest absolute determinant. Their determinant is nonzero by surjectivity, and by Cramer's rule every other column is a combination of them with coefficients of absolute value at most one. The quotient norm is therefore the sup norm in the selected basis, whose exterior product has norm one. In $(U')^\vee$ the corresponding images are $\dd(q_j-c_j)$ modulo base differentials, each of norm at most $e^{-t}$ by \eqref{eq:dn}. So the dual map $S^\vee\to(U')^\vee$ has determinant norm at most $e^{-N't}$ at this atom of mass one, and is contractive at the other places. For a nonzero determinant vector $\xi$ of $S^\vee$ and the dual isomorphism $\varphi:S^\vee\to(U')^\vee$ this says
\[
 \int\log\|(\det\varphi)\xi\|-\int\log\|\xi\|
       \le -N't,\qquad\text{hence}\qquad
               u'-\dgr S\le -N't,
\]
with both integrals taken against the same joint measure. Together with $\dgr S\le u$ this proves \eqref{eq:step}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:exponent}]
We iterate Lemma~\ref{lem:step}, starting with the single class $X_i$ at each level. Write $N_0,U_0,u_0$ for its relative data and $\mathcal{F}^{(0)}=\mathcal{R}_0(x)$ for the field with parameters. Since $\mathcal{F}^{(0)}=\mathcal{R}_0 \mathcal{F}_0$, restriction injects $U_0$ contractively into $T_{\mathcal{F}_0}\otimes_{\mathcal{F}_0}\mathcal{F}^{(0)}$, and by Lemmas~\ref{lem:degree} and~\ref{lem:slope} its image has degree at most $\beta(\mathcal{F}_0)$. Hence $0\le u_0\le\beta(\mathcal{F}_0)$; this allows the initial coordinates already to satisfy relations with coefficients depending on $i$.

Suppose $\sigma>\beta(\mathcal{F}_0)$ and choose $t>0$ with $N_0t+\beta(\mathcal{F}_0)<\sigma$. After $j$ refinements the exponent bounding the number of classes is $b_j=t\sum_{l=0}^{j-1}N_l$. By \eqref{eq:step}, the cost including the next refinement satisfies
\begin{equation}\label{eq:budget}
     b_j+N_jt=N_0t+t\sum_{l=1}^{j} N_l
              \le N_0t+u_0-u_j<\sigma.
\end{equation}
The next step is therefore always permitted. A drop from two dimensions to one, for example, adds $2t$ but lowers the degree by at least $t$, and the initial allowance $N_0t$ in \eqref{eq:budget} absorbs the difference. Each step decreases $u_j$ by at least $t$ and leaves it nonnegative, so more than $u_0/t$ steps are impossible, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:C}]
Suppose that \eqref{eq:CV} fails for some $\eps>0$. Exclude first the exceptional locus of \eqref{eq:V} for $\eta=\eps/4$, the boundary, and the complement of a fixed nonempty affine chart. Enumerate the proper closed subsets over $\Q$, and at stage $i$ exclude in addition the first $i$ of them; a finite union is still proper. Since \eqref{eq:CV} fails, there are $R_i\ge1$ and $u_i\in\R$ for which the remaining set $X_i$ counted in \eqref{eq:CV} satisfies
\[
                  \#X_i>i\exp(u_i+\eps R_i).
\]
As $X_i\ne\varnothing$, we have $u_i\ge-\eps R_i/4-O(1)$. Northcott's theorem forces $R_i\to\infty$, and a projective embedding bounds the total count by $\exp(O(R_i))$. Passing to a subsequence, $u_i/R_i\to w$ and $\log\#X_i/R_i\to \sigma\ge w+\eps>0$.

Use fixed affine coordinates separating the points; by ampleness they have heights $O(R_i)$. For the ultrafilter of Section~\ref{app:partition}, the closed-set exclusions imply $\mathcal{F}_0=\Q(Y)$. Lemma~\ref{lem:beta} and Proposition~\ref{prop:exponent} now give
\[
       w+\eps\le \sigma\le\beta(\mathcal{F}_0)
       \le\lim_{(i,x)\to\UF}\Psi_{Y,B}(x)/R_i\le w,
\]
a contradiction. This proves the uniform bound, including negative thresholds $u$.
\end{proof}

\subsection{A separate proof on curves}\label{app:curvecheck}

We give a second proof of the bound used on the curves of Section~\ref{sec:proper}, from \eqref{eq:V} and the elementary geometry of a diagonal, following \cite[Section~9]{Ma}. Its only exceptional sets are those of \eqref{eq:V} on fixed varieties.

Let $C$ be a smooth projective geometrically integral curve, $B$ a reduced divisor and $A$ an ample divisor on $C$. We claim that \eqref{eq:CV} holds on all of $C\setminus B$; the finite set excluded by \eqref{eq:V} on the curve can be restored by increasing its additive constant. If the claim fails, take $R_i,u_i,X_i$ as in the proof of Proposition~\ref{prop:C}, with $u_i/R_i\to w$ and $\log\#X_i/R_i\to \sigma>\max(w,0)$. Choose $\max(w,0)<t<\sigma$ and a fixed integer $m\ge3$ with
\[
                           (m-2)t>mw .
\]
Congruent points give tuples near the small diagonal, where \eqref{eq:V} on a blowup confines them to a proper closed subset, which is impossible.

Blow up the small diagonal in $C^m$, then take a log resolution of the inverse image of $B_m=\sum_j\mathrm{pr}_j^*B$ that leaves the complement of this inverse image unchanged. Denote the composite by $\pi:Y\to C^m$ and the reduced inverse image of $B_m$ by $D$. With compatible representatives the divisor
\[
             E=K_Y+D-\pi^*(K_{C^m}+B_m)
\]
is effective, because a pulled-back logarithmic volume form has at most logarithmic poles along $D$, as one sees by expanding the pullbacks of local equations as units times monomials in local normal-crossing coordinates. Away from $B_m$ the blowup has a smooth center of codimension $m-1$, so its relative canonical divisor is $(m-2)$ times the exceptional divisor, as also follows by writing the remaining $m-2$ normal coordinates as the first one times their ratios on a blowup chart.

For each point of $X_i$ choose a prime $p\le R_i^4$ of good reduction away from $B$, also good for all the fixed maps and divisors above; by the ordinary height of $B$, only $O(1+R_i)$ primes per point are excluded. Group the points by $p$ and their reduction modulo $p^k$, for $k=\lfloor tR_i/\log p\rfloor$. There are $O(p^k)$ such residues for a given prime, since a fixed finite map $C\to\PP^1$ gives $O(p)$ choices modulo $p$ outside finitely many primes and smoothness gives $p$ lifts at each step. There are therefore $O(R_i^4e^{tR_i})$ groups, and some group $S_i$ has size tending to infinity.

For an $m$-tuple in $S_i^m$ off the small diagonal, write $y$ for its lift. Since all reductions modulo $p^k$ agree, the pullback of the ideal of the small diagonal along the tuple has order at least $k$ at the chosen prime. On this chart the ideal of the diagonal pulls back to the exceptional ideal, so $h_E(y)\ge(m-2)k\log p-O(1)$, because all other good local contributions are nonnegative and the remaining ones are bounded below. A contact with $D$ at a good prime requires a contact with $B$ in some coordinate. Consequently
\[
    h_{K_Y+D}(y)-\NT_D(y)
       \ge (m-2)tR_i-mu_i-o(R_i).
\]
A fixed ample height of $y$ is $O_m(R_i)$, by the rational inverse to $\pi$ on this locus. Applying \eqref{eq:V} with a sufficiently small fixed coefficient forces all these lifts, for large $i$, into a fixed proper closed set, whose image together with the small diagonal is a proper closed subset of $C^m$ containing $S_i^m$.

This is impossible. By a projective embedding and a sufficiently high power, a nonzero section of a fixed exterior tensor product of very ample line bundles on $C^m$ vanishes on that proper subset. Evaluation on $S_i$ is injective on each factor once $\#S_i$ exceeds the degree of the corresponding line bundle, so tensoring these evaluation maps gives injectivity on the product, a contradiction. The proof uses the finiteness of proper closed subsets of a curve. On a surface, points of a congruence class can lie on a varying curve, which is why Sections~\ref{app:partition} and~\ref{app:refine} keep track of changes in relative dimension.
\section{Multiple presentations and number fields}\label{sec:fields}

We show that few forms in a box share their ring with an inequivalent form in the box. From this we deduce
Theorem~\ref{thm:fields}, which orders fields by the least invariant height of a presentation, with their splitting
types (Corollary~\ref{cor:splitfields}), and Corollaries~\ref{cor:fields} and~\ref{cor:fullfields}, which order them
by discriminant.

Write $F\sim_\pm F'$ if $F'=\pm F^g$ for some $g\in\Gamma$, and put $\mathcal Q\coloneqq[-1,1]^d$. The following estimate is independent of the sieve. Its height
restriction on both forms is essential to the proof.

\begin{proposition}\label{prop:multiple}
Let $\kappa_n=1/(r^3+1)$. The number of nonsingular
$F\in Y\mathcal Q\cap\Z^d$ for which there exists $F'\in Y\mathcal Q\cap\Z^d$ with
\[
 R_{F'}\simeq R_F,\qquad F'\not\sim_\pm F
\]
is $O_n(Y^{d-\kappa_n})$.
\end{proposition}

We prove Proposition~\ref{prop:multiple} by expressing multiplication in $R_F$ linearly in $F$
(Section~\ref{sec:tensor}), showing that a change of basis preserving these multiplication laws comes
from a substitution and a sign (Section~\ref{sec:discauto}), and bounding the exceptional forms
(Section~\ref{sec:exceptional}).

\subsection{Multiplication modulo the identity}\label{sec:tensor}

The first step is to make the multiplication law of $R_F$ a linear function of $F$. Let $N=\Z^r$ with basis $e_1,\ldots,e_r$ and set
\[
 \mathfrak T=\Hom_{\Z}(\Sym^2 N,N)\big/\{\partial\ell:\ell\in N^*\},
 \qquad
 (\partial\ell)(u,v)=\ell(u)v+\ell(v)u.
\]
We regard elements of $\Hom_{\Z}(\Sym^2 N,N)$ as symmetric bilinear maps $P$, with $P_{ij}^k$ the coefficient of
$e_k$ in $P(e_i,e_j)$. The maps $\partial\ell$ form a direct summand, since $(\partial\ell)_{ij}^j=\ell(e_i)$ for
$j\ne i$, and one such $j$ for each $i$ gives an integral left inverse of $\ell\mapsto\partial\ell$.

For a ring free over $\Z$ with a basis beginning with $1$, identify its quotient by $\Z\cdot1$ with
$N$. Lifting $N$ linearly into the ring, multiplying and projecting back to $N$ gives a map $P$ whose class is well
defined, because changing the lift by $\ell(\cdot)1$ adds $\partial\ell$. An element $U\in\GL(N)$ acts on
these classes through
\[
 (U\cdot P)(u,v)=U P(U^{-1}u,U^{-1}v).
\]
Let $\Phi(F)$ be the class of $R_F$ in the basis of Lemma~\ref{lem:ring}. By \eqref{eq:laws} its entries away from
$1$ are linear in the $a_i$, so $\Phi$ extends by zero to a linear map $V_n(\Z)\to\mathfrak T$.

\begin{lemma}\label{lem:tensor}
The map $\Phi$ has an integral linear left inverse. If an isomorphism
$R_F\to R_{F'}$ induces $U$ on the quotients by $\Z\cdot1$, then
$\Phi(F')=U\cdot\Phi(F)$. Conversely, if $\Phi(F')=U\cdot\Phi(F)$ for some
$U\in\GL(N)$, then some isomorphism $R_F\to R_{F'}$ induces $U$.
\end{lemma}

\begin{proof}
For any representative $P$ of $\Phi(F)$,
\[
 a_0=P_{11}^2,\qquad a_n=-P_{rr}^{r-1},\qquad
 a_i=
 \begin{cases}
 2P_{i,i+1}^{i+1}-P_{ii}^i & 1\le i<r,\\
 P_{rr}^r-2P_{r,r-1}^{r-1}&i=r.
 \end{cases}
\]
Each right-hand side vanishes on $\partial\ell$, so we may check it on the lift $e_i\mapsto\xi_i$ of
\eqref{eq:laws}. There $P_{ii}^i=-a_i$ and, for $i<j$, $P_{ij}^i=-a_j$ and $P_{ij}^j=0$, while the formulas for
$a_0$ and $a_n$ come from the squares of $e_1$ and $e_r$. They give the left inverse.

The second assertion follows by functoriality. Conversely, transport the bases by $U$ and change one lift by an integral
functional so that the projected products agree. The two products on $\Z\cdot1\oplus N$ then differ by $b(u,v)1$ for
a bilinear form $b$. Projecting the associative law $(uv)w=u(vw)$ onto $N$ for both products and subtracting cancels
the common terms and leaves
\[
 b(u,v)w=b(v,w)u.
\]
Since $r\ge2$, each basis vector $u$ has a different basis vector $w$, so linear independence forces $b(u,v)=0$ for
every $v$, and the two products agree.
\end{proof}

\subsection{Linear maps preserving the discriminant}\label{sec:discauto}

Only substitutions and signs preserve the discriminant. Write $\psi_g$ for the
operator $F\mapsto F^g$.

\begin{lemma}\label{lem:discauto}
Suppose $A\in\GL(V_n(\Z))$ and $\Delta(AF)=\Delta(F)$ identically.
Then $A=\pm \psi_g$ for some $g\in\Gamma$.
\end{lemma}

\begin{proof}
We recover $\PP^1$ from the tangent hyperplanes of the discriminant hypersurface. Over $\overline{\Q}$ its
projectivization is the image of
\[
 \PP^1\times\PP(V_{n-2})\longrightarrow\PP(V_n),
       \qquad (P,[H])\longmapsto [\ell_P^2H],
\]
where $\ell_P$ is a linear form vanishing at $P$. Forms with one double root and otherwise simple roots are dense
in this irreducible image. We claim that at such a form, with double root $P$, the hypersurface is smooth with tangent
hyperplane $\{J:J(P)=0\}$.

Over $\overline{\Q}$, move the double root to zero and all roots off infinity. In the
affine variable $t$ the form becomes $t^2H(t)$, with $H(0)\ne0$ and $H$ separable of degree $n-2$. The discriminant of
$(t^2-u)H(t)$ is $4u\,\Delta(H)\operatorname{Res}(t^2-u,H)^2$, where $\Delta(H)=1$ if $H$ is linear, so it has a
simple zero at $u=0$ and the point is smooth. Varying $H$ and moving the double root give the tangent vectors
$t^2J_0(t)-2atH(t)$, with $\deg J_0\le n-2$ and $a$ arbitrary, which span the polynomials vanishing at zero.

Since the tangent hyperplane varies algebraically with the smooth point and every $P$ occurs in this dense family,
the closure of the tangent hyperplanes at smooth points is the curve of evaluation lines
\[
 \iota:\PP^1\longrightarrow\PP(V_n^*),\qquad
 [x:y]\longmapsto[x^n:x^{n-1}y:\cdots:y^n],
\]
and the dual map $A^*$ preserves this curve. Ratios of consecutive coordinates invert $\iota$ on the two standard
affine charts, so $\iota$ is an isomorphism onto its image over $\Q$, and $A^*$ acts on the curve by an automorphism
of $\PP^1$ over $\Q$. It is fractional linear, since a rational map with a rational inverse has degree one, and is
represented by a primitive integral matrix $g$ of nonzero determinant. Evaluation $\operatorname{ev}_P$ at $P$
satisfies $\psi_g^*\operatorname{ev}_P=\operatorname{ev}_{gP}$, so $A^*$ and $\psi_g^*$ agree
projectively on the curve.

Evaluation at $n+1$ distinct affine points shows that the curve spans the space. An invertible linear map fixing all
its lines is therefore scalar, because the irreducible curve cannot lie in the finite union of the proper
eigenspaces. Thus $A=c\psi_g$ with $c\in\Q^\times$. The entries of $\psi_g$ include the $n$th powers of the four
entries of $g$, which are coprime, so integrality forces $c\in\Z$, and unimodularity forces
$c=\pm1$ and $|\det \psi_g|=1$. Multiplying the weights on diagonal matrices and using the Zariski density of
diagonalizable matrices over $\overline{\Q}$ gives $\det \psi_g=(\det g)^{n(n+1)/2}$, so $g\in\Gamma$.
\end{proof}

Let $\mathcal L=\Phi(V_n(\Q))\subset\mathfrak T\otimes\Q$, extending $\Phi$ by
linearity, and for $U\in\GL(N)$ put
\[
 V_U=\{F\in V_n(\Q):U\cdot\Phi(F)\in\mathcal L\}.
\]
If $U$ does not preserve $\mathcal L$, then $V_U$ is a proper linear subspace. If it does, then
\[
 A=\Phi^{-1}U\Phi\quad\text{on }V_n(\Q)
\]
is an integral automorphism, since the integral left inverse of Lemma~\ref{lem:tensor} recovers $A$ and likewise
$A^{-1}$. For every nonzero integral $F$ that lemma gives $R_{AF}\simeq R_F$, so $\Delta(AF)=\Delta(F)$. This is a
polynomial identity because the integral lattice is Zariski dense, and Lemma~\ref{lem:discauto} gives $AF\sim_\pm F$.
Hence if an isomorphism $R_F\to R_{F'}$ with $F'\not\sim_\pm F$ induces $U$, then $F\in V_U$ and $V_U$ is proper.

\subsection{Bounding the exceptional forms}\label{sec:exceptional}

We bound the change of basis in terms of $\Delta(F)$ and then treat small and large discriminants separately.

\begin{proof}[Proof of Proposition~\ref{prop:multiple}]
For nonsingular $F$ in the box, the matrix of values of $1,\xi_1,\ldots,\xi_r$ under the $n$ embeddings $K_F\to\C$
has a first column of ones and other entries $O_n(Y)$, by \eqref{eq:basis} at the roots of absolute value at most $1$
and its analogue in the other affine chart at the remaining roots, including any at infinity. By the trace pairing,
its determinant has modulus $|\Delta(F)|^{1/2}$.

Given an isomorphism $R_F\to R_{F'}$, order the embeddings compatibly and express the images of the $\xi_i$ of $F$ in
the basis for $F'$. In Cramer's rule every numerator keeps the column of ones and has $r$ other columns of size
$O_n(Y)$. Since the discriminants agree, the induced $U$ on the quotients by $\Z\cdot1$ satisfies
\[
 \max_{i,j}|U_{ij}|\ll_n Y^r|\Delta(F)|^{-1/2}.
\]

We first bound the forms with $|\Delta(F)|\le Y^{2r(1-\kappa_n)}$ by slicing the box into integral lines parallel to
$F_0=x^n+y^n$. Subtracting $a_0F_0$ gives each line a representative $F_*$ with first coordinate zero and all
coordinates $O(Y)$, so $O_n(Y^{d-1})$ lines meet the integral box. On each line $\Delta(F_*+t F_0)$ is a polynomial in
$t$ of degree $2r$ with the same nonzero leading coefficient $\Delta(F_0)$. Factoring it shows that below this
threshold $t$ lies within $O_n(Y^{1-\kappa_n})$ of a complex root, so each line contributes $O_n(Y^{1-\kappa_n})$
possibilities.

For the remaining forms the entries of $U$ are $O_n(Y^{r\kappa_n})$, which leaves $O_n(Y^{r^3\kappa_n})$ integral
matrices. For each relevant $U$, the proper subspace $V_U$ of Section~\ref{sec:discauto} contains $O_n(Y^{d-1})$ integral points of the box, since one coordinate
is determined by the others. The total is $O_n(Y^{d-1+r^3\kappa_n})=O_n(Y^{d-\kappa_n})$.
\end{proof}

\subsection{Counting fields}\label{sec:fieldcounts}

The field counts rest on two observations. First, let $F$ have Galois group $S_n$. For odd $n$,
$F^{-I_2}=-F$. For even $n$ the forms $F$ and $-F$ lie in different orbits: if $F^g=-F$, then $g$ permutes the
roots and commutes with the action of $S_n$ on them, so its permutation is trivial because $S_n$ has trivial center,
and $g$ fixes at least three points, whence $g=\pm I_2$, a contradiction. Thus each
$\sim_\pm$-class of such forms consists of $2/e$ orbits. Since
$F$ and $-F$ have the same height and ring, the maximal and squarefree tests and the height restriction are
unchanged by the sign.

Second, if $R_F\simeq\OO_K$ for a field $K$, then the generic algebra $K_F$ is a field and $F$ is irreducible.
Conversely, an irreducible maximal form presents its field, and by Lemma~\ref{lem:ring} its discriminant is the field
discriminant. The field has $s$ real embeddings, since its complex embeddings correspond to the roots of $F$. In
particular the forms with squarefree discriminant correspond to presentations of fields with squarefree discriminant,
and the squarefree count of presentations is the maximal count restricted to squarefree field discriminant, by
\eqref{eq:index}.

\begin{proof}[Proof of Theorem~\ref{thm:fields}]
By Lemma~\ref{lem:gal}, irreducible orbits with Galois group smaller than $S_n$ contribute a power saving in
either family. By the two observations, it remains to bound the excess of $\sim_\pm$-classes of presentations over
fields. Take $b=\kappa_n/(2nd)$. Since an irreducible form has nonzero leading coefficient in every rational
coordinate system, Lemma~\ref{lem:tails} shows that $O_H(T^{d-b})$ classes have no reduced representative with
$v\le T^b$, and discarding each lowers the excess by at most one. In each remaining class choose such a
representative, whose coefficients are bounded by $Y=C_H T^{1+bn/2}$ by \eqref{eq:box}. Representatives of distinct
classes presenting the same field are counted by Proposition~\ref{prop:multiple}, so the remaining
excess is
\[
 \ll_H Y^{d-\kappa_n}\ll_H T^{d-\kappa_n/2}.
\]
Multiplying the irreducible counts of Corollary~\ref{cor:two} by $e/2$ proves both assertions.
\end{proof}

\begin{corollary}\label{cor:splitfields}
In either field family of Theorem~\ref{thm:fields}, the limiting
probability of prescribed unramified splitting types $\lambda_p$ at
a finite set $S$ of primes is
\[
 \prod_{p\in S}\frac{B_p(\lambda_p)}{\rho_p(\Sigma_p)},
\]
where $B_p$ is given by \eqref{eq:spl} and $\Sigma_p$ is the maximal
or squarefree condition. In particular, complete splitting at $p$ has
positive probability precisely when $p+1\ge n$.
\end{corollary}

\begin{proof}
A maximal algebra is unramified at $p$ exactly when its discriminant is a unit at $p$. Its special fiber is then a
reduced divisor, whose residue fields give the splitting type by the description of finite schemes in
Lemma~\ref{lem:reg}. The condition of mass $B_p(\lambda_p)$ passes both local tests. Replace the local factors at $S$
in Theorem~\ref{thm:local} and apply the excess bound from the proof of Theorem~\ref{thm:fields}, which can only
decrease on restriction. The last assertion follows from $M_1(p)=p+1$.
\end{proof}

Ordering by discriminant, we first count the fields presented by forms satisfying \eqref{eq:grow}.

\begin{corollary}\label{cor:fields}
Let $n\ge4$ and $s$ be fixed. Let $\Sigma$ be the family of maximal
orders or of forms with squarefree discriminant. For all sufficiently
small fixed $\theta>0$, the number of isomorphism classes of degree-$n$
fields $K$ of signature $s$ with $|\Disc K|\le X$ and
$\OO_K\simeq R_F$ for some $F$ in $\Sigma$ satisfying \eqref{eq:grow}
is
\[
       \frac e2\Dvol\rho(\Sigma)X^\alpha+O(X^{\alpha-\delta})
       \qquad(\delta>0).
\]
The same holds for fields with normal closure group $S_n$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:grow}, irreducible forms with Galois group smaller than $S_n$ contribute a power saving. Up to
this error, the two observations give $e/2$ times as many $\sim_\pm$-classes as orbits.

Choose $b>0$ so small that the second of the inequalities
\[
 (d-b)(1/k_n+\theta)<\alpha,\qquad
 (d-\kappa_n)(1+nb/2)(1/k_n+\theta)<\alpha
\]
holds at $\theta=0$, and then $\theta>0$ so small that both hold. Put $T=X^{1/k_n+\theta}$ and bound the excess of
classes over fields as in the proof of Theorem~\ref{thm:fields}. Since an irreducible form has nonzero leading
coefficient, Lemma~\ref{lem:tails} shows that $O(T^{d-b})$ classes have no reduced representative with $v\le T^b$, and
discarding each lowers the excess by at most one. One reduced representative chosen in each remaining class lies in
the box of radius $O(T^{1+nb/2})$ by \eqref{eq:box}, so Proposition~\ref{prop:multiple} bounds the classes in
remaining fibers of size greater than one by $O(T^{(1+nb/2)(d-\kappa_n)})$. Both bounds save a power of $X$, which proves the result.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fullfields}]
Choose $\theta$ as in Corollary~\ref{cor:fields}. A field with a presentation but none satisfying \eqref{eq:grow}
gives at least one orbit counted by Theorem~\ref{thm:tail} with $H_0=X^{1/k_n+\theta}$, since the discriminant of a
presentation is the ring discriminant. As one orbit determines its generic algebra, this power-saving error bounds the
number of additional fields. The constants follow from Corollary~\ref{cor:two}.
\end{proof}

\section{Marked roots, monic polynomials and the invariants}\label{sec:apps}

We find the distribution of the resultant at a rational root of a reducible orbit, which gives
Corollary~\ref{cor:monic}, and prove Corollary~\ref{cor:dist}.

\subsection{The resultant at the marked root}\label{sec:res}

For an orbit with a marked rational root, move the root to infinity, write $F=yG$ and set $a=|G(1,0)|$. This integer
does not depend on the substitution, since the diagonal entries of an integral matrix fixing infinity are units. It is
the absolute resultant of the primitive linear factor and the remaining form.

\begin{proposition}\label{prop:res}
For each fixed positive integer $a$ and $n\ge4$, the number
of orbits of signature $s$ with a marked rational root of
resultant $a$ and $0<D(F)\le X$ equals
\[
       \frac{s C_{n,s}}{(n-2)\zeta(2)a^2}X^\alpha
                         +O_{n,a}(X^{\alpha-\delta})
\]
for some $\delta>0$. In particular, for $s>0$ the limiting
distribution of the resultant among the reducible orbits with one
rational root assigns mass $1/(\zeta(2)a^2)$ to $a$.
\end{proposition}

\begin{proof}
Take $T=X^{1/k_n+\theta}$ and impose on $F/T$ the real condition
$\Omega=\{f:0<|\Delta(f)|\le X/T^{k_n}\}$. By Lemma~\ref{lem:gal}, the reducible orbits in $\bulk$ and the orbits in
$\cusp$ of type other than $1\times S_{n-1}$ together contribute $O(T^{d-\gamma/4})$, even with up to $n$ markings.
For the remaining reducible orbits the marked root is the one counted on $a_0=0$ in the cusp, and the
parameter $m$ in \eqref{eq:one} is $a$, with $a\le T^\gamma$ once $T$ is large. Take $q=1$ and sum that formula over
$0\le b_1<ra$, dividing by $e$ as in the proof of \eqref{eq:cusp}. The discarded portion and the
classes fixed by a reflection are bounded by the same errors as in that proof. The main term is $rT^dW(\Omega)/(e
a^2)$, where $W(\Omega)$ is the restricted slice volume of Section~\ref{sec:extra}, and by \eqref{eq:polar} it equals
\[
       \frac{s}{(n-2)\zeta(2)a^2}\frac{T^d V(\Omega)}e .
\]
Apply Proposition~\ref{prop:real} as in the proof of Theorem~\ref{thm:grow}, and bound the remaining tail, with at most
$n$ markings per orbit, by Theorem~\ref{thm:tail}. For sufficiently small fixed $\theta>0$ every error saves a power
of $X$. Dividing by the reducible count of Theorem~\ref{thm:all} proves the last assertion, since the masses
$1/(\zeta(2)a^2)$ sum to one.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:monic}]
We first show that squarefreeness and maximality each force resultant one at a marked rational root. Move the
marked root to infinity, write $F=yG(x,y)$, and now let
$a=G(1,0)$, with its sign. For squarefreeness, $|a|=1$ follows from $\Delta(F)=a^2\Delta(G)$. For maximality it
follows from the regularity test of Section~\ref{sec:mass}, because at a prime dividing $a$ the two components meet
and the equation lies in the square of the ambient maximal ideal at infinity. Changing the sign of $y$ if necessary
gives $a=1$. The components are then disjoint and $R_F=\Z\times\Z[t]/(G(t,1))$. Conversely, homogenizing a monic
polynomial of the given family and multiplying by $y$ gives such a marked form.

The stabilizer of infinity consists of the substitutions $(x,y)\mapsto(Ax+By,Cy)$ with $A,C=\pm1$ and
$B\in\Z$, and preserving $a=1$ requires $CA^{n-1}=1$. Its action on $g(t)=G(t,1)$ is therefore
\[
             g(t)\longmapsto C^n g((A/C)t+B/C).
\]
For even $n$ these are translations, and for odd $n$ translations and reflections. On the $S_{n-1}$ locus a reflection
cannot fix a translation class, since otherwise some $t\mapsto -t+j$ would permute the roots and commute with
$S_{n-1}$, hence fix each root because $n-1\ge3$, which is impossible. Each marked orbit therefore gives $e$ translation
classes on this locus and at most $e$ everywhere. Orbits of type $1\times S_{n-1}$ have a unique
rational root, while the other reducible orbits have at most $n$ markings and contribute a power-saving error by
Theorem~\ref{thm:all}. Proposition~\ref{prop:res} gives the first assertion and Corollary~\ref{cor:two} the other two.
\end{proof}

\subsection{Distributions of the invariants}\label{sec:dist}

The real identity extends to distributions of the invariants, with the same proof. For a fixed semialgebraic set $\mathcal U\subset\R_{\ge0}^k$, write
\[
 \mathbf I(F)=(|I_1(F)|,\ldots,|I_k(F)|),\qquad
 V(\mathcal U)=\vol\{F\in V_{n,s}:z(F)\in\halfdom,\ H(F)\le1,\
                           \mathbf I(F)\in\mathcal U\}.
\]

\begin{corollary}\label{cor:dist}
For $n\ge4$, imposing $\mathbf I(F/T)\in\mathcal U$ in
Theorem~\ref{thm:local} replaces $\arch$ by $V(\mathcal U)/e$
in both main terms, with an error of the same form.
In particular, whenever both families have positive leading coefficient, the limiting
distributions of the normalized absolute invariants on reducible
and irreducible orbits agree.
\end{corollary}

\begin{proof}
The condition $\mathbf I(F/T)\in\mathcal U$ is semialgebraic in $F/T$ and invariant under $\Gpm$ and sign. With
$\Lambda=\Lambda_m$ in \eqref{eq:center} it becomes exactly $\mathbf I(f_c)\in\mathcal U$, so the same change of
variables gives \eqref{eq:polar} for the restricted volumes. The lattice estimate \eqref{eq:grid} still applies, and
each discarded set only shrinks, so the bounds for smaller Galois groups and for the sieve hold unchanged. Dividing by
the unrestricted counts gives $V(\mathcal U)/V$ in each family, and rectangles determine the limiting measure.
\end{proof}

The proof applies with $\Delta$ as an additional invariant, whether or not $\Delta$ is in the chosen list. Hence in
every window $aT^{2n-2}<|\Delta(F)|\le bT^{2n-2}$ of positive volume, with $0\le a<b$ fixed, the ratio is still
\eqref{eq:ratio}.

\section{Polynomials with a fixed leading coefficient}\label{sec:slice}

We count polynomials of degree $n$ with fixed leading coefficient up to translation, as forms of degree $n+1$ with a marked rational root (Proposition~\ref{prop:res}), and show that almost all have well separated roots of controlled size.

For fixed $a\ne0$, let $\mathcal X_a(X)$ be the set of classes, under translations $t\mapsto t+j$ with $j\in\Z$, of the polynomials
\[
       g(t)=a t^n+b_1t^{n-1}+\cdots+b_n\in\Z[t]
\]
of signature $s$ with absolute discriminant in $(0,X]$. Write $G(x,y)=y^ng(x/y)$, so that $\Delta(yG)=a^2\Delta(G)$ by \eqref{eq:discmark}. At a prime $p$, give $(b_1,\ldots,b_n)\in\Z_p^n$ its Haar probability measure. We allow arbitrary fixed translation-invariant congruence tests at finitely many primes, including the divisors of $a$, and elsewhere the unrestricted test, maximality of $R_G$, or squarefreeness at $p$, meaning $p^2\nmid\Delta(G)$. Denote the local probabilities by $\varphi_{p,a}$.

\begin{lemma}\label{lem:count}
With these conditions the number of classes in $\mathcal X_a(X)$ is
\begin{equation}\label{eq:slice}
        A_{n,s} |a|^{2\alpha'-2}X^{\alpha'}\prod_p\varphi_{p,a}
                       +O(X^{\alpha'-\delta}),
\end{equation}
and those outside the $S_n$ locus number $O(X^{\alpha'-\delta})$. Put $L=X^{1/(n(n-1))}$. Given $\eta>0$, outside $O_{a,\eta}(X^{\alpha'-\delta})$ classes there is an integral translate whose roots $z_i$ satisfy
\begin{equation}\label{eq:roots}
        \max_i|z_i|\le L X^\eta,\qquad
        \min_{i<j}|z_i-z_j|\ge L X^{-\eta}.
\end{equation}
\end{lemma}

\begin{proof}
The form $F=yG$, with marked root $[1:0]$, has $\Delta(F)=a^2\Delta(G)$ and $s+1$ real roots. For $a<0$ we can negate $G$ and transport the tests, so suppose $a>0$. Marked orbits of absolute resultant $a$ can be so normalized (Section~\ref{sec:res}), and the remaining substitutions are $(x,y)\mapsto(Ax+By,Cy)$ with $A,C=\pm1$ and $CA^n=1$. Modulo translations their action on $g$ is trivial for odd $n$ and generated by $g(t)\mapsto g(-t)$ for even $n$. On the $S_n$ locus a reflection cannot fix the translation class, because an affine reflection permuting the roots would commute with $S_n$, whose centralizer in its natural permutation group is trivial, and it cannot fix three distinct roots. Hence a marked orbit gives $e_{n+1}$ translation classes there and at most $e_{n+1}$ everywhere. By Proposition~\ref{prop:res} in degree $n+1$, before local tests the main term is
\[
 e_{n+1}\,\frac{(s+1) C_{n+1,s+1}}{(n-1)\zeta(2)a^2}\,(a^2X)^{\alpha'}
          =A_{n,s} a^{2\alpha'-2}X^{\alpha'} .
\]

For the errors, take $T=(a^2X)^{1/(2n)+\theta}$ with $\theta>0$ fixed and sufficiently small. Theorem~\ref{thm:tail} in degree $n+1$ bounds the discarded orbits with $\htJ(F)>T$, each with at most $n+1$ markings, by $O((a^2X)^{\alpha'-\delta})$. Below $T$, Lemma~\ref{lem:gal} discards the bulk and all cusp forms of the wrong Galois type, which number $O(T^{n+2-\gamma/4})$, now with $\gamma=1/(100(n+1)^4)$, since the marked root makes $F$ reducible. The remaining marked root is unique, so the hyperplane count of Section~\ref{sec:count-cusp} uses exactly that marking. As $(n+2)/(2n)=\alpha'$, every fixed saving $T^{n+2-c}$ below becomes a power saving in $X$ for $\theta$ small enough.

Take first a translation-invariant congruence test on $g$ of modulus $q\le T^\gamma$ and the representatives $0\le b_1<na$ of \eqref{eq:trace}. With the real cutoff $0<|\Delta(F)|\le a^2X$, \eqref{eq:one} and Section~\ref{sec:extra} count
\[
   \frac{T^{n+2}}{a^3}\big(W(\Omega)P_q(a,b_1)+O(T^{-\gamma})\big)
\]
forms at fixed $b_1$ on the retained slice. Here $\Omega$ imposes the discriminant cutoff on $F/T$, $W(\Omega)$ is the centered slice volume, and $P_q$ is the allowed proportion of the remaining residues; the grid estimate \eqref{eq:grid} applies to any selection of residues, and since we count translations there is no division by reflections. The discarded part of the cusp contains $O(T^{n+2-\gamma})$ forms before any tests. The function $P_q$ has periods $q$ and $na$ in $b_1$, the latter by the triangular bijection induced by translation, so its average over the representatives is the full residue proportion. The main term is $nT^{n+2}W(\Omega)/a^2$ times this proportion, and by \eqref{eq:polar}, \eqref{eq:fullvolume} and Proposition~\ref{prop:real} this factor is the unrestricted main term, up to a power saving.

Outside the fixed modulus $q_0$, division by the unit $a$ reduces the remaining tests to the monic tests. Each excluded condition is modulo $p^2$, has probability $O_n(p^{-2})$ and implies $p^2\mid\Delta(F)$. Work below $T$ and let $Y=T^{\gamma/10}$. Lemma~\ref{lem:big}, with the bounded multiplicity of markings and translations, bounds the classes with an excluded prime $p>Y$ by $O(T^{n+2-c})$ for some $c>0$. For any form the product of excluded primes outside $q_0$ divides its nonzero discriminant, which is $O(T^{2n})$, so truncating inclusion--exclusion to squarefree products $k\le Y$ changes the indicator by at most $O_\eps(T^\eps)$, and only when that product exceeds $Y$. If its prime factors are all at most $Y$, a subproduct lies in $(Y,Y^2]$. Since the probabilities are $O_\eps(k^{-2+\eps})$ and $q_0k^2\le T^\gamma$ for large $T$, summing the fixed-modulus estimate with the excluded conditions over such subproducts gives
\[
     O_\eps(T^{n+2} Y^{-1+\eps}+Y^2 T^{n+2-\gamma}).
\]
For the truncated sum the lattice errors cost $O(YT^{n+2-\gamma})$ and the tail of its product $O_\eps(T^{n+2} Y^{-1+\eps})$. Choosing $\eps$ small and then $\theta$ small proves \eqref{eq:slice}. The Galois exclusions can be made once on the entire set, or absorbed in these bounds using $Y^2T^{n+2-\gamma/4}$.

For the root bounds, use $Q_0=T^b$ in place of $Q$ in \eqref{eq:keep}, with $b>0$ fixed and sufficiently small; the discarded part contains $O(T^{n+2-b})$ forms. With $l=(n-1)/2$ and $\Lambda_a=(T/a)^{1/l}$, the retained forms satisfy $\Lambda_a/Q_0^2\le v\ll \Lambda_a$, where $u+iv$ is the Julia point and the upper bound follows from $a\ll T v^{-l}$ in \eqref{eq:box}. After translating so that $|u|\le1$, the same estimate gives
\[
        |b_j|\ll T v^{j-l}\ll_a \Lambda_a^j Q_0^{2l}
                           \qquad (1\le j\le n).
\]
As $\Lambda_a$ is a fixed constant times $LX^{\theta/l}$, the elementary root bound $|z_i|\le 2\max_{1\le j\le n}|b_j/a|^{1/j}$ gives $\max|z_i|\le LX^\xi$ for any prescribed $\xi>0$, on choosing $b$ small and then $\theta$ small in terms of $b$ and $\xi$. By the unrestricted count we may also discard the classes with $|\Delta(G)|<X^{1-\xi}$, which are a power-saving proportion. With $q'=\binom n2$, the product of the $q'$ absolute root differences is then at least $|a|^{1-n}X^{(1-\xi)/2}$. Bounding any $q'-1$ of them by $2LX^\xi$ and using $L^{q'}=X^{1/2}$ proves \eqref{eq:roots} for $\xi$ sufficiently small in terms of $\eta$.
\end{proof}

\section{Power integral bases}\label{sec:gen}

We count fields of fixed minimum index, in particular monogenic fields, by Lemma~\ref{lem:count} with $a=1$, showing that a field almost never has two essentially different small generators.

The class of $\omega\in\OO_K$ in $\OO_K/\Z$ is \emph{primitive} if no integer greater than one divides it. For a monic $g\in\Z_p[t]$ of degree $n$ with nonzero discriminant write $E=\Q_p[t]/(g)$ and $R=\Z_p[\omega]$ with $\omega=t\bmod g$, and let $O$ be the integral closure of $\Z_p$ in $E$. For $j\ge0$ let $\mu_{p,j}$ be the Haar probability of
\begin{equation}\label{eq:indloc}
           [O:R]=p^j,\qquad \omega\notin \Z_p+pO .
\end{equation}
In particular $\mu_{p,0}=1-p^{-2}$, since in a power basis primitivity is automatic and Proposition~\ref{prop:monic} and its proof give the monic maximality probability.

\begin{theorem}\label{thm:min}
For any fixed $m\ge1$, the number of degree-$n$ fields of signature $s$ with $i(K)=m$ is
\begin{equation}\label{eq:fixedindex}
  \frac{A_{n,s}}{2}\,m^{2\alpha'}
    \left(\prod_p\mu_{p,v_p(m)}\right)X^{\alpha'}
           +O_{n,m}(X^{\alpha'-\delta}).
\end{equation}
The product is positive. Off a set of $O_{n,m}(X^{\alpha'-\delta})$ fields the group is $S_n$ and the minimizing elements form a single class modulo sign and translation.
\end{theorem}

\begin{proof}
We show that \eqref{eq:indloc} is a translation-invariant test of positive probability, count pairs of a field and a generator, and compare two small generators.

For $l=j+1$, the integral classes in $p^{-l}R/R$ are exactly $(O/R)[p^l]$, and their number is $p^j$ precisely when $[O:R]=p^j$: if the elementary divisors of $O/R$ have exponents $\nu_i$, its logarithm to base $p$ is $\sum_i\min(\nu_i,l)$, which equals $j<l$ exactly when $\sum_i \nu_i=j$. A candidate $p^{-l}b(\omega)$ is integral exactly when its multiplication characteristic polynomial is integral; necessity follows by using the lattice $O$, and sufficiency by Cayley--Hamilton. For fixed $b$, the entries of the multiplication matrix of $b(\omega)$ in the power basis are integral polynomials in the coefficients of $g$, and the coefficient of order $k$ in its characteristic polynomial must be divisible by $p^{kl}$. Taking all $b$ of degree below $n$ modulo $p^l$ therefore gives a test modulo $p^{nl}$. The second condition in \eqref{eq:indloc} excludes integrality of $(\omega-c)/p$ for each $c\bmod p$ and is tested in the same way. Both tests are translation-invariant.

For $j>0$ take the local example $g=t(t-p^j)f(t)$, with $f$ monic of degree $n-2$, irreducible modulo $p$ and with nonzero constant term. The first two factors give pairs in $\Z_p^2$ congruent modulo $p^j$, of index $p^j$, and the last factor has unit discriminant and unit resultant with the first two. Its residue of $\omega$ is nonzero whereas the first residue is zero, which proves primitivity. This example gives positive local probability, and all but finitely many factors of the product are $1-p^{-2}$.

An integral generator of the field of index $m$ has polynomial discriminant $m^2\Disc K$. For a monic irreducible polynomial the local orders above are the completions of its global order, and \eqref{eq:indloc} tests primitivity in $\OO_K/\Z$ prime by prime. Lemma~\ref{lem:count} with $a=1$ and bound $m^2 X$ gives twice the main term of \eqref{eq:fixedindex}, before division by signs. Translation classes of irreducible monic polynomials classify these pairs up to field isomorphism and integral translation of the element. On the $S_n$ locus the field has no nonidentity automorphism, by the trivial centralizer of $S_n$ on the embeddings, so negating the generator pairs distinct translation classes.

To compare generators, apply the root bounds of Lemma~\ref{lem:count} for the indices $1,\ldots,m$ simultaneously, requiring primitivity at each, and call the classes satisfying them with group $S_n$ \emph{good}. The remaining classes in this finite union number $O_m(X^{\alpha'-\delta})$; the constants from replacing $X$ by $j^2 X$ for $1\le j\le m$ are absorbed by a slight increase of $\eta$. Goodness is invariant under negation.

Suppose that one field has two good elements $\omega,\omega'$, possibly of different indices at most $m$. Translate both to satisfy \eqref{eq:roots}, and put $j=[\OO_K:\Z[\omega]]$. Since $j\OO_K\subset\Z[\omega]$,
\[
                j\omega'=\sum_{k=0}^{n-1} c_k\omega^k,
                  \qquad c_k\in\Z .
\]
Write $\omega_i,\omega'_i$ for their images under the same ordered embeddings. Interpolating at the $\omega_i$ gives
\[
 |c_k|\le j\sum_{i=1}^n |\omega'_i|\,
 \frac{\binom{n-1}{k}(L X^\eta)^{n-1-k}}
      {(L X^{-\eta})^{n-1}}
 \ll_{n,m} L^{1-k}X^{(2n-1)\eta}.
\]
Take $(2n-1)\eta<1/(n(n-1))$. For every $k\ge2$ the right side tends to zero, so $\omega'$ and $\omega$ span the same rational line modulo constants. Two primitive elements of the free group $\OO_K/\Z$ on the same rational line agree up to sign, so their indices are equal and $\omega'=\pm\omega+b$ with $b\in\Z$.

A minimizing element must be primitive, since if $\omega=b+q\psi$ with $q>1$, the triangular change of power basis multiplies the index of $\psi$ by $q^{n(n-1)/2}$. Removing the fields that have a discarded class changes the count by at most the number of discarded classes, and by the comparison each such field accounts for at most one good class modulo sign in the finite union. After removing those fields, every remaining field with a primitive element of index $m$ has minimum $m$ and a unique class attaining it. Conversely every field of minimum $m$ occurs. This proves \eqref{eq:fixedindex} and the exceptional bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
Take $m=1$. For squarefree discriminant, apply the monic squarefree tests in Lemma~\ref{lem:count} and the same comparison. Squarefreeness forces index one by \eqref{eq:index}, and the product of the monic probabilities is $\varpi_n$ by Proposition~\ref{prop:monic}.
\end{proof}

\begin{corollary}\label{cor:monoorders}
The number of isomorphism classes of monogenic orders in degree-$n$ fields of signature $s$ with absolute order discriminant at most $X$ is $\frac12A_{n,s} X^{\alpha'}+O(X^{\alpha'-\delta})$. Their limiting proportion that are maximal is $1/\zeta(2)$.
\end{corollary}

\begin{proof}
Count the irreducible members of $\mathcal X_1(X)$ without local tests. Two good generators of the same order satisfy the interpolation argument with $j=1$, since each generates the entire order, and both are primitive modulo constants in that order, so they agree up to sign and translation. Every monogenic order is counted, and the discarded presentations bound the excess. Divide by two for negation and compare with Theorem~\ref{thm:mono}.
\end{proof}

\begin{corollary}\label{cor:minima}
Let $\lambda_1(K)\le\cdots\le\lambda_n(K)$ be the successive minima of $\OO_K$ in the maximum norm on its embeddings. For fixed $m$ and every $\eps>0$, all but $O_{m,\eps}(X^{\alpha'-\delta})$ of the fields of Theorem~\ref{thm:min} satisfy
\[
 X^{(j-1)/(n(n-1))-\eps}\le\lambda_j(K)
                   \le X^{(j-1)/(n(n-1))+\eps}\quad(1\le j\le n).
\]
\end{corollary}

\begin{proof}
Use a good generator $\omega$ as above. The first $j$ powers, starting with $1$, give the upper bound. For $w\in\OO_K$ of norm less than $L^{j-1}X^{-\eps}$, interpolate $mw$ in place of $j\omega'$. The coefficient of $\omega^k$ is $O_{n,m}(L^{j-1-k}X^{-\eps+2(n-1)\eta})$, so for $\eta$ small all coefficients with $k\ge j-1$ vanish, and these $w$ span a space of dimension at most $j-1$.
\end{proof}

\section{Soluble Thue equations}\label{sec:thue}

We prove Theorem~\ref{thm:thue}, counting soluble orbits by Lemma~\ref{lem:count} and locally soluble ones by Theorem~\ref{thm:all}, or Proposition~\ref{prop:cubic} when $n=3$.

\subsection{Soluble orbits}\label{sec:thue-global}

We first count the orbits in which $G=c$ has an integral solution, by marking the line of a primitive solution. Let $\Sigma$ be any of the unrestricted, maximal-order and squarefree-discriminant conditions on $G$. For $a\ne0$ set
\[
     \varphi_a(\Sigma)\coloneqq\prod_p
      \Pr_{b\in\Z_p^n}\left(a x^n+\sum_{j=1}^n b_j x^{n-j} y^j
                                                  \in\Sigma_p\right).
\]
All three products are positive. Away from the divisors of $a$ the factors are $1$, $1-p^{-2}$ and the monic squarefree probability $\varpi_n(p)$, respectively. At a prime dividing $a$ one may prescribe the reduction $yf(x,y)$ with $f(t,1)$ irreducible of degree $n-1$ over $\F_p$, which has unit discriminant.

\begin{proposition}\label{prop:thue}
With the condition $\Sigma$, the number of soluble orbits is \eqref{eq:thue} with each summand multiplied by $\varphi_{c/k^n}(\Sigma)$. Apart from $O_c(X^{\alpha'-\delta})$ soluble orbits, every integral solution lies on the same rational line.
\end{proposition}

\begin{proof}
For a solution of $G(x,y)=c$, write $(x,y)=k(x_0,y_0)$ with $k>0$ and $(x_0,y_0)$ primitive. Then $k^n\mid c$ and $G(x_0,y_0)=a=c/k^n$. Extending the primitive vector to a unimodular matrix with it as first column moves its line to $[1:0]$, and we count the forms with this line marked. On the slice with leading coefficient $a$, an allowed change preserving the line is
\[
   (x,y)\longmapsto(Ax+By,Cy),\qquad
        A,C\in\{\pm1\},\quad B\in\Z,\quad A^n=1 .
\]
Modulo translation the effective action has order two for both parities, generated by $G(x,y)\mapsto G(x,-y)$; for even $n$ the two choices of $A$ give no further action, since $-I_2$ fixes $G$. As in Lemma~\ref{lem:count}, a nontrivial reflection cannot fix a translation class of group $S_n$, so the count with a line marked is half of \eqref{eq:slice} up to a power saving. The factor two reflects the two choices of complementary coordinate; marking opposite primitive vectors for even $n$ would count one line twice.

Apply the root bounds of Lemma~\ref{lem:count} for the finitely many $a=c/k^n$, and suppose two retained presentations of one orbit give distinct lines. An integral unimodular substitution $\left(\begin{smallmatrix}g_{11}&g_{12}\\ g_{21}&g_{22}\end{smallmatrix}\right)$ relating the translated presentations has $g_{21}\ne0$, and the old and new roots satisfy
\[
      z_i'=\frac{g_{22}z_i-g_{12}}{g_{11}-g_{21}z_i},\qquad
      |z_i'-z_j'|=\frac{|z_i-z_j|}
                         {|g_{11}-g_{21}z_i|\,|g_{11}-g_{21}z_j|},
\]
with nonzero denominators because the leading coefficients are nonzero. By root separation at most one $|g_{11}-g_{21}z_i|$ is smaller than $|g_{21}|L X^{-\eta}/2$. Since $n\ge3$, two other roots remain, and their new separation is at most $8 L^{-1}X^{3\eta}$, contrary to the lower bound $L X^{-\eta}$ when $4\eta<2/(n(n-1))$. So at most one line is retained, and it determines the absolute primitive value, hence $k$. The discarded markings number $O_c(X^{\alpha'-\delta})$ even if many lie over one orbit, and summing over $k$ proves the assertion.
\end{proof}

\subsection{The locally soluble family}\label{sec:thue-local}

Local solubility is an infinite set of conditions, so we show that it is a congruence condition at each prime and automatic at large primes. Over $\Z_p$, solubility of $G=c$ is determined modulo $p^{v_p(c)+2v_p(n)+1}$. Indeed a congruence solution $(x_0,y_0)$ has $G(x_0,y_0)\ne0$ and $c/G(x_0,y_0)$ congruent to $1$ modulo $p^{2v_p(n)+1}$; Hensel's lemma gives an $n$th root of this ratio, and scaling by it gives an exact solution.

For sufficiently large $p\nmid c$, every $G$ with $p^2\nmid\Delta(G)$ represents $c$ over $\Z_p$, by a character sum argument as in \cite[Lemma~3.1]{S}. Move infinity away from the roots modulo $p$ and put $P(t)=G(t,1)/c$ over $\F_p$. By Lemma~\ref{lem:cycleht} the reduction has at most one double root, the others simple. For $n=3$ this follows from the trace matrix of the monic normalization: its determinant has valuation at most one, so its reduction loses at most one rank, and a local factor of multiplicity $j$ has trace pairing of rank one when $p>n$. Thus $P$ has a simple geometric root.

For any polynomial of degree $l$ over $\F_p$ with a simple geometric root and any $b\ge1$, the number of pairs $(t,z)$ with $z\ne0$ and $z^b=P(t)$ is at least
\begin{equation}\label{eq:weil}
       p-l-(b-1)(l-1)\sqrt p .
\end{equation}
To see this, sum the characters of order dividing $\gcd(b,p-1)$, extended by zero at zero; each nontrivial sum has magnitude at most $(l-1)\sqrt p$ by the Weil bound \cite[Theorem~5.41]{LN}, since a simple zero rules out the relevant perfect powers. Apply this with $b=l=n$. For large $p$ the bound is positive, the root $z$ lifts by Hensel's lemma after lifting $t$, and division by $z$ gives a solution by homogeneity.

At each remaining prime an open set of forms of unit discriminant represents $c$. If $p\nmid c$, prescribe a separable irreducible reduction with leading coefficient $c\bmod p$, and fix that coefficient to be $c$ to the precision above. If $p\mid c$, prescribe a simple rational root and an irreducible complementary factor of degree $n-1$, and lift the simple root of $G(t,1)-c$. Consequently the Euler product
\[
 \rho(\Sigma(c))\coloneqq\prod_p
       \rho_p\big(\Sigma(c)_p\big),\qquad \Sigma(c)_p\coloneqq\{G\in\Sigma_p:\ c\in G(\Z_p^2)\},
\]
is positive, with large-prime deficits $O_n(p^{-2})$.

For $s>0$ a simple real root gives both signs, so homogeneity gives real solubility; for $s=0$ exactly the definiteness sign of $c$ is allowed. Put $\chi_s=1$ for $s>0$ and $\chi_0=1/2$. Theorem~\ref{thm:all} with Section~\ref{sec:extra} (and Proposition~\ref{prop:cubic} in degree three) counts the locally soluble \emph{irreducible} orbits as
\begin{equation}\label{eq:locsol}
          \chi_s C_{n,s}\rho(\Sigma(c))X^\alpha+
                                      O_c(X^{\alpha-\delta}),
\end{equation}
where for $n=3$ the constant $C_{3,s}$ is taken with $H=|\Delta|^{1/4}$ as in Section~\ref{sec:cubic}. The same main term holds with $S_n$ imposed, the two definiteness signs have equal real volumes by negation, and all orbits number $O(X^\alpha)$. Thus \eqref{eq:locsol} and Proposition~\ref{prop:thue} prove the assertions on proportions in the discriminant ordering, with or without irreducibility; in the irreducible count the constant of the proportion is the quotient of the two main coefficients.

\subsection{From classes to a box of coefficients}\label{sec:box}

Here the height of a form is its largest absolute coefficient, bounded by $Q$, and $0<\varkappa<1$ is fixed. Among forms of height at most $Q$, those with $|\Delta|<Q^{k_n-\varkappa}$ number $O(Q^{n+1-\varkappa/k_n})$. To see this, choose a fixed primitive integral nonsingular form as the first vector of a lattice basis of coefficient space, and fix all other coordinates, each $O(Q)$. In the first coordinate the discriminant is a polynomial of degree $k_n$ with fixed nonzero leading coefficient, so the small-value condition puts that coordinate within $O(Q^{1-\varkappa/k_n})$ of one of its $k_n$ complex roots.

Suppose that $G$ and $G^g$ both have height at most $Q$, with $g\in\Gamma$, and write $g=g_1\diag(\Lambda,\Lambda^{-1})g_2$ with $g_1,g_2$ orthogonal and $\Lambda\ge1$. The coefficients of $G^{g_1}$ are $O(Q)$, and applying the diagonal substitution shows that its first two are $O(Q\Lambda^{-(n-2)})$. The discriminant vanishes when the first two coefficients vanish, because $y^2$ then divides the form, so homogeneity gives
\[
       |\Delta(G)|\ll Q^{k_n} \Lambda^{-(n-2)}.
\]
For $|\Delta(G)|\ge Q^{k_n-\varkappa}$ this implies $\Lambda\ll Q^{\varkappa/(n-2)}$. Each matrix entry has magnitude at most $\Lambda$, so each such orbit contributes $O(Q^{4\varkappa/(n-2)})$ vectors. By \eqref{eq:thue} with $X\ll Q^{k_n}$, the soluble vectors in the whole box number
\[
 O_c\left(Q^{n+1-\varkappa/k_n}+Q^{k_n\alpha'+4\varkappa/(n-2)}\right).
\]
Since $k_n\alpha'=n+1-2/n$, a sufficiently small fixed $\varkappa$ saves a power in both terms.

For the denominator, take a real open box of the given signature and a sign permitting $c$, compactly contained in the unit box away from the discriminant locus. At all primes up to a fixed cutoff $P$, impose the local tests and squarefreeness. Lattice counting in its $Q$-dilate gives a positive main coefficient, bounded below independently of $P$ by the product argument of Section~\ref{sec:thue-local}. The count lost at larger primes with $p^2\mid\Delta$ is $O_n(Q^{n+1}/P+Q^{n+1-c_0})$ for some $c_0>0$, by the box estimate \eqref{eq:bswb} from \cite{BSW}. Choose $P$ large and then let $Q$ grow. Group $S_n$ may also be imposed. For each partition of $n$, the proportion with the corresponding squarefree factorization type at a large prime is bounded below by a positive constant by \eqref{eq:spl}. A proper subgroup misses a conjugacy class, and the Chinese remainder theorem at arbitrarily many fixed primes shows that the proportion with smaller group tends to zero. Hence even this squarefree locally soluble subfamily has $\gg Q^{n+1}$ members. This proves Theorem~\ref{thm:thue}.

\section{Index forms and local obstructions}\label{sec:index}

We count the binary fields whose index form represents a common sign everywhere locally, by Theorem~\ref{thm:all} in degree $n$, and compare them with Theorem~\ref{thm:mono} to prove Theorem~\ref{thm:index}. Here $n\ge4$.

Let $\Sigma$ denote maximality or squarefree discriminant, and use the basis $1,\xi_1,\ldots,\xi_{n-1}$ of $R_G$ of Lemma~\ref{lem:ring}. For $w=(w_1,\ldots,w_{n-1})$ put $z=\sum_i w_i\xi_i$ and
\[
    I_G(w)\coloneqq\det(1,z,z^2,\ldots,z^{n-1})
\]
in that basis. By \eqref{eq:laws} this is a polynomial in the coefficients of $G$ and $w$, homogeneous of degree $N=\binom n2$ in $w$. The determinant is unchanged by adding a scalar to $z$, and a change of integral basis may reverse all signs simultaneously, We require a single sign soluble at every place, as in \cite{S}. Write $\rho_p^+,\rho_p^-,\rho_p^\cap$ for the measures of the sets of $G\in\Z_p^{n+1}$ with $G\in\Sigma_p$ and $I_G$ representing $1$, $-1$, or both, respectively, and define
\[
   \rho^\cup(\Sigma)\coloneqq\prod_p\rho_p^+
                    +\prod_p\rho_p^-
                    -\prod_p\rho_p^\cap .
\]

\begin{proposition}\label{prop:index}
The number of binary fields of degree $n$, signature $s$, in $\Sigma$ whose index form represents one common sign everywhere locally is
\begin{equation}\label{eq:indexcount}
       \frac{e_n C_{n,s}}{2}\,\rho^\cup(\Sigma) X^\alpha
                        +O(X^{\alpha-\delta}).
\end{equation}
The constant is positive. The same main term, with a power-saving error, counts those fields for which neither sign is represented globally.
\end{proposition}

\begin{proof}
We show that the sign tests are invariant congruence tests, containing the squarefree locus at large primes and an open set at the others, and pass to fields.

For $g\in\GL_2(\Z_p)$ the projective substitution identifies the two rings, and the transport from the basis of $R_{G^g}$ to that of $R_G$ has determinant $(\det g)^N$, whose square is the ratio $(\det g)^{2N}$ of their discriminants. To fix the sign, take the universal form and universal invertible matrix in characteristic zero. The bases and transport vary regularly over the nonsingular locus by the two-chart construction of Lemma~\ref{lem:ring}; equivalently, the class of each $\xi_i$ modulo constants corresponds to the fixed Laurent basis of $H^1(\PP^1,\OO(-n))$ through the connecting map. The determinant divided by $(\det g)^N$ thus takes values in $\{1,-1\}$ on an irreducible open set and equals one at the identity, and specialization gives the formula. Multiplying the argument of $I_G$ by a unit multiplies its value by that unit to the $N$th power, and transport is invertible on the quotient by constants, so each sign test is invariant under $\GL_2(\Z_p)$. Singular forms may be ignored for counts and measures, and the test is invariant there too, by approximation by nonsingular forms.

A sign is represented over $\Z_p$ exactly when it is represented modulo $p^{2v_p(N)+1}$, by the scaling argument used for $G=c$. Over $\R$ the algebra is $\R^s\times\C^{(n-s)/2}$. Choose a generating element with its $n$ conjugates distinct. A real algebra automorphism of determinant $-1$, interchanging two real factors or conjugating one complex factor, reverses the index value, and positive real scaling then gives both unit signs.

Now let $p>n$ and $p^2\nmid\Delta(G)$. The projective zero scheme has, by the root multiplicities in Lemma~\ref{lem:cycleht}, a description showing that the reduction algebra over $\overline{\F}_p$ is a product of $n$ copies of the ground field or of $n-2$ copies and one algebra of dual numbers. In coordinates on the split algebra, the first index polynomial is a nonzero scalar times $\prod_{i<j}(x_i-x_j)$. In the second case, writing $u+v\tau$ for the entry with $\tau^2=0$, it is proportional to
\[
     v\prod_{i=1}^{n-2}(u-x_i)^2
        \prod_{1\le i<j\le n-2}(x_i-x_j).
\]
Indeed the power matrix has evaluation rows at the $x_i$ and $u$, and its last row is $v$ times evaluation of the derivative at $u$; subtracting the row at $u$ from the row at $u+t$ in the ordinary Vandermonde determinant, dividing by $t$ and putting $t=0$ proves the formula. All displayed linear forms descend modulo constants. In both cases the index polynomial is a product of linear forms with at least one simple factor.

For all sufficiently large $p$, choose $w_0,w_1\in\F_p^{n-1}$ such that $P(t)=I_G(w_0+tw_1)$ has degree $N$ and a simple geometric root. For this, avoid $\ell(w_1)=0$ for each distinct factor $\ell$, and $\ell(w_0)\ell'(w_1)-\ell'(w_0)\ell(w_1)=0$ for distinct factors $\ell,\ell'$. Their product is a nonzero polynomial of bounded degree, which cannot vanish on the whole grid when $p$ exceeds that degree, even with coefficients in $\overline{\F}_p$. For each sign $\sigma$ apply \eqref{eq:weil} to $\sigma P$ with $b=N$. Then $\sigma P(t)=z^N$ for some $z\ne0$, division by $z$ gives the desired sign, and it lifts since $p>N$. Thus all three tests contain the squarefree locus at large primes.

At every small prime, a monic polynomial reducing to $t(t-1)f(t)$ with $f$ irreducible of degree $n-2\ge2$ has unit discriminant, and its ring has two split factors over $\Z_p$. A power basis gives a unit index value, which is exactly $1$ in the basis of Lemma~\ref{lem:ring} by triangularity for monic polynomials, and swapping the two factors reverses it. This gives an open set for the intersection test at every prime, and the product is positive as the large-prime deficits are $O_n(p^{-2})$.

To pass to fields, apply Theorem~\ref{thm:all} to the three bounded-level tests and use inclusion--exclusion. The union property is intrinsic to the field, since a change of integral basis multiplies its determinant by one global sign; in particular it is unchanged by $G\mapsto-G$. On the $S_n$ locus the number of presentations modulo substitution and sign is $e_n/2$ times the orbit count. Their excess over fields in any subfamily is at most the total excess for maximal forms, which saves a power by Section~\ref{sec:fieldcounts} and Theorem~\ref{thm:tail}, since removing all presentations of large height reduces the excess by at most the number removed, and Proposition~\ref{prop:multiple} bounds the remaining excess on the reduced boxes. This proves \eqref{eq:indexcount}. Theorem~\ref{thm:mono} bounds the globally soluble fields by $O(X^{\alpha'})$, which finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:index}]
A monogenic field is binary, by homogenizing the minimal polynomial of a generator, so Corollary~\ref{cor:fullfields} and \eqref{eq:mono} give the stated ratio. For $Y\ge1$, each degree-$n$ field with $i(K)\le Y$ and $|\Disc K|\le X$ gives a monic polynomial of absolute discriminant at most $XY^2$, distinct fields giving distinct translation classes. Corollary~\ref{cor:monic} in degree $n+1$ therefore gives, uniformly in $Y$,
\begin{equation}\label{eq:small}
       \#\{K:\ |\Disc K|\le X,\ i(K)\le Y\}
                              \ll_n (XY^2)^{\alpha'} .
\end{equation}
It uses the unrestricted count at one larger argument and no uniformity in $m$ in Theorem~\ref{thm:min}. Now $(\alpha-\alpha')/(2\alpha')=1/((n-1)(n+2))$, and $Y=X^{(\alpha-\alpha')/(2\alpha')-\eps}$ bounds the exceptions by $O_n(X^{\alpha-2\alpha'\eps})$ for small positive $\eps$. Comparison with Proposition~\ref{prop:index} proves the assertion in both families; larger $\eps$ follow by weakening a smaller one.
\end{proof}

For quintics, for example, the binary fields grow as $X^{3/4}$ and the monogenic ones as $X^{7/10}$. Within the locally soluble binary family the greatest common divisor of all indices is one, because a local solution at $p$ can be reduced modulo $p$ and lifted to integral coordinates with index prime to $p$. Yet for almost all fields in that family the minimum exceeds $|\Disc K|^{1/28-\eps}$.

\begin{corollary}\label{cor:indexbox}
The lower bound for $i(K)$ in Theorem~\ref{thm:index} holds for all but a power-saving proportion of the irreducible forms of height at most $Q$ (in the sense of Section~\ref{sec:box}) that define maximal orders with a locally soluble index equation, also with squarefree discriminant imposed.
\end{corollary}

\begin{proof}
The denominator is $\gg Q^{n+1}$ by the box argument of Section~\ref{sec:box} with the intersection sign test of Proposition~\ref{prop:index}. Put $X=c_1 Q^{k_n}$ with a constant $c_1$ large enough. By \eqref{eq:small} the exceptional fields number $O_{n,\eps}(X^{\alpha-c})$ for some $c>0$, and their presenting orbits satisfy the same bound, after decreasing $c$ if necessary, by the total excess estimate used for Proposition~\ref{prop:index} and the at most two choices of sign. Section~\ref{sec:box} therefore bounds the exceptional vectors by
\[
 O_{n,\eps}\left(Q^{n+1-\varkappa/k_n}
             +Q^{n+1-k_nc+4\varkappa/(n-2)}\right),
\]
and taking $\varkappa>0$ sufficiently small proves the assertion.
\end{proof}

\section{Further consequences}\label{sec:further}

We bound the density of monogenic fields, count unramified $A_n$-extensions of quadratic fields coming from binary fields, and, by the tail argument of Section~\ref{sec:finish}, bound the forms whose discriminant has no prime factor of exponent one.

\begin{corollary}\label{cor:density}
For each $n\ge3$ and signature $s$, the proportion of monogenic fields among all degree-$n$ fields of that signature with absolute discriminant at most $X$ is $O_n(X^{-1/(n(n-1))})$.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:mono} in the numerator. For $n\ge4$ count only binary fields in the denominator, by Corollary~\ref{cor:fullfields}, and for cubic fields use the theorem of Davenport and Heilbronn~\cite{DH}, sharpened with a second term by Bhargava, Shankar and Tsimerman~\cite{BST}. The denominator is $\gg X^\alpha$ in either case.
\end{proof}

\begin{corollary}\label{cor:An}
Let $n\ge4$, and take $s=n$ for real quadratic fields and $s=n-2$ for imaginary quadratic fields. Count the towers $\Q\subset k\subset\widetilde K$, up to isomorphism over $\Q$, with $|\Disc k|\le X$, in which $\widetilde K$ is the normal closure of a binary $S_n$-field of degree $n$, signature $s$ and squarefree discriminant, and $k$ is its quadratic subfield. Then $\widetilde K/k$ is an everywhere unramified $A_n$-extension, and the number of towers is
\[
      \frac{e_n C_{n,s}\varrho_n}{2}X^\alpha+O(X^{\alpha-\delta}).
\]
The number of \emph{distinct} quadratic fields occurring in these towers is $X^{\alpha+o(1)}$.
\end{corollary}

\begin{proof}
For $K$ as above, the determinant of the embedding matrix of an integral basis has square $\Disc K$ and transforms by the sign character, so $k=\Q(\sqrt{\Disc K})$ is the unique quadratic subfield. Since $\Disc K$ is squarefree and a discriminant, $\Disc K\equiv1\bmod4$ and $\Disc k=\Disc K$. At a prime dividing $\Disc K$, inertia in the normal closure is generated by a transposition, by the double-root calculation in the proof of Lemma~\ref{lem:cycleht}, which works at all odd primes: after an unramified extension one separates off the simple factors, and the remaining quadratic has discriminant of valuation one. No other finite prime ramifies, so inertia meets $A_n$ trivially. With $s=n$ the normal closure is totally real, and with $s=n-2$ the quadratic field is imaginary, which handles infinity.

Two fields with the same normal closure give two isomorphisms $\Gal(\widetilde K/\Q)\simeq S_n$. Since $\Disc K$ is a nontrivial quadratic discriminant, some prime ramifies, so the comparison automorphism takes a transposition to a transposition and hence preserves the whole conjugacy class. It must be inner. Indeed the $n-1$ transpositions $(1\,i)$ generate $S_n$, and their images are pairwise noncommuting transpositions, so the corresponding edges meet pairwise and form a star or a triangle: two edges share a vertex, any edge missing that vertex must join the two remaining endpoints, and then no fourth edge is possible. A triangle cannot generate $S_n$ for $n\ge4$, so the images form a star, and a relabeling realizes the automorphism on all generators; this also covers $n=6$. The two point stabilizers are then conjugate, so the original fields are isomorphic.

The tower count now follows from Corollary~\ref{cor:fullfields}. For fixed $k$, every $\widetilde K$ has degree $n!$ and is unramified outside the primes dividing $\Disc k$, so Theorem~\ref{thm:R} gives $O_{n,\eps}(X^\eps)$ possibilities. Dividing the tower count by this bound, and using the tower count itself as an upper bound, proves the statement about quadratic fields.
\end{proof}

Bhargava, Shankar and Wang obtained a lower bound of this order for the total number of unramified $A_n$-extensions of quadratic fields \cite[Theorem~4]{BSW}. Corollary~\ref{cor:An} gives an asymptotic for the specified subfamily, counting each tower once.

\begin{corollary}\label{cor:powerful}
For fixed $n\ge4$, the number of orbits of integral binary $n$-ic forms with $0<|\Delta|\le X$ and no prime dividing $\Delta$ exactly once is $O_{n,\eps}(X^{1/2+\eps})$. In particular this bound holds for forms with square discriminant.
\end{corollary}

\begin{proof}
Use the summation in the proof of Theorem~\ref{thm:tail}, including the full configuration space, with $D_1=1$; $D_2$ is the part supported on the fixed bad primes and the primes where the moduli point meets the boundary, and the remaining factor $D_3$ is powerful. On a dyadic band $D_j\asymp X_j$, $b_n(D_2)\asymp W_2$, the moduli bound is $O(X^\eps X_2^{1/2}/W_2)$ by \eqref{eq:CV} and the height bounds of Sections~\ref{sec:proper} and~\ref{sec:full}. The extra term subtracted on the full space is nonnegative, since $\htJ(F)^{2n-2}\ge|\Delta(F)|$ by the determinant bound for centered rows. The fiber bound of Lemma~\ref{lem:sum} is $O(X^\eps W_2X_3^{1/2})$, and the product is $O(X^{1/2+2\eps})$. The exceptional sets are fixed, so induction on dimension applies with the same restriction. At dimension zero use the powerful-integer sum of Lemma~\ref{lem:sum}, or its proof with all primes in $D_3$. Decreasing the initial $\eps$ absorbs the dyadic logarithms.
\end{proof}

\end{document}